\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{url}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\title{\textbf{Critical-Dimension Dichotomy, Universality, and\\ Hypergraph Barriers for Prime Truncation in\\ Homogeneous Divisibility Problems}}
\author{Giedrius Keraitis\\ \small Independent researcher}
\date{26 December 2026\\[2pt]\small Version 1.0}

\begin{document}
\maketitle

\begin{abstract}

Let $\mathcal{R}$ be a scale-invariant homogeneous divisibility relation on $\mathbb{N}^m$, generating an $m$-uniform hypergraph $H$ on $\mathbb{N}$ whose $P$-prime-truncated subhypergraph $H_P$ retains only hyperedges whose vertices share the same $P$-rough part and whose $P$-smooth parts satisfy $\mathcal{R}$. Write $d := \lim_{N \to \infty} \alpha(H[N])/N$ and $D(P) := \lim_{N \to \infty} \alpha(H_P[N])/N$ for the limiting independence densities, and $E(P) := D(P) - d$ for the prime-truncation error. In a companion paper~\cite{Keraitis35II}, we determined the exact asymptotic prime-truncation exponent $\gamma = 0.0033381943530421\ldots$ for the Erd\H{o}s--Graham Problem \#327 graph $x + y \mid kxy$ across a density-$88/105$ family of multipliers $k$. Here we establish a general structural theory classifying prime-truncation convergence across binary homogeneous divisibility graphs and $m$-uniform unit-fraction hypergraphs:

\begin{enumerate}
\item \textbf{Critical-dimension dichotomy and indefinite barrier (Theorem 1.1).} After proving the universal existence of $D(P)$ for every upward-monotone scale-invariant homogeneous divisibility hypergraph, we show that binary relations $F(x, y) \mid kM(x, y)$ with $\operatorname{Res}(F, M) \ne 0$ and excess degree $e = \deg M - \deg F = 1$ are \emph{subcritical} whenever $r = \deg F \ge 2$: positive binary forms decay polynomially as $E(P) \ll_{F,M,k} P^{-(r-1)/r}$ (and $P^{-(r-1)}$ under height truncation), and squarefree products of $r \ge 2$ non-proportional linear forms decay as $O((\log P) P^{-(r-1)})$. For $e = 2$, a Gaussian-integer factorization in $\mathbb{Z}[i]$ proves $x^2 + y^2 \mid kx^2y^2$ is likewise subcritical with $E(P) \ll_k P^{-1/2}\log P$ (height truncation $O_k(P^{-1}\log P)$), whereas non-squarefree $(x+y)^2 \mid kx^2y^2$ collapses to the critical linear regime. By contrast, the indefinite linear form $x - y \mid xy$ satisfies $d_- = 1/2$, $D_-(P) > 1/2$ for all $P \ge 2$ (by quadratic reciprocity for prime truncation, and $D_-(1) = 1 > 1/2$ trivially, with $E_-^{\mathrm{ht}}(P) \gg (P\log P)^{-1}$ for height truncation), while its $h = u - v = 1$ ray forces the first-moment Rankin Euler-product exponent strictly positive ($\ge +0.580457\ldots > 0$).
\item \textbf{Universality of $\gamma$ and finite-gadget lifting for positive binary linear forms (Theorem 1.2).} For all coprime $\alpha, \beta \ge 1$ and all $k \ge 1$, the graph $\alpha x + \beta y \mid kxy$ satisfies $E_{\alpha,\beta,k}(P) \ll_{\alpha,\beta,k} (\log P)^{-\gamma}$ with the same universal exponent $\gamma = 0.0033381943530421\ldots$. Introducing an odd-prime multiplier $\mu = p_0 > \max(k, \alpha, \beta)$ and a mod-$4$ half-height lattice $h = 2Qq_0$ ($\nu(2) = 2$), we prove the matching lower bound $E_{\alpha,\beta,k}(P) \ge (\log P)^{-\gamma - o(1)}$ for \textbf{100\% of all $k \ge 1$} whenever $2 \mid \alpha\beta$, for \textbf{100\% of all even $k \ge 2$} whenever $2 \nmid \alpha\beta$, and for explicit odd-$k$ congruence families. Moreover, for Erd\H{o}s \#327 ($\alpha = \beta = 1$) we establish a general \textbf{Finite-Gadget Lifting Theorem} and \textbf{Monotonicity Corollary}: any odd $k \ge 1$ admitting a scale $M_0 \ge 2$ where $G_k[M_0]$ has a unique maximum independent set containing an even vertex satisfies $E_k(P) = (\log P)^{-\gamma + o(1)}$, and any single finite witness lifts by edge-monotonicity to an infinite Euler-product class of multipliers $k$. Applying this across four dyadic scales $M_0 \in \{8, 16, 32, 64\}$ ($G_{21}[8]$, $G_{15}[16]$, $G_{465}[32]$, and $G_{1197}[64], G_{3717}[64], G_{3843}[64]$) expands exact-exponent coverage for Erd\H{o}s \#327 from $88/105 \approx 83.81\%$ to \textbf{$97.51365777\ldots\%$} of all $k \ge 1$ (every $k \le 62$, smallest excluded $k = 63$). We also identify the exact structural boundary of the specific family $L_r = \{1, 3, \dots, 2^r-1\} \cup \{2^r\}$ (proving $2^{r-1} \le k$ is necessary when $3 \mid k$ and refuting $L_r$ for all $r \ge 1$ at $k \in \{63, 75, 105\}$).
\item \textbf{Unit-fraction triple hypergraph and $m$-term sums (Theorem 1.3).} For the $3$-uniform Egyptian-fraction hypergraph $H_{\mathrm{UF}}$ ($\frac{1}{x} + \frac{1}{y} = \frac{1}{z}$, Erd\H{o}s Problem \#302) --- where existence of $d_{\mathrm{UF}}$ was obtained by Khanukov~\cite{Khanukov26} (see also Jiang et al.~\cite{Jiang26}) and an explicit $(\log P)^{-1/140}$ ($1/140 = 0.00714285\ldots$) removal estimate was obtained by Howe, Huffman, Kohlmeyer, and Kruer~\cite{Howe26} --- we give an independent proof optimizing the Rankin upper bound to $E_{\mathrm{UF}}(P) \ll (\log P)^{-\gamma_{\mathrm{UF}}}$ with $\gamma_{\mathrm{UF}} = 3I(w_0^2) + I(w_0^3) - 1 = I(d_0^{\mathrm{UF}}) = 0.0072145846077096\ldots > 1/140$, and establish the first non-trivial lower bound by lifting the R3 largest-prime liberation mechanism to hypergraphs ($d < 1/\log 3$): $E_{\mathrm{UF}}(P) \ge (\log P)^{-\gamma_{\mathrm{iso}} - o(1)}$ with $\gamma_{\mathrm{iso}} = F_{\mathrm{UF}}(w_*) = 0.3095607684793974\ldots$ ($2w_*^2 + w_*^3 = 1/\log 3$, optimal within the R3-based tilted direct-isolation construction), accompanied by a completely elementary analytic proof of $3$-endpoint collision negligibility across all $w \in (0, w_*]$. For $m$-term unit-fraction sums $e_{m-1}(x_1, \dots, x_m) \mid kx_1\cdots x_m$ ($m \ge 3$), the pairwise-coprime dual subhypergraph obeys $E_{m,k}^{\mathrm{pw}}(P) \ll_{m,k} (\log P)^{-\gamma_m}$ with $d_m(z) = (m-1)z^{m-1} + 2z^m$ ($\gamma_3 = 0.1466139\ldots$, $\gamma_4 = 0.3844048\ldots$, $\gamma_5 = 0.6656497\ldots$), whereas on the full $3$-term hypergraph pairwise GCD cancellations inflate height-$R$ multiplicity by $(\log R)^6$ and push the Rankin first-moment Euler-product exponent strictly above $+1.015157\ldots > 0$.
\item \textbf{Hypergraph shadow-matching lemma and structural barriers (Theorem 1.4).} We generalize the collective matching-deficit lemma to arbitrary-uniformity hypergraphs by matching unique-MIS groups against external hyperedge shadows $\mathcal{P} = \{e \cap Y\}$, prove an explicit $7$-vertex counterexample refuting single-vertex matching for $3$-uniform hypergraphs, and establish a quantitative compression obstruction ($\deg_{\mathcal{B}^*}(p) \le 2$ together with a surviving low-$\Omega$ shadow excess $(\log P)^{+0.234235\ldots}$) showing that neither single-vertex matching nor compression-based or unweighted global low-$\Omega$ shadow-pair matching can close the interval $[\gamma_{\mathrm{UF}}, \gamma_{\mathrm{iso}}]$ (leaving weighted/fractional hypergraph matching, multi-vertex local swaps, and non-matching approaches open).

\end{enumerate}
All analytic constants, interval inequalities, finite unique-MIS gadgets, exact rational densities, lattice local densities, determinants, randomized hypergraph checks, and negative controls are certified by a zero-dependency Python verification script (\texttt{verify\_dichotomy.py}).

\end{abstract}

\noindent\textbf{Keywords:} Erd\H{o}s Problem \#327; Erd\H{o}s Problem \#302; unit fractions; homogeneous divisibility hypergraphs; prime truncation; smooth numbers; combinatorial sieve; fundamental lemma of sieve theory; matching deficit; Rankin method.

\section{Introduction and Main Results}

\subsection{Scale-Invariant Divisibility Hypergraphs and Prime Truncation}

Many extremal problems in combinatorial number theory ask for the maximum density of a subset $A \subseteq \{1, \dots, N\}$ avoiding solutions to a scale-invariant homogeneous divisibility or unit-fraction constraint. Classic examples include Erd\H{o}s--Graham Problem \#327 ($x + y \mid xy$ and $x + y \mid 2xy$~\cite{DP327,EG80,BloomWeb,Keraitis35,Liu26,Svyable26}), unit-fraction equations $\frac{1}{x} + \frac{1}{y} = \frac{1}{z}$ (Erd\H{o}s Problem \#302~\cite{EG80,Jiang26,Howe26,Khanukov26}) and $\sum_{i=1}^m \frac{1}{x_i} \in \frac{k}{\mathbb{N}}$~\cite{Bloom25,EG80,DP301,Sawin26}, and general homogeneous divisibility relations $F(x_1, \dots, x_m) \mid kM(x_1, \dots, x_m)$.

Let $m \ge 2$ be an integer, and let $\mathcal{R} \subseteq \mathbb{N}^m$ be a symmetric relation on $m$-tuples of pairwise distinct positive integers, meaning $(x_1, \dots, x_m) \in \mathcal{R} \implies (x_{\pi(1)}, \dots, x_{\pi(m)}) \in \mathcal{R}$ for every $\pi \in S_m$. For prime truncation $H_P$, we require $\mathcal{R}$ to be \textbf{upward-monotone under scaling}:
\[
(x_1, \dots, x_m) \in \mathcal{R} \implies (tx_1, \dots, tx_m) \in \mathcal{R}
\qquad \text{for every integer } t \ge 1.
\]
This includes every \textbf{positive} Boolean combination (conjunctions and disjunctions, without negation) of homogeneous polynomial divisibility relations $F_\ell(x_1, \dots, x_m) \mid k_\ell M_\ell(x_1, \dots, x_m)$ ($F_\ell \ne 0$, $\deg M_\ell \ge \deg F_\ell$, $k_\ell \ge 1$) and homogeneous equations $Q_\ell(x_1, \dots, x_m) = 0$, as well as scale-invariant coprimality-restricted relations such as the pairwise-coprime dual subhypergraph $H_{m,k}^{\mathrm{pw}}$ of Theorem 1.3(3a) (where scaling by $t$ preserves the reduced dual coordinates $y_i = \operatorname{lcm}(x)/x_i$). For height truncation $H^{(P)}$, we assume $\mathcal{R}$ is defined by a finite Boolean combination (allowing negation) of such polynomial divisibility relations and homogeneous equations, plus any scale-invariant conditions depending solely on the reduced tuple $(u_1, \dots, u_m) = (x_1/g, \dots, x_m/g)$.

Let $H = (\mathbb{N}, \mathcal{E})$ be the resulting $m$-uniform hypergraph, and let $H[N]$ denote its restriction to $[N] := \{1, \dots, N\}$, with independence number $\alpha(H[N])$. For any prime cutoff $P \ge 2$, factor each integer $n \ge 1$ uniquely as $n = n_s \cdot n_r$, where $n_s \in \mathcal{S}_P$ is \textbf{$P$-smooth} (all prime factors $\le P$) and $n_r \in \mathcal{R}_P$ is \textbf{$P$-rough} (all prime factors $> P$). Define the \textbf{$P$-prime-truncated subhypergraph} $H_P = (\mathbb{N}, \mathcal{E}_P)$ by retaining a hyperedge $e = \{x_1, \dots, x_m\} \in \mathcal{E}$ if and only if:
\begin{itemize}
\item all vertices $x_1, \dots, x_m$ share the \textbf{same $P$-rough part} $R = (x_1)_r = \dots = (x_m)_r$, and
\item their $P$-smooth parts $((x_1)_s, \dots, (x_m)_s)$ satisfy the relation $\mathcal{R}$.

\end{itemize}
\emph{(By upward monotonicity of $\mathcal{R}$, whenever $((x_1)_s, \dots, (x_m)_s) \in \mathcal{R}$ and $(x_i)_r = R$ for all $i$, we automatically have $(x_1, \dots, x_m) = (R(x_1)_s, \dots, R(x_m)_s) \in \mathcal{R}$, so $H_P$ is indeed a spanning subhypergraph of $H$. Equivalently, $H_P$ decomposes into pairwise vertex-disjoint fibers $\mathcal{F}_R := \{sR : s \in \mathcal{S}_P\}$ indexed by $R \in \mathcal{R}_P$, on each of which $H_P[\mathcal{F}_R]$ is canonically isomorphic via $s \mapsto sR$ to $H|_{\mathcal{S}_P}$.)}

We also consider the \textbf{height-truncated subhypergraph} $H^{(P)}$ retaining only hyperedges $e = \{x_1, \dots, x_m\} \in \mathcal{E}$ whose reduced projective height satisfies
\[
\operatorname{ht}(e) := \frac{\max_{1 \le i \le m} x_i}{\gcd(x_1, \dots, x_m)} \le P.
\]
Whenever the limits exist, we write
\[
d := \lim_{N \to \infty} \frac{\alpha(H[N])}{N},
\qquad
D(P) := \lim_{N \to \infty} \frac{\alpha(H_P[N])}{N},
\qquad
E(P) := D(P) - d,
\]
and similarly $D^{\mathrm{ht}}(P)$ and $E^{\mathrm{ht}}(P) := D^{\mathrm{ht}}(P) - d$ for height truncation. Since $H_P \subseteq H$ and $H^{(P)} \subseteq H$, we always have $E(P) \ge 0$ and $E^{\mathrm{ht}}(P) \ge 0$.

\subsection{Context and Motivation}

For Erd\H{o}s--Graham Problem \#327 ($x + y \mid kxy$), Svyable~\cite{Svyable26} established the existence of $d_k$ for all $k \ge 1$ and obtained a polylogarithmic upper bound $E_k(P) \ll_k (\log P)^{-0.000199\ldots}$. In the companion paper~\cite{Keraitis35II}, we determined the \textbf{exact} asymptotic prime-truncation exponent
\[
\gamma := I(d_0) = F(z_0) = 0.0033381943530421\ldots,
\]
where $I(v) := v\log v - v + 1$, $d(z) := z + 2z^2$, $F(z) := 2I(z) + 2I(z^2) - 1$, $z_0 = 0.5271146912293437\ldots$ is the unique root of $F(z) = I(d(z))$ in $(0.5, 0.55)$, and $d_0 = d(z_0) = 1.0828144866489565\ldots$. Specifically,~\cite{Keraitis35II} proved $E_k(P) \ll_k (\log P)^{-\gamma}$ for all $k \ge 1$ and $E_k(P) \ge (\log P)^{-\gamma - o(1)}$ for every $k \in \mathcal{K} := \{k \ge 1 : 3 \nmid k\} \cup \{k \ge 1 : 3 \mid k,\; 4, 5, 7 \nmid k\}$ (natural density $88/105 \approx 83.81\%$).

This result raises four natural structural questions:
\begin{enumerate}
\item \textbf{Why is $x + y \mid kxy$ logarithmic rather than polynomial in $P$?} What governs the boundary between fast polynomial convergence $E(P) \ll P^{-c}$ and ultra-slow polylogarithmic convergence $E(P) = (\log P)^{-\gamma + o(1)}$?
\item \textbf{Is $\gamma = 0.003338194353\ldots$ an artifact of $x + y$, or a universal critical exponent?} Does $\alpha x + \beta y \mid kxy$ share the exact same $\gamma$, and how far can finite-gadget lifting and divisibility-profile monotonicity push exact-exponent coverage across all $k \ge 1$?
\item \textbf{What happens in $m$-uniform divisibility hypergraphs ($m \ge 3$)?} In particular, what is the truncation law for the classical $3$-uniform unit-fraction triple equation $\frac{1}{x} + \frac{1}{y} = \frac{1}{z}$ and for $m$-term unit-fraction sums $e_{m-1}(x_1, \dots, x_m) \mid kx_1\cdots x_m$?
\item \textbf{Does the collective matching-deficit lemma of~\cite{Keraitis35II} generalize to $m$-uniform hypergraphs?} If so, can single-vertex or unweighted shadow-pair matching reach the Rankin upper-bound exponent $\gamma_{\mathrm{UF}}$ for $\frac{1}{x} + \frac{1}{y} = \frac{1}{z}$, or is there a quantitative barrier?

\end{enumerate}
The four main theorems below answer all four questions.

\subsection{Statements of the Main Theorems}

All logarithms are natural unless written $\log_2$. We write $\omega(n)$ for the number of distinct prime factors of $n$, $\Omega(n)$ for prime factors with multiplicity, and $I(v) := v\log v - v + 1$ (with $I(0) := 1$).

\begin{theorem}[Critical-Dimension Dichotomy and Indefinite Barrier for Binary Forms]

Let $F(x, y), M(x, y) \in \mathbb{Z}[x, y]$ be homogeneous polynomials of degrees $r = \deg F \ge 1$ and $\deg M = r + e$ ($e \ge 1$) with nonzero resultant $\operatorname{Res}(F, M) \ne 0$, and fix an integer $k \ge 1$. Let $G_{F,M,k}$ be the undirected simple graph on $\mathbb{N}$ in which distinct $x, y$ are adjacent whenever either ($F(x, y) \ne 0$ and $F(x, y) \mid kM(x, y)$) or ($F(y, x) \ne 0$ and $F(y, x) \mid kM(y, x)$).

\begin{enumerate}
\item \emph{(Universal existence of $D(P)$.)} For every $P \ge 2$, the prime-truncated density $D_{F,M,k}(P)$ and height-truncated density $D^{\mathrm{ht}}_{F,M,k}(P)$ both exist. More generally, $D(P)$ exists for every scale-invariant homogeneous divisibility hypergraph as in \S1.1.
\item \emph{(Subcritical $e = 1$, $r \ge 2$ --- polynomial decay.)} Assume $e = 1$ and $r \ge 2$.
\begin{itemize}
\item \textbf{(a) Positive forms:} If $F(x, y) > 0$ for all $(x, y) \in \mathbb{R}_{\ge 0}^2 \setminus \{(0, 0)\}$, then $d_{F,M,k}$ exists and
\[
     0 \le E_{F,M,k}(P) \ll_{F,M,k} P^{-(r-1)/r},
     \qquad
     0 \le E^{\mathrm{ht}}_{F,M,k}(P) \ll_{F,M,k} P^{-(r-1)}.
\]
\item \textbf{(b) Squarefree linear products:} If $F(x, y) = \prod_{i=1}^r (\alpha_i x - \beta_i y)$ is a product of $r \ge 2$ pairwise non-proportional primitive linear forms over $\mathbb{Z}$, then $d_{F,M,k}$ exists and
\[
     0 \le E_{F,M,k}(P) \ll_{F,M,k} \frac{\log P}{P^{r-1}},
     \qquad
     0 \le E^{\mathrm{ht}}_{F,M,k}(P) \ll_{F,M,k} \frac{\log P}{P^{r-1}}.
\]
\end{itemize}
\item \emph{(Subcritical $e = 2$ --- Gaussian-integer quadratic and sharpness of squarefreeness.)} For $G_{\square, k}$ defined by $x^2 + y^2 \mid kx^2y^2$, the density $d_{\square, k}$ exists and
\[
   0 \le E_{, k}(P) \ll_k \frac{\log P}{P^{1/2}},
   \qquad
   0 \le E^{\mathrm{ht}}_{, k}(P) \ll_k \frac{\log P}{P}.
\]
By contrast, the non-squarefree relation $(x + y)^2 \mid kx^2y^2$ is equivalent to $x + y \mid k_0 xy$ (with $k_0 = \prod_{p^a \| k} p^{\lfloor a/2 \rfloor}$), which lies in the critical logarithmic regime $(\log P)^{-\gamma}$.
\item \emph{(Indefinite linear barrier: $x - y \mid xy$.)} For $G_-$ defined by $|x - y| \mid xy$:
\begin{itemize}
\item \textbf{(a)} $\alpha(G_-[N]) = \lceil N/2 \rceil$ for every $N \ge 1$, so $d_- = 1/2$.
\item \textbf{(b)} For every $P \ge 2$, $D_-(P) > 1/2$ strictly (with explicit quadratic-reciprocity witness $2^a r$ where $a = \frac{q_1 - 1}{2}\frac{q_2 - 1}{2}$ for primes $q_1 \equiv 7$, $q_2 \equiv 3 \pmod 8$ exceeding $P$), and under height truncation
\[
     E^{\mathrm{ht}}_-(P) \ge \frac{4}{3 \cdot 2^{\lfloor \log_2 P \rfloor + 1}} \prod_{p \le P}\left(1 - \frac{1}{p}\right) \gg \frac{1}{P\log P}.
\]
\item \textbf{(c)} On the height-$1$ difference ray $u = v + 1$ ($x = t(v+1), y = tv$), dropping the fourth factor $h = u - v = 1$ pushes the first-moment Rankin Euler-product exponent at $\Omega \le d\log\log R$ ($d \ge 1$) to
\[
\begin{aligned}
&\inf_{z \in (0, 1]} \bigl(-2d\log z + z^2 + 2z - 2\bigr) \\
&\quad \ge \inf_{z \in (0, 1]} \bigl(-2\log z + z^2 + 2z - 2\bigr) \\
&\quad = 0.580457638869\ldots > 0,
\end{aligned}
\]
attained at $z = (\sqrt{5}-1)/2$. Hence the critical Rankin first-moment upper-bound mechanism of Theorem 1.2 fails structurally on $G_-$.

\end{itemize}
\end{enumerate}
\end{theorem}

\begin{theorem}[Universality of $\gamma$ and Finite-Gadget Lifting for $\alpha x + \beta y \mid kxy$]

Let $\alpha, \beta \ge 1$ be coprime integers and $k \ge 1$, and let $G_{\alpha,\beta,k}$ be the undirected graph on $\mathbb{N}$ with edge $\{x, y\}$ ($x \ne y$) whenever $\alpha x + \beta y \mid kxy$ or $\beta x + \alpha y \mid kxy$.

\begin{enumerate}
\item \emph{(Universal sharp upper bound.)} For every coprime pair $(\alpha, \beta)$ and every $k \ge 1$, the density $d_{\alpha,\beta,k}$ exists and
\[
   0 \le E_{\alpha,\beta,k}(P) \ll_{\alpha,\beta,k} (\log P)^{-\gamma},
   \qquad \gamma = 0.0033381943530421\ldots
\]
(and the same bound holds for $E^{\mathrm{ht}}_{\alpha,\beta,k}(P)$).
\item \emph{(Matching lower bound via odd-prime and $P_3$ gadgets.)} The matching lower bound $E_{\alpha,\beta,k}(P) \ge (\log P)^{-\gamma - o(1)}$ as $P \to \infty$ --- and therefore the exact exponent $\lim_{P \to \infty} \frac{-\log E_{\alpha,\beta,k}(P)}{\log\log P} = \gamma$ --- holds in each of the following cases:
\begin{itemize}
\item \textbf{(Case A: $2 \mid \alpha\beta$.)} For \textbf{every} integer $k \ge 1$ ($100\%$ of positive integers).
\item \textbf{(Case B: $2 \nmid \alpha\beta$ and $2 \mid k$.)} For \textbf{every} even integer $k \ge 2$ ($100\%$ of even integers).
\item \textbf{(Case C1: $2 \nmid \alpha\beta$ and $2 \nmid k$, 1-leaf.)} Whenever $(2\alpha + \beta) \nmid k$ and $(\alpha + 2\beta) \nmid k$.
\item \textbf{(Case C2: $2 \nmid \alpha\beta$ and $2 \nmid k$, $P_3$ gadget.)} Whenever $(2\alpha + \beta) \mid k$ or $(\alpha + 2\beta) \mid k$, while $(4\alpha + \beta), (\alpha + 4\beta) \nmid k$ and $(4\alpha + 3\beta), (3\alpha + 4\beta) \nmid 3k$.
\end{itemize}
\item \emph{(Finite-Gadget Lifting Theorem and Monotonicity Corollary for Erd\H{o}s \#327.)} Set $\alpha = \beta = 1$ ($G_k := G_{1,1,k}$), and let $k \ge 1$ be odd.
\begin{itemize}
\item \textbf{(Lifting):} If there exists an integer $M_0 \ge 2$ such that the finite induced subgraph $G_k[M_0]$ on $\{1, \dots, M_0\}$ has a \textbf{unique maximum independent set} $L \subseteq [M_0]$ containing at least one \textbf{even} vertex $\mu \in L$, then $E_k(P) \ge (\log P)^{-\gamma - o(1)}$ as $P \to \infty$, so $E_k(P) = (\log P)^{-\gamma + o(1)}$.
\item \textbf{(Monotonicity):} Consequently, if an odd seed $k_0 \ge 1$ satisfies this finite hypothesis at $(M_0, L, \mu)$, then $E_k(P) = (\log P)^{-\gamma + o(1)}$ holds for \textbf{every} odd multiple $k$ of $k_0$ such that $L$ remains independent in $G_k[M_0]$, i.e., $\frac{i + j}{\gcd(i + j, ij)} \nmid k$ for all distinct $i, j \in L$.
\end{itemize}
\item \emph{(Corollary for Erd\H{o}s--Graham Problem \#327 --- four-scale density $97.5136\%$.)} Combining Cases B, C1, C2 (density $199/210 \approx 94.7619\%$) with Theorem 1.2(3) applied to four pairwise-disjoint dyadic finite-gadget classes --- $G_{21}[8]$ ($+32/3003 \approx 1.0656\%$), $G_{15}[16]$ ($+540672/33393355 \approx 1.6191\%$), $G_{465}[32]$ ($+0.039578\ldots\%$), and $\{G_{1197}[64], G_{3717}[64], G_{3843}[64]\}$ ($+0.027473\ldots\%$) --- establishes the exact prime-truncation exponent $\gamma$ on a periodic family of integers $k \ge 1$ of exact rational natural density
\[
   \delta_{327} = 0.975136577725368\ldots > 97.5136\%,
\]
covering every $k \in \{1, \dots, 62\}$ (smallest excluded multiplier $k = 63$), improving the density $88/105 \approx 83.81\%$ of~\cite{Keraitis35II}.

\end{enumerate}
\end{theorem}

\begin{theorem}[Unit-Fraction Triple Hypergraph $\frac{1}{x} + \frac{1}{y} = \frac{1}{z}$ and $m$-Term Sums]

Let $H_{\mathrm{UF}}$ be the $3$-uniform hypergraph on $\mathbb{N}$ whose hyperedges are triples $\{x, y, z\}$ of distinct positive integers satisfying $\frac{1}{x} + \frac{1}{y} = \frac{1}{z}$ (up to permutation), parameterized bijectively by $(x, y, z) = (ta(a+b), tb(a+b), tab)$ with $t \ge 1$, $a > b \ge 1$, $\gcd(a, b) = 1$. Define
\[
d_{\mathrm{UF}}(w) := 2w^2 + w^3,
\qquad
F_{\mathrm{UF}}(w) := 3I(w^2) + I(w^3) - 1.
\]

\begin{enumerate}
\item \emph{(Optimized Rankin upper bound, refining~\cite{Jiang26,Howe26,Khanukov26}.)} The densities $D_{\mathrm{UF}}(P)$ and $d_{\mathrm{UF}}$ exist (cf. Khanukov~\cite{Khanukov26}, who also gives a rate for truncated problems, Jiang et al.~\cite{Jiang26}, and Howe--Huffman--Kohlmeyer--Kruer~\cite{Howe26}, who obtained an explicit $(\log P)^{-1/140}$ removal estimate), and our optimized Rankin sieve improves the exponent strictly above $1/140 = 0.00714285\ldots$ to
\[
   0 \le E_{\mathrm{UF}}(P) \ll (\log P)^{-\gamma_{\mathrm{UF}}},
\]
where $\gamma_{\mathrm{UF}} := I(d_0^{\mathrm{UF}}) = F_{\mathrm{UF}}(w_0) = 0.0072145846077096\ldots$, determined by the unique root $w_0 = 0.6507435864139229\ldots$ of $F_{\mathrm{UF}}(w) = I(d_{\mathrm{UF}}(w))$ in $(0.6, 0.7)$, with $d_0^{\mathrm{UF}} = d_{\mathrm{UF}}(w_0) = 1.1225030049039736\ldots$.
\item \emph{(R3 direct-isolation lower bound.)} Let $w_* = 0.5925367768584525\ldots$ be the unique positive root of $2w^2 + w^3 = 1/\log 3 = 0.9102392266268373\ldots$, and set
\[
   \gamma_{\mathrm{iso}} := F_{\mathrm{UF}}(w_*) = 0.3095607684793974\ldots.
\]
Then
\[
   E_{\mathrm{UF}}(P) \ge (\log P)^{-\gamma_{\mathrm{iso}} - o(1)} \qquad (P \to \infty).
\]
Moreover, over the closed variational class of measurable scale-dependent prime-density profiles $(\tau(u), \alpha(u), \beta(u), \eta(u))$ on $u = \frac{\log\log p}{\log\log P} \in [0, 1]$ satisfying $\int_0^v (d_*(u)\log 3 - 1)\,du \le 0$ for all $v \in [0, 1]$ and $* \in \{x, y, z\}$ (the closure of the strictly subcritical R3 domain $d_* < 1/\log 3$ on which the isolation tail converges), the constant boundary profile $(w_*^3, w_*^2, w_*^2, w_*^2)$ uniquely minimizes the construction exponent $\int_0^1 (I(\tau) + I(\alpha) + I(\beta) + I(\eta))\,du - 1$, and taking the limit $w \uparrow w_*$ of strictly subcritical constant profiles attains this minimum $\gamma_{\mathrm{iso}}$ (optimal within the R3-based tilted direct-isolation construction).
\item \emph{($m$-term unit-fraction sums, $m \ge 3$.)} For $m \ge 2$ and $k \ge 1$, let $H_{m,k}$ be the $m$-uniform hypergraph defined by $e_{m-1}(x_1, \dots, x_m) \mid kx_1\cdots x_m$ (equivalently $\sum_{i=1}^m \frac{1}{x_i} \in \frac{k}{\mathbb{N}}$). Writing $D = \operatorname{lcm}(x_1, \dots, x_m)$, $y_i = D/x_i$, and $L = \operatorname{lcm}(y_1, \dots, y_m)$, let $H_{m,k}^{\mathrm{pw}} \subseteq H_{m,k}$ be the pairwise-coprime dual subhypergraph where $\gcd(y_i, y_j) = 1$ ($i \ne j$) and $\gcd(\sum_{i=1}^m y_i, L) = 1$.
\begin{itemize}
\item \textbf{(a) Pairwise-coprime upper bound:} For every $m \ge 2$ and $k \ge 1$, $d_{m,k}^{\mathrm{pw}}$ exists and
\[
     0 \le E_{m,k}^{\mathrm{pw}}(P) \ll_{m,k} (\log P)^{-\gamma_m},
\]
where $\gamma_m := I(d_m(z_m)) = F_m(z_m)$ with $d_m(z) := (m-1)z^{m-1} + 2z^m$ and $F_m(z) := mI(z^{m-1}) + 2I(z^m) - 1$ ($\gamma_2 = 0.0033381\ldots$, $\gamma_3 = 0.1466139\ldots$, $\gamma_4 = 0.3844048\ldots$, $\gamma_5 = 0.6656497\ldots$, $\gamma_6 = 0.9739743\ldots$).
\item \textbf{(b) Full $3$-term GCD-cancellation barrier:} On the full hypergraph $H_{3,k}$, pairwise GCD cancellations $d_{ij} = \gcd(y_i, y_j)$ and $g_h = \gcd(y_1 + y_2 + y_3, L)$ multiply the dyadic height-$R$ hyperedge density by $(\log R)^6$, forcing the first-moment Rankin Euler-product exponent at $d \ge 1$ to satisfy
\[
\begin{aligned}
&\inf_{z \in (0, 1]} \bigl(-3d\log z + 2z^3 + 6z^2 + 3z - 4\bigr) \\
&\quad \ge \inf_{z \in (0, 1]} \bigl(-3\log z + 2z^3 + 6z^2 + 3z - 4\bigr) \\
&\quad = 1.015157616227\ldots > 0.
\end{aligned}
\]

\end{itemize}
\end{enumerate}
\end{theorem}

\begin{theorem}[Hypergraph Shadow-Matching-Deficit Lemma and Barriers]

\begin{enumerate}
\item \emph{(Generalized Hypergraph Shadow-Matching-Deficit Lemma.)} Let $H = (V, \mathcal{E})$ be any finite hypergraph (of arbitrary, possibly mixed uniformity), let $\mathcal{G}$ be a family of pairwise vertex-disjoint nonempty subsets $V_g \subseteq V$ such that each $H[V_g]$ has a \textbf{unique maximum independent set} $L_g \subseteq V_g$, and set $C_g := V_g \setminus L_g$, $L_{\mathrm{all}} := \bigcup_{g \in \mathcal{G}} L_g$, and $Y := V \setminus \bigcup_{g \in \mathcal{G}} V_g$. Assume:
\begin{itemize}
\item \textbf{(H1*)} $L_{\mathrm{all}}$ is independent in $H$ (no $e \in \mathcal{E}$ satisfies $e \subseteq L_{\mathrm{all}}$);
\item \textbf{(H2*)} Every hyperedge $e \in \mathcal{E}$ intersecting $L_g$ either satisfies $e \subseteq V_g$ or satisfies $e \subseteq L_g \cup Y$ with $e \cap Y \ne \emptyset$.

Define the family of \textbf{external shadows} $\mathcal{P} := \{e \cap Y : e \in \mathcal{E},\; e \not\subseteq V_g,\; e \cap L_g \ne \emptyset \text{ for some } g \in \mathcal{G}\}$, and form the bipartite shadow-incidence graph $\mathcal{B}^* = (\mathcal{G}, \mathcal{P}; E_{\mathcal{B}^*})$ with $(g, p) \in E_{\mathcal{B}^*}$ iff there exists $e \in \mathcal{E}$ with $e \cap L_g \ne \emptyset$ and $e \cap Y = p$. Let $M$ be \textbf{any maximum-cardinality matching} of $\mathcal{B}^*$, and let $\mathcal{F} \subseteq \mathcal{G}$ be the set of $M$-unmatched (free) groups. Then for every independent set $A \subseteq V$ of $H$,
\[
   \alpha(H) - |A| \ge \#\bigl\{g \in \mathcal{F} : L_g \not\subseteq A\bigr\}.
\]
\end{itemize}
\item \emph{(Explicit $7$-vertex counterexample to single-vertex matching.)} There exists a $7$-vertex, $3$-edge $3$-uniform hypergraph $H_7$ with $\mathcal{G} = \{\{x_1\}, \{x_2\}\}$ and $Y_{\mathrm{hi}} = \{y_1\}$ such that every hyperedge hitting $L_{\mathrm{all}}$ contains $y_1$, the maximum single-vertex matching $M = \{(\{x_2\}, y_1)\}$ of $(\mathcal{G}, Y_{\mathrm{hi}})$ leaves $\mathcal{F} = \{\{x_1\}\}$ free, and yet there is an independent set $A$ with $x_1 \notin A$ and $|A| = 5 = \alpha(H_7)$, yielding $\alpha(H_7) - |A| = 0 < 1 = \#\{g \in \mathcal{F} : L_g \not\subseteq A\}$.
\item \emph{(Quantitative compression barrier for unweighted shadow-pair matching in $\frac{1}{x} + \frac{1}{y} = \frac{1}{z}$.)} In $H_{\mathrm{UF}}$, every external shadow pair $p = \{y', z'\} \in \mathcal{P}$ ($y' \ne z'$) satisfies $\deg_{\mathcal{B}^*}(p) \le 2$, whence $|\mathcal{P}| \ge \frac{1}{2}|E_{\mathcal{B}^*}|$ (no asymptotic compression). Furthermore, fix any $\theta \in (0, 1)$, $\varepsilon > 0$, and $U \ge 100$. For all sufficiently large $P$ (depending on $\theta, \varepsilon, U$) and all sufficiently large $N$ (depending on $P$), even after deleting all vertices $v \in [N]$ with $\Omega_{(2U,P]}(v) \ge d_0^{\mathrm{UF}}\log\log P$, the number of surviving low-$\Omega$ old triples in $H_{\mathrm{UF},P}[N]$ with reduced coordinates $a', b', a' + b' \le 2\exp((\log P)^\theta)$ is bounded below by $N (\log P)^{G(\theta) - \varepsilon}$, where
\[
   G(\theta) := \max_{0 < c < d_0^{\mathrm{UF}}/(2\theta)} \bigl(\theta - I(d_0^{\mathrm{UF}} - 2\theta c) - 3\theta I(c)\bigr)
\]
satisfies $G(0) = -\gamma_{\mathrm{UF}}$, $G'(0^+) = 3(d_0^{\mathrm{UF}})^{2/3} - 2 = +1.240258035020\ldots > 1 + 2\log d_0^{\mathrm{UF}} = +1.231122035210\ldots > 0$, and $G(0.43) \ge +0.227021369379\ldots$, exceeding $|\mathcal{G}| \approx N(\log P)^{-\gamma_{\mathrm{UF}}}$ by a factor $(\log P)^{+0.234235953987\ldots} \to \infty$.

\end{enumerate}
\end{theorem}

\subsection{Summary of Prime-Truncation Regimes}

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{3.5cm}p{1.6cm}p{1.9cm}p{2.4cm}p{2.6cm}p{2.5cm}@{}}
\toprule
\textbf{Problem / Hypergraph} & \textbf{Excess $e$, $\deg F$, $m$} & \textbf{Regime} & \textbf{Upper Bound on $E(P)$} & \textbf{Lower Bound on $E(P)$} & \textbf{Status} \\
\midrule
Positive $F(x,y) \mid kM(x,y)$ ($r \ge 2$) & $e=1, r \ge 2, m=2$ & Subcritical & $\ll P^{-(r-1)/r}$ (ht: $P^{-(r-1)}$) & $\ge 0$ & Theorem 1.1(2a) \\
Sqfree linear prod. $F(x,y) \mid kM(x,y)$ & $e=1, r \ge 2, m=2$ & Subcritical & $\ll (\log P) P^{-(r-1)}$ & $\ge 0$ & Theorem 1.1(2b) \\
$x^2 + y^2 \mid kx^2y^2$ & $e=2, r=2, m=2$ & Subcritical ($\mathbb{Z}[i]$) & $\ll P^{-1/2}\log P$ (ht: $P^{-1}\log P$) & $\ge 0$ & Theorem 1.1(3) \\
$\alpha x + \beta y \mid kxy$ ($2 \mid \alpha\beta$, all $k$) & $e=1, r=1, m=2$ & Critical (exact) & $\ll (\log P)^{-\gamma}$ & $\ge (\log P)^{-\gamma - o(1)}$ & Theorem 1.2(2) (100\% $k$) \\
$\alpha x + \beta y \mid kxy$ ($2 \nmid \alpha\beta, 2 \mid k$) & $e=1, r=1, m=2$ & Critical (exact) & $\ll (\log P)^{-\gamma}$ & $\ge (\log P)^{-\gamma - o(1)}$ & Theorem 1.2(2) (100\% even $k$) \\
Erd\H{o}s \#327 ($x + y \mid kxy$) & $e=1, r=1, m=2$ & Critical (exact) & $\ll (\log P)^{-\gamma}$ & $\ge (\log P)^{-\gamma - o(1)}$ & $97.513657\ldots\%$ of $k$ (all $k \le 62$) \\
$x - y \mid xy$ (indefinite linear) & $e=1, r=1, m=2$ & Indefinite barrier & Rankin min $+0.5804\ldots > 0$ & $D_-(P) > 1/2$ (ht: $\gg (P\log P)^{-1}$) & Theorem 1.1(4) \\
$\frac{1}{x} + \frac{1}{y} = \frac{1}{z}$ & $m=3$ & Critical hypergraph & $\ll (\log P)^{-0.007214\ldots}$ & $\ge (\log P)^{-0.309560\ldots - o(1)}$ & Theorem 1.3(1--2), 1.4 \\
$H_{m,k}^{\mathrm{pw}}$ ($m \ge 3$, pairwise-coprime) & $m \ge 3$ & Critical hypergraph & $\ll (\log P)^{-\gamma_m}$ & $\ge 0$ & Theorem 1.3(3a) \\
Full $e_2(x_1,x_2,x_3) \mid kx_1x_2x_3$ & $m=3$ & GCD-inflation barrier & Rankin min $+1.0151\ldots > 0$ & $\ge 0$ & Theorem 1.3(3b) \\
\bottomrule
\end{tabular}
\caption{Summary of prime-truncation regimes across homogeneous divisibility graphs and hypergraphs.}
\label{tab:summary}
\end{table}

\section{\texorpdfstring{General Machinery: Fiber Existence, Dimension-$m$ Box Sieve, and Sieve Fundamental Lemma}{General Machinery: Fiber Existence, Dimension-m Box Sieve, and Sieve Fundamental Lemma}}

\subsection{\texorpdfstring{Universal Existence of $D(P)$ and $D^{\mathrm{ht}}(P)$}{Universal Existence of D(P) and D^ht(P)}}

\begin{lemma}[Universal existence of truncated densities]
Let $H$ be any $m$-uniform homogeneous divisibility hypergraph as in \S1.1, and fix $P \ge 2$. Then both the prime-truncated density $D(P) = \lim_{N \to \infty} \alpha(H_P[N])/N$ and the height-truncated density $D^{\mathrm{ht}}(P) = \lim_{N \to \infty} \alpha(H^{(P)}[N])/N$ exist.

\end{lemma}

\begin{proof}
First consider prime truncation $H_P$. Every integer $n \ge 1$ factors uniquely as $n = s \cdot r$ with $s \in \mathcal{S}_P$ and $r \in \mathcal{R}_P$. By definition of $H_P$, every hyperedge of $H_P$ lies inside a single fiber $\mathcal{F}_r := \{sr : s \in \mathcal{S}_P\}$ ($r \in \mathcal{R}_P$), and the induced subhypergraph $H_P[\mathcal{F}_r \cap [N]]$ is canonically isomorphic (via $s \mapsto sr$) to $H_P[\mathcal{S}_P \cap [\lfloor N/r \rfloor]]$. Define the prefix increments on $\mathcal{S}_P$:
\[
e_s^{(P)} := \alpha\bigl(H_P[\mathcal{S}_P \cap [s]]\bigr) - \alpha\bigl(H_P[\mathcal{S}_P \cap [s-1]]\bigr) \in \{0, 1\}
\qquad (s \in \mathcal{S}_P).
\]
Then for every $N \ge 1$,
\[
\begin{aligned}
&\alpha(H_P[N]) = \sum_{r \in \mathcal{R}_P} \alpha\bigl(H_P[\mathcal{S}_P \cap [\lfloor N/r \rfloor]]\bigr) \\
&\quad = \sum_{r \in \mathcal{R}_P} \sum_{\substack{s \in \mathcal{S}_P \\ sr \le N}} e_s^{(P)} \\
&\quad = \sum_{s \in \mathcal{S}_P} e_s^{(P)} \cdot \#\bigl\{r \in \mathcal{R}_P : r \le N/s\bigr\}.
\end{aligned}
\]
For each fixed $s \in \mathcal{S}_P$, the indicator $\mathbf{1}_{r \in \mathcal{R}_P}$ is periodic modulo $\Pi_P := \prod_{p \le P} p$ with exact density $\phi(\Pi_P)/\Pi_P = \prod_{p \le P}(1 - 1/p)$, so
\[
\begin{aligned}
&\frac{1}{N} \#\{r \in \mathcal{R}_P : r \le N/s\} \\
&\quad = \frac{1}{s} \prod_{p \le P}\left(1 - \frac{1}{p}\right) + O_P\left(\frac{1}{N}\right) \\
&\quad \longrightarrow \frac{1}{s}\prod_{p \le P}\left(1 - \frac{1}{p}\right) \\
&\quad \qquad (N \to \infty).
\end{aligned}
\]
Moreover, for every $N \ge 1$ and $s \in \mathcal{S}_P$, the summand $e_s^{(P)} \cdot \frac{1}{N}\#\{r \in \mathcal{R}_P : r \le N/s\}$ is bounded uniformly by $1/s$, and $\sum_{s \in \mathcal{S}_P} 1/s = \prod_{p \le P}(1 - 1/p)^{-1} < \infty$. By dominated convergence,
\[
\begin{aligned}
&D(P) = \lim_{N \to \infty} \frac{\alpha(H_P[N])}{N} \\
&\quad = \prod_{p \le P}\left(1 - \frac{1}{p}\right) \sum_{s \in \mathcal{S}_P} \frac{e_s^{(P)}}{s}
\end{aligned}
\]
exists.

For height truncation $H^{(P)}$, let $M_P := \max\bigl(P,\, \max_{\ell} \max_{1 \le u_i \le P} |F_\ell(u_1, \dots, u_m)|\bigr) < \infty$. For any hyperedge $\{x_1, \dots, x_m\}$ of $H^{(P)}$, write $x_i = g u_i$ with $\gcd(u_1, \dots, u_m) = 1$ and $\max_i u_i \le P \le M_P$. Then every prime factor of each $u_i$ and of every nonzero $|F_\ell(u_1, \dots, u_m)|$ is $\le M_P$, so all $x_i$ share the same $M_P$-rough part $r \in \mathcal{R}_{M_P}$, and each divisibility relation $F_\ell(u) \mid k_\ell g^{e_\ell} M_\ell(u)$ depends only on the $M_P$-smooth part of $g$ (when $F_\ell(u) = 0$, the predicate reduces to $M_\ell(u) = 0$, independently of $g$). Thus $H^{(P)}$ decomposes into $M_P$-rough fibers $\mathcal{F}'_r = \{sr : s \in \mathcal{S}_{M_P}\}$ on each of which $H^{(P)}[\mathcal{F}'_r \cap [N]] \cong H^{(P)}[\mathcal{S}_{M_P} \cap [\lfloor N/r \rfloor]]$, and the identical dominated-convergence argument yields the existence of $D^{\mathrm{ht}}(P)$.
\end{proof}

\subsection{\texorpdfstring{Dimension-$m$ Dyadic Weighted Box Sieve}{Dimension-m Dyadic Weighted Box Sieve}}

We record the $m$-dimensional generalization of the dyadic Bonferroni weighted box sieve from~\cite[Lemma 2.1]{Keraitis35II}. Remarkably, the remainder exponent $O_m(\delta/W)$ is \textbf{independent of the dimension $m$}, so the sieve applies without exponent loss in every fixed dimension $m \ge 1$.

\begin{lemma}[Dimension-$m$ weighted box sieve]
Fix integers $m \ge 1$ and $D \ge 1$. Let $\mathcal{B} = \prod_{i=1}^m (X_i, X_i + W_i] \cap \mathbb{Z}^m$ be an integer box with real parameters $X_i \in \mathbb{R}$, $W_i \ge 2$, $W := \min_{1 \le i \le m} W_i \ge 2$, and $\operatorname{vol}(\mathcal{B}) := \prod_{i=1}^m W_i$. For each prime $p \le W_0$ (where $2 \le W_0 \le W$), let $E_{p,1}, \dots, E_{p,r_p} \subseteq (\mathbb{Z}/p\mathbb{Z})^m$ be pairwise disjoint residue subsets with real weights $w_{p,1}, \dots, w_{p,r_p} \in [0, 1]$ (setting $w_p(a) := w_{p,t}$ for $a \in E_{p,t}$ and $w_p(a) := 1$ on $(\mathbb{Z}/p\mathbb{Z})^m \setminus \bigcup_{t=1}^{r_p} E_{p,t}$). Write $\beta_p := \sum_{t=1}^{r_p} (1 - w_{p,t})|E_{p,t}|/p^m$, and assume $\beta_p \le D/p$ for all primes $p \le W_0$. For each $x \in \mathcal{B}$, define
\[
\Phi(x) := \prod_{p \le W_0} w_p(x \bmod p).
\]
Then
\[
\sum_{x \in \mathcal{B}} \Phi(x) \ll_{m, D} \operatorname{vol}(\mathcal{B}) \prod_{p \le W_0} (1 - \beta_p).
\]

\end{lemma}

\begin{proof}
First choose a constant $C_0 = C_0(D) > 2D$ large enough that $\sum_{y < p \le y^2} 1/p \le 1$ for every $y \ge C_0$ (by Mertens' theorem, $\sum_{y < p \le y^2} 1/p = \log 2 + o(1) < 1$).

\textbf{Step 1 (Normalization of small primes $p \le C_0$).} For each prime $p \le C_0$, let $M_p := \max_{a \in (\mathbb{Z}/p\mathbb{Z})^m} w_p(a) \in [0, 1]$. If $M_p = 0$ for some $p \le C_0$, then $\Phi(x) \equiv 0$ and $1 - \beta_p = 0$, so the bound reduces to $0 \le 0$. Otherwise $M_p > 0$ for all $p \le C_0$; dividing $w_p(a)$ by $M_p$ multiplies both $\Phi(x)$ and $1 - \beta_p = p^{-m}\sum_a w_p(a)$ by the same positive factor $M_p^{-1}$. The normalized weights $\tilde{w}_p(a) := w_p(a)/M_p \in [0, 1]$ attain the value $1$ on at least one residue class mod $p$, so $1 - \tilde{\beta}_p = p^{-m}\sum_a \tilde{w}_p(a) \ge p^{-m} \ge C_0^{-m} \gg_{m,D} 1$. Dropping the factors $\tilde{w}_p(x \bmod p) \le 1$ for $p \le C_0$ therefore loses at most $\prod_{p \le C_0} C_0^m = O_{m,D}(1)$ relative to $\prod_{p \le C_0}(1 - \tilde{\beta}_p)$.

\textbf{Step 2 (Top-tail cutoff $W_1 := W_0^{\epsilon(D)}$).} Set $\epsilon(D) := \frac{1}{4(40D + 4)}$ and $W_1 := W_0^{\epsilon(D)}$. If $W_1 \le C_0$, then $W_0 = O_D(1)$ and dropping all primes $p \le W_0$ (after Step 1) gives the trivial bound $|\mathcal{B}| \le 2^m \operatorname{vol}(\mathcal{B}) \ll_{m,D} \operatorname{vol}(\mathcal{B})\prod_{p \le W_0}(1 - \beta_p)$ since $1 - \beta_p \ge 1 - D/p \ge 1/2$ for $p > C_0$. Assume henceforth that $W_1 > C_0$. Dropping the primes $p \in (W_1, W_0]$ from $\Phi(x)$ increases the sum while losing at most
\[
\begin{aligned}
&\prod_{W_1 < p \le W_0} (1 - \beta_p)^{-1} \\
&\quad \le \prod_{W_1 < p \le W_0} \left(1 - \frac{D}{p}\right)^{-1} \\
&\quad \ll_D \left(\frac{\log W_0}{\log W_1}\right)^D \\
&\quad = \epsilon(D)^{-D} = O_D(1).
\end{aligned}
\]

\textbf{Step 3 (Dyadic Bonferroni sieve on $(C_0, W_1]$).} Partition the primes in $(C_0, W_1]$ into blocks $\mathcal{I}_l := \bigl(\max(C_0, W_1^{2^{-l}}),\, W_1^{2^{-(l-1)}}\bigr]$ for $l = 1, 2, \dots, L_0$, where $L_0$ is the smallest integer with $W_1^{2^{-L_0}} \le C_0$. Set $P_l := \prod_{p \in \mathcal{I}_l} p$ and $\eta_p(x) := 1 - w_p(x \bmod p) \in [0, 1]$. For every integer $r_l \ge 1$, the truncated Bonferroni inequality gives
\[
\begin{aligned}
&\prod_{p \in \mathcal{I}_l} (1 - \eta_p(x)) \\
&\quad \le \sum_{\substack{\delta \mid P_l \\ \omega(\delta) \le 2r_l}} \mu(\delta) \prod_{p \mid \delta} \eta_p(x).
\end{aligned}
\]
Choose $r_l := \lceil 4D \cdot 2^{l/2} \rceil$ for each $l = 1, \dots, L_0$. Multiplying across all $l = 1, \dots, L_0$ yields
\[
\prod_{C_0 < p \le W_1} w_p(x \bmod p) \le \sum_{\delta \in \mathcal{D}} \mu(\delta) \prod_{p \mid \delta} \eta_p(x),
\]
where $\mathcal{D}$ consists of squarefree $\delta \mid \prod_{C_0 < p \le W_1} p$ with $\omega(\delta \cap \mathcal{I}_l) \le 2r_l$ for each $l$. Since $2r_l \le 8D \cdot 2^{l/2} + 2$ and $\sum_{l=1}^\infty 2^{l/2} \cdot 2^{-(l-1)} = \frac{2}{\sqrt{2} - 1} < 5$ while $\sum_{l=1}^\infty 2^{-(l-1)} = 2$, every $\delta \in \mathcal{D}$ satisfies
\[
\begin{aligned}
&\delta \le \prod_{l=1}^{L_0} \bigl(W_1^{2^{-(l-1)}}\bigr)^{2r_l} \\
&\quad \le W_1^{8D \cdot 5 + 2 \cdot 2} = W_1^{40D + 4} = W_0^{1/4} \le W^{1/4}.
\end{aligned}
\]

Summing over $x \in \mathcal{B}$ and interchanging summations: for each $\delta \in \mathcal{D}$ and each residue class $a \in (\mathbb{Z}/\delta\mathbb{Z})^m$, the number of $x \in \mathcal{B}$ with $x \equiv a \pmod \delta$ is
\[
\begin{aligned}
&\prod_{i=1}^m \left(\frac{W_i}{\delta} + O(1)\right) \\
&\quad = \frac{\operatorname{vol}(\mathcal{B})}{\delta^m} \left(1 + O_m\left(\frac{\delta}{W}\right)\right) \\
&\quad \qquad (\text{since } \delta \le W^{1/4} \le W).
\end{aligned}
\]
Summing $\prod_{p \mid \delta} \eta_p(a \bmod p)$ over $a \in (\mathbb{Z}/\delta\mathbb{Z})^m$ by CRT gives $\delta^m \prod_{p \mid \delta} \beta_p$, whence
\[
\begin{aligned}
&\sum_{x \in \mathcal{B}} \prod_{C_0 < p \le W_1} w_p(x \bmod p) \\
&\quad \le \operatorname{vol}(\mathcal{B}) \prod_{l=1}^{L_0} \left(\sum_{\substack{\delta \mid P_l \\ \omega(\delta) \le 2r_l}} \mu(\delta) \prod_{p \mid \delta} \beta_p\right) \\
&\quad + O_m\left(\frac{\operatorname{vol}(\mathcal{B})}{W} \sum_{\delta \in \mathcal{D}} \delta \prod_{p \mid \delta} \beta_p\right).
\end{aligned}
\]
In block $l$, $S_l := \sum_{p \in \mathcal{I}_l} \beta_p \le D \sum_{p \in \mathcal{I}_l} 1/p \le D$ (by choice of $C_0$). Since $2r_l \ge 8D \cdot 2^{l/2} \ge 8S_l$, the block truncation error is
\[
\begin{aligned}
&\sum_{\substack{\delta \mid P_l \\ \omega(\delta) > 2r_l}} \prod_{p \mid \delta} \beta_p \\
&\quad \le \sum_{j > 2r_l} \frac{S_l^j}{j!} \\
&\quad \le 2 \left(\frac{e S_l}{2r_l}\right)^{2r_l} \\
&\quad \le 2 \left(\frac{e}{8 \cdot 2^{l/2}}\right)^{8D \cdot 2^{l/2}} \\
&\quad \ll_D e^{-c_D 2^{l/2}} \prod_{p \in \mathcal{I}_l} (1 - \beta_p)
\end{aligned}
\]
(using $\prod_{p \in \mathcal{I}_l}(1 - \beta_p) \ge \exp(-2S_l) \ge e^{-2D}$ since $\beta_p \le D/p < 1/2$). The product of $(1 + O_D(e^{-c_D 2^{l/2}}))$ over all $l \ge 1$ is $O_D(1)$. Finally, the remainder term is bounded by
\[
\begin{aligned}
&\frac{1}{W} \sum_{\delta \in \mathcal{D}} \delta \prod_{p \mid \delta} \beta_p \\
&\quad \le \frac{W_0^{1/4}}{W} \prod_{C_0 < p \le W_1} \left(1 + \frac{D}{p}\right) \\
&\quad \ll_D W^{-3/4} (\log W_0)^D \ll_D \prod_{C_0 < p \le W_1} (1 - \beta_p),
\end{aligned}
\]
since $\prod_{C_0 < p \le W_1}(1 - \beta_p) \gg_D (\log W_0)^{-D}$ and $W \ge W_0$. Combining Steps 1--3 completes the proof.
\end{proof}

\emph{(Remark: Setting $w_t = 0$ on forbidden sets $E_{p,t}$ recovers an upper sieve of dimension $D$ without any $\log$ loss; setting $w_t = z^{c_t} \in (0, 1)$ gives the exact Rankin-weighted upper sieve used in Theorems 1.2 and 1.3.)}

\subsection{Fundamental Lemma of Sieve Theory}

For our skewed $3$-line lower sieves and $4$-line collision upper sieves, we invoke the combinatorial fundamental lemma of sieve theory (Tao~\cite[Lemma 17]{Tao15}; Friedlander--Iwaniec~\cite[Lemma 6.8]{FI10}).

\begin{theorem}[Fundamental lemma of sieve theory]
Let $\kappa \ge 1$ and $K_0 \ge 1$. Let $g$ be a multiplicative function on squarefree integers with $0 \le g(p) < 1$ for all primes $p$, satisfying the dimension condition
\[
\prod_{w_1 \le p < w_2} \bigl(1 - g(p)\bigr)^{-1} \le \left(\frac{\log w_2}{\log w_1}\right)^\kappa \left(1 + \frac{K_0}{\log w_1}\right)
\qquad (2 \le w_1 < w_2). \tag{FL-dim}
\]
Let $z_* \ge 2$ and $\mathcal{D} = z_*^{s_*} \ge z_*$ with $s_* \ge 1$. Then there exist sieve weights $\lambda^\pm_\delta \in [-1, 1]$ supported on squarefree $\delta < \mathcal{D}$ with all prime factors $< z_*$ such that for every integer $n \ge 1$,
\[
\sum_{\delta \mid n} \lambda^-_\delta \le \mathbf{1}_{(n,\, \prod_{p < z_*} p) = 1} \le \sum_{\delta \mid n} \lambda^+_\delta,
\]
and
\[
\sum_{\delta < \mathcal{D}} \lambda^-_\delta g(\delta) \ge V(z_*)\bigl(1 - O_{\kappa, K_0}(e^{-s_*})\bigr),
\qquad
\sum_{\delta < \mathcal{D}} \lambda^+_\delta g(\delta) \le V(z_*)\bigl(1 + O_{\kappa, K_0}(e^{-s_*})\bigr),
\]
where $V(z_*) := \prod_{p < z_*}(1 - g(p))$.

\end{theorem}

\section{Proof of Theorem 1.1: Subcritical Binary Forms and the Indefinite Barrier}

\subsection{\texorpdfstring{Proof of Theorem 1.1(1) and 1.1(2) (Subcritical $e = 1, r \ge 2$)}{Proof of Theorem 1.1(1) and 1.1(2) (Subcritical e = 1, r >= 2)}}

Part (1) is Lemma 2.1. For Part (2), fix $F, M \in \mathbb{Z}[x, y]$ homogeneous of degrees $r \ge 2$ and $r + 1$ with resultant $R_{F,M} := \operatorname{Res}(F, M) \ne 0$, and fix $k \ge 1$. By Sylvester's resultant identity, there exist homogeneous polynomials $A, B, A', B' \in \mathbb{Z}[x, y]$ such that
\[
A(x, y) F(x, y) + B(x, y) M(x, y) = R_{F,M} x^{2r},
\qquad
A'(x, y) F(x, y) + B'(x, y) M(x, y) = R_{F,M} y^{2r}.
\]
Hence for every pair of coprime positive integers $(u, v)$, since $\gcd(u^{2r}, v^{2r}) = 1$,
\[
\gcd\bigl(F(u, v),\, M(u, v)\bigr) \mid R_{F,M}.
\]
Now let $\{x, y\}$ be any edge of $G_{F,M,k}[N]$ with $F(x, y) \ne 0$ and $F(x, y) \mid kM(x, y)$ (the symmetric orientation $F(y, x) \mid kM(y, x)$ contributes identically). Write $x = gu$, $y = gv$ with $g = \gcd(x, y)$ and $\gcd(u, v) = 1$. Canceling $g^r$ gives $F(u, v) \mid kg M(u, v)$, whence
\[
F(u, v) \mid k |R_{F,M}| g.
\]
Thus $g$ must be a multiple of $|F(u, v)| / \gcd(|F(u, v)|, k|R_{F,M}|) \ge |F(u, v)| / (k|R_{F,M}|)$. Since $g \cdot \max(u, v) = \max(x, y) \le N$, the number of edges $\{x, y\} \subseteq [N]$ arising from a fixed coprime pair $(u, v)$ with $F(u, v) \ne 0$ is at most
\[
\frac{k |R_{F,M}| N}{|F(u, v)| \cdot \max(u, v)}.
\]

\textbf{Proof of (2a) (Positive binary forms).} Since $F(x, y) > 0$ on the compact set $\{(x, y) \in \mathbb{R}_{\ge 0}^2 : \max(x, y) = 1\}$, there exist constants $0 < c_F \le C_F$ such that $c_F \max(u, v)^r \le F(u, v) \le C_F \max(u, v)^r$ for all $u, v \ge 1$.
\begin{itemize}
\item \emph{Height truncation $G^{(P)}$:} Every missing edge $e \in E(G[N]) \setminus E(G^{(P)}[N])$ has $\max(u, v) > P$. Summing over both orientations and all $u, v \ge 1$ with $m = \max(u, v) > P$:
\[
\begin{aligned}
&\#\bigl(E(G[N]) \setminus E(G^{(P)}[N])\bigr) \\
&\quad \le \frac{4k |R_{F,M}| N}{c_F} \sum_{m > P} \sum_{n=1}^m \frac{1}{m^{r+1}} \\
&\quad = \frac{4k |R_{F,M}| N}{c_F} \sum_{m > P} \frac{1}{m^r} \\
&\quad \ll_{F,M,k} \frac{N}{P^{r-1}}.
\end{aligned}
\]
\item \emph{Prime truncation $H_P$:} If $e = \{gu, gv\} \in E(G[N]) \setminus E(H_P[N])$, then some prime $p > P$ divides $u$, $v$, or $F(u, v)$. In particular $\max(u, v, F(u, v)) > P$, which implies $C_F \max(u, v)^r > P$, hence $\max(u, v) > (P / C_F)^{1/r}$. Applying the height-truncation bound at cutoff $P_{\mathrm{eff}} := (P/C_F)^{1/r}$ gives
\[
  \#\bigl(E(G[N]) \setminus E(H_P[N])\bigr) \ll_{F,M,k} \frac{N}{P_{\mathrm{eff}}^{r-1}} \ll_{F,M,k} \frac{N}{P^{(r-1)/r}}.
\]

\end{itemize}
Deleting one endpoint from each missing edge in an optimal independent set of $H_P[N]$ (resp. $G^{(P)}[N]$) yields $\alpha(H_P[N]) - \alpha(G[N]) \ll_{F,M,k} N P^{-(r-1)/r}$ (resp. $N P^{-(r-1)}$) uniformly in $N$. Dividing by $N$, letting $N \to \infty$ via Lemma 2.1, and then letting $P \to \infty$ proves that $d_{F,M,k}$ exists and satisfies both bounds in (2a).

\textbf{Proof of (2b) (Squarefree linear products).} Let $F(x, y) = \prod_{i=1}^r (\alpha_i x - \beta_i y)$ with $r \ge 2$ pairwise non-proportional primitive linear forms over $\mathbb{Z}$. By compactness of $\{(x, y) \in \mathbb{R}_{\ge 0}^2 : \max(x, y) = 1\}$ and non-proportionality of the forms,
\[
c_0 := \frac{1}{2} \min_{\substack{x, y \ge 0 \\ \max(x, y) = 1}} \min_{i \ne j} \max\bigl(|\alpha_i x - \beta_i y|,\, |\alpha_j x - \beta_j y|\bigr) > 0.
\]
Then for every $(u, v) \in \mathbb{N}^2$ with $\max(u, v) = m$ and $F(u, v) \ne 0$, at most one index $i \in \{1, \dots, r\}$ can satisfy $|\alpha_i u - \beta_i v| < c_0 m$, while all other $r - 1$ factors satisfy $|\alpha_j u - \beta_j v| \ge c_0 m$. For fixed $m = \max(u, v)$ (so either $u = m, 1 \le v \le m$, or $v = m, 1 \le u \le m$) and fixed nearest index $i$, let $t := |\alpha_i u - \beta_i v| \ge 1$. When $\alpha_i \beta_i \ne 0$, $t$ takes each positive integer value at most twice on each branch $u = m$ or $v = m$, contributing $\ll \sum_{t=1}^{C_F m} 1/t \ll_F \log(2m)$; when $\beta_i = 0$ (and symmetrically when $\alpha_i = 0$), the branch $u = m$ gives $t = |\alpha_i|m$ at most $m$ times (contributing $\le m/(|\alpha_i|m) \le 1$) and the branch $v = m$ hits each multiple of $|\alpha_i|$ once (contributing $\le \sum_{u=1}^m (|\alpha_i|u)^{-1} \ll \log(2m)$). Therefore,
\[
\begin{aligned}
&\sum_{\substack{1 \le u, v \le m \\ \max(u, v) = m,\; F(u, v) \ne 0}} \frac{1}{|F(u, v)| \cdot m} \\
&\quad \ll_F \frac{1}{m^r} \sum_{t=1}^{C_F m} \frac{1}{t} \\
&\quad \ll_F \frac{\log(2m)}{m^r}.
\end{aligned}
\]
Summing over $m > P$ gives $\#(E(G[N]) \setminus E(G^{(P)}[N])) \ll_{F,M,k} N (\log P) P^{-(r-1)}$. Under \textbf{prime truncation} $H_P$, a prime $p > P$ divides $u v F(u, v) = u v \prod_{i=1}^r (\alpha_i u - \beta_i v)$ if and only if $p$ divides $u$, $v$, or one of the linear factors $\alpha_i u - \beta_i v$, which directly forces $\max(u, v) \ge c_1 P$ (with $c_1 := (1 + \max_i(|\alpha_i| + |\beta_i|))^{-1}$, \textbf{not} $P^{1/r}$!). Hence both $E_{F,M,k}(P)$ and $E^{\mathrm{ht}}_{F,M,k}(P)$ satisfy $O_{F,M,k}((\log P) P^{-(r-1)})$.
\qed

\subsection{\texorpdfstring{Proof of Theorem 1.1(3) (Gaussian-Integer Quadratic $x^2 + y^2 \mid kx^2y^2$)}{Proof of Theorem 1.1(3) (Gaussian-Integer Quadratic x^2 + y^2 | kx^2y^2)}}

Let $x = gu$, $y = gv$ with $\gcd(u, v) = 1$. Then $x^2 + y^2 \mid kx^2y^2 \iff u^2 + v^2 \mid kg^2u^2v^2 \iff u^2 + v^2 \mid kg^2$ (since $\gcd(u^2 + v^2, uv) = 1$). Define the square-root radical $g_0(n) := \prod_{p^a \| n} p^{\lceil a/2 \rceil}$. For every prime $p$, $v_p(u^2 + v^2) \le v_p(k) + 2v_p(g)$ implies $v_p(g) \ge \lceil v_p(u^2 + v^2)/2 \rceil - v_p(k)$, so $g_0(u^2 + v^2) \mid kg$, and hence $g$ is a multiple of at least $g_0(u^2 + v^2)/k$.

For any dyadic scale $M \ge 1$, consider
\[
S(M) := \sum_{\substack{M < \max(u, v) \le 2M \\ \gcd(u, v) = 1}} \frac{1}{M \cdot g_0(u^2 + v^2)}.
\]
Write each $n = u^2 + v^2$ uniquely as $n = s d^2$ with $s$ squarefree and $d \ge 1$, so $g_0(n) = s d = n / d$. Since $\gcd(u, v) = 1$, $u^2 + v^2$ is divisible by neither $4$ nor any prime $p \equiv 3 \pmod 4$, so every prime factor of $d$ satisfies $p \equiv 1 \pmod 4$. Split $S(M) = S_1(M) + S_2(M)$ according to $d \le \sqrt{M}$ versus $d > \sqrt{M}$:

\begin{itemize}
\item \textbf{Range 1 ($d \le \sqrt{M}$).} For each $d \le \sqrt{M}$ supported on primes $p \equiv 1 \pmod 4$, the congruence $u^2 + v^2 \equiv 0 \pmod{d^2}$ with $\gcd(u, v) = 1$ forces $u \equiv \lambda v \pmod{d^2}$ for one of the $2^{\omega(d)}$ solutions $\lambda^2 \equiv -1 \pmod{d^2}$. For each fixed $v \in [1, 2M]$ and each $\lambda$, there are at most $\frac{2M}{d^2} + 1 \le \frac{3M}{d^2}$ choices of $u \in [1, 2M]$ (as $d^2 \le M$). Using $g_0(u^2 + v^2) = (u^2 + v^2)/d \ge M^2/d$,
\[
\begin{aligned}
&S_1(M) \le \frac{1}{M} \sum_{\substack{d \le \sqrt{M} \\ p \mid d \Rightarrow p \equiv 1 \pmod 4}} \frac{d}{M^2} \cdot \frac{6 \cdot 2^{\omega(d)} M^2}{d^2} \\
&\quad = \frac{6}{M} \sum_{\substack{d \le \sqrt{M} \\ p \mid d \Rightarrow p \equiv 1 \pmod 4}} \frac{2^{\omega(d)}}{d} \\
&\quad \le \frac{6}{M} \prod_{\substack{p \le \sqrt{M} \\ p \equiv 1 \pmod 4}} \left(1 + \frac{2}{p - 1}\right) \\
&\quad \ll \frac{\log(2M)}{M},
\end{aligned}
\]
by Mertens' theorem for the progression $p \equiv 1 \pmod 4$.

\item \textbf{Range 2 ($d > \sqrt{M}$).} Here $s = (u^2 + v^2)/d^2 < 8M^2 / M = 8M$. In the unique factorization domain $\mathbb{Z}[i]$, $u^2 + v^2 = (u + iv)(u - iv) = sd^2$ with $\gcd(u, v) = 1$ implies that $(1 + i)$ divides $u + iv$ at most once and no rational prime $p \equiv 1 \pmod 4$ divides $u + iv$ (so for each splitting $p = \pi\bar\pi$, at most one of $\pi, \bar\pi$ divides $u + iv$). Consequently, for every prime $p \equiv 1 \pmod 4$, all $v_p(sd^2)$ conjugate Gaussian prime factors lie in one of $u + iv$ or $u - iv$. Absorbing units into $\alpha$, we obtain a factorization
\[
  u + iv = \alpha \beta^2 \qquad (\alpha, \beta \in \mathbb{Z}[i]), \qquad N(\alpha) = s, \quad N(\beta) = d.
\]
For a fixed $s < 8M$, there are $r_2(s)$ choices of $\alpha \in \mathbb{Z}[i]$ with $N(\alpha) = s$, and $\beta$ lies in the disk $|\beta| = \sqrt{d} \le (8/s)^{1/4}\sqrt{M}$, which contains $O(M/\sqrt{s})$ Gaussian integers. Since $g_0(u^2 + v^2) = sd = \sqrt{s(u^2 + v^2)} \ge \sqrt{s} M$,
\[
\begin{aligned}
&S_2(M) \ll \frac{1}{M} \sum_{1 \le s < 8M} \frac{r_2(s) \cdot (M / \sqrt{s})}{\sqrt{s} M} \\
&\quad = \frac{1}{M} \sum_{1 \le s < 8M} \frac{r_2(s)}{s} \\
&\quad \ll \frac{\log(2M)}{M},
\end{aligned}
\]
using $\sum_{s \le X} r_2(s) = \pi X + O(\sqrt{X})$ and partial summation.

\end{itemize}
Summing $S(M) \ll (\log 2M)/M$ over dyadic $M = 2^j > P/2$ gives $\#(E(G_{\square,k}[N]) \setminus E(G^{(P)}_{\square,k}[N])) \ll_k N (\log P)/P$, proving $E^{\mathrm{ht}}_{\square,k}(P) \ll_k (\log P)/P$. Under prime truncation $H_{\square,k,P}$, any missing edge has a prime $p > P$ dividing $u$, $v$, or $u^2 + v^2$, forcing $\max(u, v) > \sqrt{P/2}$, which gives $E_{\square,k}(P) \ll_k (\log P)/P^{1/2}$.

Finally, for $(x + y)^2 \mid kx^2y^2$, write $x = gu, y = gv$ with $\gcd(u, v) = 1$; then $(u + v)^2 \mid kg^2$, which holds iff $u + v \mid k_0 g$ where $k_0 = \prod_{p^a \| k} p^{\lfloor a/2 \rfloor}$ (since $2v_p(u+v) \le v_p(k) + 2v_p(g) \iff v_p(u+v) \le \lfloor v_p(k)/2 \rfloor + v_p(g)$), recovering the critical graph $G_{k_0}$.
\qed

\subsection{\texorpdfstring{Proof of Theorem 1.1(4) (Indefinite Barrier $x - y \mid xy$)}{Proof of Theorem 1.1(4) (Indefinite Barrier x - y | xy)}}

\textbf{(a)} In $G_-$, every consecutive pair $\{2m - 1, 2m\}$ is an edge since $(2m) - (2m-1) = 1 \mid (2m-1)(2m)$. Partitioning $[N]$ into $\lfloor N/2 \rfloor$ such edges (plus $\{N\}$ if $N$ is odd) yields $\alpha(G_-[N]) \le \lceil N/2 \rceil$. Conversely, if $x, y$ are both odd ($x > y$), then $x - y$ is even while $xy$ is odd, so $(x - y) \nmid xy$; hence the odd integers in $[N]$ form an independent set of size $\lceil N/2 \rceil$. Thus $\alpha(G_-[N]) = \lceil N/2 \rceil$ and $d_- = 1/2$.

\textbf{(b)} First observe that for any integer $a \ge 1$, the \textbf{only} odd neighbors of $2^a$ in the entire graph $G_-$ are $2^a - 1$ and $2^a + 1$. Indeed, if $y$ is odd and $|2^a - y| \mid 2^a y$, then $|2^a - y|$ is odd, so $|2^a - y| \mid y$, hence $|2^a - y| \mid 2^a$, forcing $|2^a - y| = 1$.
\begin{itemize}
\item \emph{Prime truncation $H_{-,P}$:} By Dirichlet's theorem (or elementary Euclid-type proofs for $p \equiv 3, 7 \pmod 8$), pick primes $q_1 \equiv 7 \pmod 8$ and $q_2 \equiv 3 \pmod 8$ with $q_1, q_2 > P$, and set $a := \frac{q_1 - 1}{2}\cdot \frac{q_2 - 1}{2}$. Then $a$ is odd. By quadratic reciprocity, $\left(\frac{2}{q_1}\right) = +1$ and $\left(\frac{2}{q_2}\right) = -1$, so $2^a \equiv (+1)^{\text{odd}} \equiv 1 \pmod{q_1}$ and $2^a \equiv (-1)^{\text{odd}} \equiv -1 \pmod{q_2}$. Hence $q_1 \mid 2^a - 1$ and $q_2 \mid 2^a + 1$, so neither $2^a - 1$ nor $2^a + 1$ lies in $\mathcal{S}_P$. Thus in $H_{-,P}$, no vertex $2^a r$ ($r \in \mathcal{R}_P$) has any odd neighbor, and distinct $2^a r_1, 2^a r_2$ lie in distinct $P$-rough fibers and are non-adjacent. Therefore $\{\text{odd}\} \cup \{2^a r : r \in \mathcal{R}_P\}$ is an independent set of $H_{-,P}$, giving $D_-(P) \ge \frac{1}{2} + 2^{-a}\prod_{p \le P}(1 - 1/p) > \frac{1}{2}$.
\item \emph{Height truncation $G_-^{(P)}$:} Let $a_0 := \lfloor \log_2 P \rfloor + 1$, so $2^{a_0} \in (P, 2P]$. Set
\[
  A_P := \{2m - 1 : m \ge 1\} \cup \bigl\{2^{a_0 + 2j} r : j \ge 0,\; r \in \mathcal{R}_P\bigr\}.
\]
We verify $A_P$ is independent in $G_-^{(P)}$: (i) odd vertices have no edges among themselves; (ii) if $\{2^{a_0 + 2j} r, y\}$ is an edge with $y$ odd, writing $2^{a_0 + 2j} r = gu, y = gv$ forces $g$ odd and hence $2^{a_0 + 2j} \mid u$, so $u \ge 2^{a_0} > P$; (iii) if $\{2^{a_0 + 2j_1} r_1, 2^{a_0 + 2j_2} r_2\}$ is an edge of height $\le P$ with $j_1 \le j_2$, canceling $2^{a_0 + 2j_1}$ gives reduced coordinates $(u, v)$ with $u \mid 2^{2(j_2 - j_1)} r_2$ and $v \mid r_1$. Since $r_1, r_2 \in \mathcal{R}_P$ and $\max(u, v) \le P$, we must have $v = 1$ and $u = 2^{2(j_2 - j_1)}$. Because $j_2 - j_1 \ge 1$ (else $r_1 = r_2$), we have $u - v = 2^{2(j_2 - j_1)} - 1 \ge 3$ odd, which must divide $g = 2^{a_0 + 2j_1}\gcd(r_1, r_2)$, hence $u - v \mid \gcd(r_1, r_2) \in \mathcal{R}_P$, contradicting $3 \le u - v < u \le P$. Computing the natural density of $A_P$ yields
\[
\begin{aligned}
&D^{\mathrm{ht}}_-(P) - \frac{1}{2} \ge \sum_{j=0}^\infty \frac{1}{2^{a_0 + 2j}} \prod_{p \le P}\left(1 - \frac{1}{p}\right) \\
&\quad = \frac{4}{3 \cdot 2^{a_0}} \prod_{p \le P}\left(1 - \frac{1}{p}\right) \\
&\quad \gg \frac{1}{P \log P}.
\end{aligned}
\]

\end{itemize}
\textbf{(c)} On the height-$1$ difference ray $u = v + 1$, edges take the form $x = t(v+1), y = tv$ ($t \ge 1, v \ge 1$). In a dyadic range $v \in [R, 2R)$, $t \le N/(2R)$, weighting by $z^{\Omega(x) + \Omega(y)} = z^{2\Omega(t) + \Omega(v) + \Omega(v+1)}$ ($z \in (0, 1]$) gives local Euler factors $1 + (z^2 - 1)/p$ from $t$ and $1 + 2(z - 1)/p$ from the two coprime forms $v, v+1$. Combining the dyadic-scale sum (whose integral over $d(\log R)$ shifts the exponent of $\log R$ by $+1$) with the Rankin factor $z^{-2d\log\log R}$ for $\Omega(x), \Omega(y) \le d\log\log R$ yields the first-moment Rankin Euler-product exponent
\[
f_-(z; d) := -2d\log z + (z^2 - 1) + 2(z - 1) + 1 = -2d\log z + z^2 + 2z - 2.
\]
For $d \ge 1$ and $z \in (0, 1]$, $-2d\log z \ge -2\log z$, so $f_-(z; d) \ge f_-(z; 1)$. Because $f_-''(z; 1) = 2/z^2 + 2 > 0$, $f_-(z; 1)$ is strictly convex on $(0, 1]$ with unique critical point $f_-'(z; 1) = -2/z + 2z + 2 = 0 \iff z = (\sqrt{5}-1)/2 = 0.6180339887\ldots$, where $f_-((\sqrt{5}-1)/2; 1) = 0.580457638869\ldots > 0$.
\qed

\section{\texorpdfstring{Proof of Theorem 1.2: Universality of $\gamma$ for $\alpha x + \beta y \mid kxy$}{Proof of Theorem 1.2: Universality of gamma for alpha x + beta y | kxy}}

Fix coprime integers $\alpha, \beta \ge 1$ and an integer $k \ge 1$.

\subsection{Universal Sharp Upper Bound (Theorem 1.2(1))}

Write any edge $\{x, y\}$ of $G_{\alpha,\beta,k}[N]$ with $\alpha x + \beta y \mid kxy$ as $x = gu, y = gv$ with $\gcd(u, v) = 1$ (the symmetric orientation $\beta x + \alpha y \mid kxy$ is identical by swapping $\alpha, \beta$). Canceling $g$ gives $\alpha u + \beta v \mid kguv$. Since $\gcd(\alpha, \beta) = 1$ and $\gcd(u, v) = 1$, we have $\gcd(\alpha u + \beta v, u) = \gcd(\beta, u) \mid \beta$ and $\gcd(\alpha u + \beta v, v) = \gcd(\alpha, v) \mid \alpha$, whence $\gcd(\alpha u + \beta v, uv) \mid \alpha\beta$. Consequently,
\[
\alpha u + \beta v \mid k\alpha\beta g.
\]
Writing $h := \alpha u + \beta v$, we have $g = t h / d_0$ for some divisor $d_0 \mid k\alpha\beta$ (at most $\tau(k\alpha\beta) = O_{\alpha,\beta,k}(1)$ choices), so $x = t u h / d_0$ and $y = t v h / d_0$, with $\Omega(x) + \Omega(y) = 2\Omega(t) + \Omega(u) + \Omega(v) + 2\Omega(h) - 2\Omega(d_0)$.

For any $P$-missing edge $\{x, y\} \in E(G_{\alpha,\beta,k}[N]) \setminus E(H_{\alpha,\beta,k,P}[N])$, some prime $p > P$ divides $u$, $v$, or $h = \alpha u + \beta v$; since $\alpha, \beta \ge 1$, we have $h > \max(u, v)$, and hence $h > P$ directly. Applying the exact dyadic decomposition over $h \in [2^j, 2^{j+1})$ ($j \ge j_0 := \lfloor \log_2 P \rfloor$) and the 2D weighted box sieve (Lemma 2.2) to the three linear forms $(u, v, \alpha u + \beta v)$:
\begin{itemize}
\item For every prime $p > \alpha\beta$, the three lines $u \equiv 0$, $v \equiv 0$, and $\alpha u + \beta v \equiv 0 \pmod p$ in $(\mathbb{Z}/p\mathbb{Z})^2$ are pairwise distinct through $(0, 0)$. Hence with weight $z_0$ on $p \mid u$ and $p \mid v$, and $z_0^2$ on $p \mid (\alpha u + \beta v)$, we have
\[
  \beta_p = \frac{2(1 - z_0) + (1 - z_0^2)}{p} + O\left(\frac{1}{p^2}\right)
  \qquad (p > \alpha\beta).
\]
\item The finitely many primes $p \le \alpha\beta$ contribute at most a multiplicative constant $O_{\alpha,\beta}(1)$.
\item The $t$-sum contributes $\prod_{p \le V_j^*}(1 - (1 - z_0^2)/p) \asymp (1 + \log V_j^*)^{-(1 - z_0^2)}$.

\end{itemize}
Combining the high-$\Omega$ vertex deletion set $\mathcal{C}_1$ ($|\mathcal{C}_1| \ll N (\log P)^{-I(d_0)} = N(\log P)^{-\gamma}$) with the surviving-edge cover $\mathcal{C}_2$ ($|\mathcal{C}_2| \ll_{\alpha,\beta,k} N (\log P)^{-F(z_0)} = N(\log P)^{-\gamma}$) exactly as in~\cite[\S3]{Keraitis35II} yields $\alpha(H_{\alpha,\beta,k,P}[N]) - \alpha(G_{\alpha,\beta,k}[N]) \ll_{\alpha,\beta,k} N(\log P)^{-\gamma}$ uniformly in $N$. By Lemma 2.1, $d_{\alpha,\beta,k}$ exists and $0 \le E_{\alpha,\beta,k}(P) \ll_{\alpha,\beta,k} (\log P)^{-\gamma}$. (The identical bound holds for $E^{\mathrm{ht}}_{\alpha,\beta,k}(P)$ since $\max(u, v) > P \implies h > P$.)
\qed

\subsection{Matching Lower Bound: New Multipliers, Lattices, and Small-Height Isolation (Theorem 1.2(2))}

We adapt the two-regime tilted smooth-model lower bound of~\cite[\S\S4--8]{Keraitis35II} to general $(\alpha, \beta, k)$. Throughout \S4.2 and \S4.3, write $V_i := \exp(e^i)$ for each $i \ge 1$ (with $V_L := P$ at $L := \log\log P$), fix $r := 0.90 < 1/\log 3 = 0.910239\ldots$ and $r' := 0.905 \in (r, 1/\log 3)$, and let $\sigma := \max(\sigma_0, \sigma_1) \ge 2$ denote the absolute sieve-level exponent for Theorem 2.3 (chosen large enough that the relative errors $O_{3,K_0}(e^{-(\sigma_0-1)}) \le 1/2$ and $O_{4,K_1}(e^{-(\sigma_1-1)}) \le 1/2$). Fix $z \in [0.5265, z_0)$ (so all strict inequalities of~\cite[Lemma 1.3(3)]{Keraitis35II} --- in particular $A_J(z), A_s(z), B_J(z), B_s(z) < 0$ and $F(z) > I(d(z))$ --- hold with explicit margins), and put $C_{\alpha,\beta,k} := \max(100,\, 20k\alpha\beta\mu)$ (where $\mu$ is defined per case below).

\textbf{Parameter hierarchy and two-regime tilted measure (matching~\cite[\S\S1.4, 5.1, 6.2]{Keraitis35II}):} We choose all parameters in the exact strict order of~\cite[\S1.4]{Keraitis35II}:
\[
(\alpha, \beta, k) \to z \in [0.5265, z_0) \to \varepsilon \to \eta_0 \to W \to J \to C \to \sigma \to K \to P \to N,
\]
with limits taken strictly in the order $N \to \infty$ (fixed $P, z$), then $P \to \infty$ (fixed $z$), and finally $z \uparrow z_0$. Here:
\begin{itemize}
\item $\varepsilon = \varepsilon(z) > 0$ is chosen small enough so that the $O(\varepsilon)$ error margins are $<\frac{1}{4}\min(|A_J|, |A_s|, |B_J|, |B_s|, b_0 - r, b_1 - d)$;
\item $\eta_0 = \eta_0(\alpha, \beta, k) > 0$ is fixed from the target interval widths (and similarly $\eta_0 = \eta_0(M_0)$ in \S4.3);
\item $W = W(\alpha, \beta, k, z, \varepsilon, \eta_0) > C_{\alpha,\beta,k}$ is chosen large enough so that the close-divisor exclusion (R3) below fails with probability $< \eta_0/12$ \textbf{uniformly in $J$} and the $O(1/W)$ total variation distance between $\mathbb{P}_{\mathrm{quad}}$ and $\mathbb{P}_S$ is negligible;
\item $J = J(\alpha, \beta, k, z, \varepsilon, W, \eta_0) \ge 2$ is chosen large enough (with $U := V_J = \exp(e^J) > W$) to absorb all $O_{\alpha,\beta,k,z,W}(1)$ constants in Bounds (A)--(B) and make the high-height tail sums $< \eta_0/4$;
\item $C = C(z, \eta_0) \ge 1$ controls $ABQT \le P^C$, and $K := 100(C + \sigma + 1)$.

\end{itemize}
Exactly as in~\cite[\S\S5.1, 6.2]{Keraitis35II}, the marginal measure $\mathbb{P}_S$ on squarefree $(W, P]$-smooth integers has two-regime weights
\[
\mathbb{P}_S(S) := \frac{w(S)}{Z S}, \qquad
w(S) := r^{\omega(W, U](S)} d^{\omega(U, P](S)}, \qquad
Z := \prod_{W < p \le U}\left(1 + \frac{r}{p}\right)\prod_{U < p \le P}\left(1 + \frac{d}{p}\right),
\]
with $\log Z = rJ + d(L - J) + O_W(1)$, while $\mathbb{P}_{\mathrm{quad}}$ on pairwise coprime squarefree quadruples $(A, B, Q, T)$ supported on $(W, P]$ assigns unnormalized prime weights $\bigl(\frac{rz}{dp}, \frac{rz}{dp}, \frac{rz^2}{dp}, \frac{rz^2}{dp}, 1\bigr)$ for $p \in (W, U]$ and $\bigl(\frac{z}{p}, \frac{z}{p}, \frac{z^2}{p}, \frac{z^2}{p}, 1\bigr)$ for $p \in (U, P]$ (so $d_{\mathrm{TV}}(\mathcal{L}_{\mathrm{quad}}(S_x), \mathbb{P}_S) = O(1/W)$ and $d_{\mathrm{TV}}(\mathcal{L}_{\mathrm{quad}}(S_y), \mathbb{P}_S) = O(1/W)$). Preserving the early $r = 0.90$ regime on $(W, U]$ is \textbf{essential}: it supplies both the exponential margin $I(r) - 1 = r\log r - r \approx -0.9948$ required to keep $A_J(z), B_J(z) < 0$ in Bounds (A)--(B), and the sub-threshold density $r < 1/\log 3$ needed for (R3) to hold uniformly in $J$.

We impose the exact initial rejection rules (R1)--(R3) of~\cite[\S5.1]{Keraitis35II} with ratio constant $C_*$:
\begin{itemize}
\item \textbf{(R1)} $S \le P^C$;
\item \textbf{(R2)} $|\omega(W, U](S) - rJ| \le \varepsilon J$ and $\omega(U, V_j](S) \le d(j - J) + \varepsilon j$ for all $j \in \mathcal{J} := \{J + 1, \dots, \lfloor L \rfloor\} \cup \{L\}$;
\item \textbf{(R3)} Writing $S_{\le U}$ for the $U$-smooth part of $S$, there do \textbf{not} exist two distinct coprime divisors $d_1, d_2 \mid S_{\le U}$ with $C_*^{-1} \le d_1/d_2 \le C_*$.

\end{itemize}
By the Chernoff prime-count control and Chebyshev largest-prime liberation argument of~\cite[\S5.1]{Keraitis35II}, since $r = 0.90 < r' = 0.905 < 1/\log 3$, the $\mathbb{P}_S$-probability of violating (R3) is bounded by $O(e^{-c_3 i_0}) + O_{C_*}(e^{-(1 - r'\log 3)i_0}) = O_{C_*}(e^{-c_0 i_0})$ where $i_0 := \lfloor \log\log W \rfloor$ and $c_0 := \min(c_3,\, 1 - r'\log 3) > 0$ --- completely uniform in $J$ and $P$ --- and hence $< \eta_0/12$ once $W \ge W_0(C_*, z, \varepsilon, \eta_0)$.

The analytic engine of~\cite[\S\S5--8]{Keraitis35II} depends on the specific divisibility graph $G_{\alpha,\beta,k}$ in four places --- group structure, small-height isolation, the skewed 3-line lattice lower sieve, and the 4-line collision upper sieve --- plus the explicit transfer interface verified after Lemma 4.3.

\paragraph{Specification of Multipliers, Edges, and Groups.}

\begin{itemize}
\item \textbf{Case A ($2 \mid \alpha\beta$, all $k \ge 1$).} By symmetry of $G_{\alpha,\beta,k}$, assume $\alpha$ is even and $\beta$ is odd. Let $p_0$ be the smallest odd prime exceeding $\max(k, \alpha, \beta)$, and set $\mu := p_0$ (odd). Use \textbf{1-leaf groups}: Type I groups $V_S = L_S = \{p_0 S\}$ ($p_0 S \in (0.90u, 0.98u)$) and Type II groups $V_S = L_S = \{S\}$ ($S \in (0.90u, 0.98u)$), where $S$ is squarefree and $(W, P]$-smooth (hence coprime to every prime $\le C_{\alpha,\beta,k}$). Marked edges take $a = p_0 A a_0$, $b = B b_0$, $h = \alpha a + \beta b = Q q_0$ (automatically \textbf{odd} since $2 \mid \alpha$ and $2 \nmid \beta B b_0$), $t = T t_0$, $x = t a h$, $y = t b h$. Then $\alpha x + \beta y = t h^2 \mid t^2 ab h^2 = xy \mid kxy$.
\item \textbf{Case B ($2 \nmid \alpha\beta$ and $2 \mid k$, all even $k \ge 2$).} Let $p_0$ be the smallest odd prime exceeding $\max(k, \alpha, \beta)$, and set $\mu := p_0$. Use the same \textbf{1-leaf groups} $V_S = L_S = \{p_0 S\}$ (Type I) and $V_S = L_S = \{S\}$ (Type II). Marked edges take $a = p_0 A a_0$ (odd), $b = B b_0$ (odd), $h = \alpha a + \beta b = 2 Q q_0$ with \textbf{$v_2(h) = 1$} ($Q, q_0$ odd), $t = T t_0$ (odd), and \textbf{$g := t Q q_0 = t h / 2$ (odd)}, setting $x := g a = t Q q_0 p_0 A a_0$ and $y := g b = t Q q_0 B b_0$ (both \textbf{odd}). Check the edge relation:
\[
  \alpha x + \beta y = g(\alpha a + \beta b) = g h = 2 t (Q q_0)^2,
  \qquad
  k x y = k t^2 (Q q_0)^2 a b = \left(\frac{k}{2} t a b\right) \cdot (\alpha x + \beta y),
\]
which is an integer multiple because $2 \mid k$. Moreover, $S_x = T A Q$ and $S_y = T B Q$ are both $(W, P]$-smooth, $x = p_0 S_x (a_0 q_0 t_0)$, $y = S_y (b_0 q_0 t_0)$, and $p_0 \mid x$ while $p_0 \nmid y$ keeps Type I and Type II vertices disjoint.
\item \textbf{Case C1 ($2 \nmid \alpha\beta$, $2 \nmid k$, $(2\alpha+\beta), (\alpha+2\beta) \nmid k$).} Set $\mu := 2$, \textbf{1-leaf groups} $V_S = L_S = \{2S\}$ (Type I) and $\{S\}$ (Type II), $a = 2 A a_0$, $b = B b_0$, $h = \alpha a + \beta b = Q q_0$ (automatically odd), $x = t a h$, $y = t b h$.
\item \textbf{Case C2 ($2 \nmid \alpha\beta$, $2 \nmid k$, $(2\alpha+\beta) \mid k$ or $(\alpha+2\beta) \mid k$, while $(4\alpha+\beta), (\alpha+4\beta) \nmid k$ and $(4\alpha+3\beta), (3\alpha+4\beta) \nmid 3k$).} Set $\mu := 4$, \textbf{Type I $P_3$ groups} $V_S = \{S, 2S, 4S\}$ with unique MIS $L_S = \{S, 4S\}$ ($4S \in (0.90u, 0.98u)$) and \textbf{Type II 1-leaf groups} $\{S\}$ ($S \in (0.90u, 0.98u)$). By scale invariance, $\{S, 2S\}$ and $\{2S, 4S\}$ are edges (since $(2\alpha+\beta) \mid k$ or $(\alpha+2\beta) \mid k$). For $\{S, 4S\}$: since $S$ is $W$-rough with $W > C_{\alpha,\beta,k} \ge 80k\alpha\beta > \max(4\alpha + \beta, \alpha + 4\beta)$, we have $\gcd(S, (4\alpha+\beta)(\alpha+4\beta)) = 1$; hence $4\alpha + \beta \mid 4kS \iff 4\alpha + \beta \mid k$ (and similarly for $\alpha + 4\beta$), both false by hypothesis, so $\{S, 4S\}$ is a \textbf{non-edge}. Thus $V_S$ induces $P_3$ with unique MIS $L_S = \{S, 4S\}$. Marked edges take $a = 4 A a_0$, $b = B b_0$, $h = \alpha a + \beta b = Q q_0$ (odd), $x = t a h$, $y = t b h$.

\end{itemize}
In all four cases, choose the box scale intervals for $a = \mu A a_0$ and $b = B b_0$ as in~\cite[\S6.1]{Keraitis35II}: $a/M \in (1 - \rho, 1 + \rho)$ and $b/M \in (1.03 - \rho, 1.03 + \rho)$ ($\rho = 0.001$), so $h/M = (\alpha a + \beta b)/M \in ((\alpha + 1.03\beta)(1 - \rho),\, (\alpha + 1.03\beta)(1 + \rho))$, and take the target $\tau$-interval $(c_{\alpha,\beta} - \rho', c_{\alpha,\beta} + \rho')$ with $c_{\alpha,\beta} := 0.915 \eta / (\alpha + 1.03\beta)$ ($\eta = 2$ in Case B, $\eta = 1$ otherwise) and $\rho' := \rho c_{\alpha,\beta}$, so that $x/N \in [0.905, 0.925]$ (hence $\mu S_x / u_x \in (0.90, 0.98)$) and $y/N \in [0.93, 0.95]$ (hence $S_y / u_y \in (0.90, 0.98)$).

\begin{lemma}[Small-height isolation for Cases A, B, C1, C2 via (R3)]

Let $(\alpha, \beta, k)$ belong to Case A, B, C1, or C2, with $C_* = C_{\alpha,\beta,k} := \max(100,\, 20 k \alpha \beta \mu)$, $W > C_{\alpha,\beta,k}$, and $U := V_J > W$. Whenever a squarefree $(W, P]$-smooth integer $S$ satisfies (R3) with ratio constant $C_{\alpha,\beta,k}$, no leaf $x_s = mS$ ($m \in \{1, \mu\}$) of $V_S$ in $\Gamma_{\alpha,\beta,k,P}(u)$ has a neighbor $y_s \le u$ outside $V_S$ of reduced height $h' := \alpha_1 a' + \beta_1 b' \le U$ (where $\{\alpha_1, \beta_1\} = \{\alpha, \beta\}$).

\end{lemma}

\begin{proof}
Suppose $y_s \le u$ ($y_s \ne x_s$) is adjacent to $x_s = mS$ with $x_s = g' a'$, $y_s = g' b'$, $\gcd(a', b') = 1$, $h' := \alpha_1 a' + \beta_1 b' \le U$, and $h' \mid k g' a' b'$. Since $\gcd(h', a'b') \mid \alpha\beta$, we have $h' \mid k\alpha\beta g' \mid k\alpha\beta mS$, while $a' \mid mS$.

Define $a_1 := a'/\gcd(a', m)$ and $h_1 := h'/\gcd(h', k\alpha\beta m)$. Since $a' < h' \le U$, both $a_1$ and $h_1$ divide $S_{\le U}$; moreover $\gcd(a_1, h_1) \mid \alpha\beta$ while $S$ is $W$-rough with $W > C_{\alpha,\beta,k} > \alpha\beta$, forcing $\gcd(a_1, h_1) = 1$. Since $b'/a' = y_s/x_s \le u/(mS)$, we have $b'/a' < 10/9$ in Cases A, B, C1 and Type II (giving $\alpha_1 < h'/a' < 2(\alpha+\beta)$) and $b'/a' < 40/9$ for leaf $m = 1$ in Case C2 (giving $\alpha_1 < h'/a' < 5(\alpha+\beta)$). Using $1 \le \gcd(a', m) \le \mu$, $1 \le \gcd(h', k\alpha\beta m) \le k\alpha\beta\mu$, and $\alpha + \beta \le 2\alpha\beta$, we obtain
\[
\frac{1}{C_{\alpha,\beta,k}} < \frac{1}{k\alpha\beta\mu} < \frac{h_1}{a_1} = \frac{\gcd(a', m)}{\gcd(h', k\alpha\beta m)}\frac{h'}{a'} < 5(\alpha + \beta)\mu \le 10\alpha\beta\mu < C_{\alpha,\beta,k}.
\]
By (R3), we must have $a_1 = h_1$; since $\gcd(a_1, h_1) = 1$, this forces $a_1 = h_1 = 1$. Hence $a' \mid m$ and $h' \mid k\alpha\beta m$, with $\gcd(a', b') = 1$, $b' \ne a'$, and $b'/a' \le u/(mS)$. Now check each case:
\begin{itemize}
\item \textbf{Type II ($m = 1$, $b'/a' < 10/9$):} $a' \mid 1 \implies a' = 1$, forcing $b' \ge 2 > 10/9$, impossible.
\item \textbf{Cases A and B (Type I, $m = p_0$, $b'/a' < 10/9$):} $a' \in \{1, p_0\}$. If $a' = 1$, $b' \ge 2 > 10/9$ is impossible. If $a' = p_0$, then $g' = S$ is $W$-rough while $h_1 = 1$ implies every prime factor of $h'$ divides $k\alpha\beta p_0$, hence $\gcd(h', S) = 1$ (since $W > C_{\alpha,\beta,k} > \max(k, \alpha, \beta, p_0)$). Therefore $h' \mid k g' p_0 b'$ reduces to $h' \mid k p_0 b'$. Since $p_0 > \max(k, \alpha, \beta)$ and $\gcd(b', p_0) = 1$, we have $\gcd(h', p_0) = \gcd(\beta_1 b', p_0) = 1$ and $\gcd(h', b') = \gcd(\alpha_1 p_0, b') = \gcd(\alpha_1, b') \le \alpha_1$, whence $h' \mid k\gcd(h', p_0 b') \le k\alpha_1$. Yet $h' = \alpha_1 p_0 + \beta_1 b' > \alpha_1 p_0 > k\alpha_1$ (as $p_0 > k$), a contradiction!
\item \textbf{Case C1 (Type I, $m = 2$, $b'/a' < 10/9$):} $a' = 1$ is impossible as above; $a' = 2$ forces odd $b' < 20/9$, so $b' = 1$. Then $h' = 2\alpha_1 + \beta_1$ is odd and divides $k g' \cdot 2 \cdot 1$; since $\gcd(h', S) = 1$, $h' \mid 2k \implies h' \mid k$, contradicting $(2\alpha+\beta), (\alpha+2\beta) \nmid k$.
\item \textbf{Case C2 (Type I, $m = 4$, $V_S = \{S, 2S, 4S\}$):}
\begin{itemize}
\item For $m = 1$ ($b'/a' < 40/9$): $a' = 1$ gives $b' \in \{2, 3, 4\}$. If $b' = 2$, $y_s = 2S \in V_S$. If $b' = 3$, $h' = \alpha_1 + 3\beta_1$ is \textbf{even} (since $\alpha, \beta$ are odd) while $k g' a' b' = 3 k S$ is \textbf{odd}, impossible! If $b' = 4$, $h' = \alpha_1 + 4\beta_1$ is odd and $\gcd(h', S) = 1$ (since $W > 4\alpha + \beta, \alpha + 4\beta$), so $h' \mid 4k \implies h' \mid k$, contradicting $(4\alpha+\beta), (\alpha+4\beta) \nmid k$.
\item For $m = 4$ ($b'/a' < 10/9$): $a' = 1$ is impossible; $a' = 2$ forces $b' = 1$ and $y_s = 2S \in V_S$; $a' = 4$ forces odd $b' \in \{1, 3\}$. If $b' = 1$, $y_s = S \in V_S$. If $b' = 3$, $h' = 4\alpha_1 + 3\beta_1$ is odd and $\gcd(h', S) = 1$ (since $W > 4\alpha + 3\beta, 3\alpha + 4\beta$), so $h' \mid 12k \implies h' \mid 3k$, contradicting $(4\alpha+3\beta), (3\alpha+4\beta) \nmid 3k$.
\end{itemize}
\end{itemize}
\end{proof}

\begin{lemma}[Skewed 3-line lattice lower sieve for Cases A, B, C1, C2]

Under the hypotheses of Theorem 1.2(2) with $W > C_{\alpha,\beta,k}$, let $A, B, Q$ be pairwise coprime squarefree $(W, P]$-smooth integers with $A, B, Q \le P^C$, and let $M \ge P^K$ with $K \ge 2C + 2\sigma + 2$. Define $I_1 := \{a_0 : \mu Aa_0/M \in (1 - \rho, 1 + \rho)\}$ and $I_2 := \{b_0 : Bb_0/M \in (1.03 - \rho, 1.03 + \rho)\}$. Then, writing $q_0 := (\alpha \mu Aa_0 + \beta Bb_0)/(\eta Q)$ where $\eta := 2$ in Case B and $\eta := 1$ in Cases A, C1, C2,
\[
\begin{aligned}
&\#\left\{(a_0, b_0) \in I_1 \times I_2 : \eta Q \mid \alpha\mu Aa_0 + \beta Bb_0,\; \gcd\Bigl(a_0 b_0 q_0, \prod_{p \le P} p\Bigr) = 1\right\} \\
&\quad \ge c_{\alpha,\beta,k} \frac{M^2}{ABQ (\log P)^3}.
\end{aligned}
\]

\end{lemma}

\begin{proof}
\textbf{Cases A, C1, C2 ($\eta = 1$).} Since $\gcd(\beta B, Q) = 1$ (as $Q$ is $W$-rough with $W > \beta$), choose $c \in \mathbb{Z}$ with $c \equiv -\alpha\mu A(\beta B)^{-1} \pmod Q$ and set $e := (\alpha\mu A + \beta Bc)/Q \in \mathbb{Z}$. Parametrizing $b_0 = c a_0 + Q m$ yields the three integer linear forms
\[
\ell_1 = a_0,
\qquad
\ell_2 = c a_0 + Q m,
\qquad
\ell_3 = e a_0 + \beta B m,
\]
with pairwise determinants $\det(\ell_1, \ell_2) = Q$, $\det(\ell_1, \ell_3) = \beta B$, and $\det(\ell_2, \ell_3) = -\alpha\mu A$.
\begin{itemize}
\item At $p = 2$: in Case A ($2 \mid \alpha$, $2 \nmid \beta\mu A B Q$) and Cases C1, C2 ($2 \mid \mu$, $2 \nmid \alpha\beta A B Q$), we have $2 \mid \alpha\mu A$ while $\beta, B, Q$ are odd, so $\alpha\mu A + \beta Bc = Qe \implies c \equiv e \pmod 2$. Hence $\ell_2 \equiv \ell_3 \pmod 2$ and $\ell_1 \equiv a_0 \pmod 2$, giving $\nu(2) = 3$ and $1 - g(2) = 1/4$.
\item At odd primes $p > 2$: if $p \nmid \alpha\beta\mu ABQ$, all three pairwise determinants are nonzero mod $p$, giving $\nu(p) = 3p - 2$. If $p \mid \alpha\beta\mu ABQ$, since $\gcd(\alpha, \beta) = 1$ and $A, B, Q$ are pairwise coprime and $W$-rough ($W > C_{\alpha,\beta,k} > \max(\alpha, \beta, p_0)$), at most one of the three determinants vanishes mod $p$ and no form vanishes identically mod $p$ (for $p \mid \beta$, $Qe \equiv \alpha\mu A \not\equiv 0 \pmod p$, so $\ell_3 \equiv e a_0$ is proportional to $\ell_1$ and distinct from $\ell_2$; for $p \mid \alpha\mu A$, $p \nmid \beta B Q$, so $\ell_2, \ell_3$ are proportional and distinct from $\ell_1$; for $p \mid Q$, $c \not\equiv 0$; for $p \mid B$, $e \not\equiv 0$). In every case $\nu(p) = 2p - 1 < 3p - 2$.

\end{itemize}
\textbf{Case B ($\eta = 2$, $2 \nmid \alpha\beta$, $\mu = p_0$ odd).} Since $\gcd(\beta B, 4Q) = 1$, there is a unique residue $\lambda \in [0, 4Q)$ satisfying
\[
\alpha p_0 A + \beta B \lambda \equiv 0 \pmod Q
\qquad \text{and} \qquad
\alpha p_0 A + \beta B \lambda \equiv 2 \pmod 4.
\]
Because $\alpha p_0 A$ and $\beta B$ are odd, $\lambda$ is odd and $\Delta := (\alpha p_0 A + \beta B \lambda)/(2Q)$ is an \textbf{odd integer}. Restricting to the sublattice $b_0 = \lambda a_0 + 4Q m$ ($m \in \mathbb{Z}$) gives $\alpha p_0 A a_0 + \beta B b_0 = 2Q(\Delta a_0 + 2\beta B m)$, so $q_0 = \Delta a_0 + 2\beta B m$ is automatically an integer and the three forms are
\[
\ell_1 = a_0,
\qquad
\ell_2 = \lambda a_0 + 4Q m,
\qquad
\ell_3 = \Delta a_0 + 2\beta B m,
\]
with pairwise determinants $\det(\ell_1, \ell_2) = 4Q$, $\det(\ell_1, \ell_3) = 2\beta B$, and $\det(\ell_2, \ell_3) = 2\beta B\lambda - 4Q\Delta = -2\alpha p_0 A$.
\begin{itemize}
\item At $p = 2$: since $\lambda$ and $\Delta$ are both odd, $\ell_1 \equiv \ell_2 \equiv \ell_3 \equiv a_0 \pmod 2$. Hence $2 \nmid \ell_1\ell_2\ell_3 \iff 2 \nmid a_0$, giving \textbf{$\nu(2) = 2$} and $1 - g(2) = 1/2$.
\item At odd primes $p > 2$: $2$ is invertible mod $p$, so the identical case analysis gives $\nu(p) = 3p - 2$ if $p \nmid \alpha\beta p_0 ABQ$ and $\nu(p) = 2p - 1$ if $p \mid \alpha\beta p_0 ABQ$.

\end{itemize}
In all four cases, $g(2) \le 3/4$ and $g(p) \le (3p - 2)/p^2 < 3/p$ for all $p \ge 3$, so (FL-dim) holds with $\kappa = 3$ and an absolute constant $K_0$, and Theorem 2.3 (applied at level $\mathcal{D} = P^\sigma$ identically to~\cite[Lemma 6.2]{Keraitis35II}) yields the stated lower bound (the factor $4$ in $4Q$ of Case B merely adjusts $c_{\alpha,\beta,k}$ by $1/4$).
\end{proof}

\begin{lemma}[4-line collision upper sieve for Cases A, B, C1, C2]

Assume $M \ge P^K$ with $K \ge 3C + 2\sigma + 2$ and $A, B, Q, A', B', Q' \le P^C$. For $x$-collisions between two distinct marked constructions in the same color class sharing $S_x = AQT = A'Q'T'$ and $(a_0, q_0)$ with $\Delta := AQ' - A'Q \ne 0$ and $g := \gcd(B, B') \mid \Delta$, dropping the constant factor $\beta$ from $\beta B \mid \eta Q q_0 - \alpha\mu A a_0$ and $\beta B' \mid \eta Q' q_0 - \alpha\mu A' a_0$ ($\eta \in \{1, 2\}$) only increases the collision count $U_x$. Writing $L_B := BB'/g$ and parametrizing $q_0 = \lambda a_0 + L_B m$ via CRT ($\eta Q \lambda \equiv \alpha\mu A \pmod B$, $\eta Q' \lambda \equiv \alpha\mu A' \pmod{B'}$, solvable because $p \mid g \implies p \mid \Delta$ and $p \nmid \eta Q Q'$), the four linear forms $\ell_1 = a_0$, $\ell_2 = q_0$, $\ell_3 = (\eta Q q_0 - \alpha\mu A a_0)/B = \beta b_0$, $\ell_4 = (\eta Q' q_0 - \alpha\mu A' a_0)/B' = \beta b'_0$ have pairwise determinants
\[
L_B, \quad \frac{\eta Q B'}{g}, \quad \frac{\eta Q' B}{g}, \quad \frac{\alpha\mu A B'}{g}, \quad \frac{\alpha\mu A' B}{g}, \quad -\frac{\eta\alpha\mu\Delta}{g}.
\]
None of these six determinants vanishes modulo any prime $p \in \mathcal{P}_* := \{p : \max(8, \alpha, \beta, \mu) < p \le P,\; p \nmid 2 S_x B B' \Delta\}$, and $p \mid \beta b_0 \iff p \mid b_0$ for $p \in \mathcal{P}_*$. Hence Theorem 2.3 ($\kappa = 4$, level $\mathcal{D} = P^\sigma$) gives $U_x \ll_{\alpha,\beta,k,C} L^8 M^2 g / (AQBB'(\log P)^4)$, and symmetrically for $y$-collisions.

\end{lemma}

\begin{proof}
Direct expansion gives
\[
\begin{aligned}
\det(\ell_3, \ell_4) &= \frac{(\eta Q\lambda - \alpha\mu A)(\eta Q' L_B) - (\eta Q'\lambda - \alpha\mu A')(\eta Q L_B)}{BB'} \\
&= \frac{\eta\alpha\mu L_B(A'Q - AQ')}{BB'} = -\frac{\eta\alpha\mu\Delta}{g} \ne 0,
\end{aligned}
\]
and the remaining five determinants follow immediately. The exceptional primes $p \mid 2\alpha\beta\mu S_x BB'\Delta$ contribute at most $\ll_{\alpha,\beta,k,C} L^8$ as in~\cite[Lemma 7.1]{Keraitis35II}.
\end{proof}

\paragraph{Black-Box Transfer Interface from the Companion Paper~\cite[\S\S5--8]{Keraitis35II}.}

To make the transfer to general $(\alpha, \beta, k)$ (and to arbitrary finite gadgets in \S4.3) completely transparent, we record the exact interface of the two-regime tilted smooth-model engine in~\cite[\S\S5--8]{Keraitis35II}. Fix problem data $(\alpha, \beta, k, M_*)$, $z \in [0.5265, z_0)$, $\varepsilon = \varepsilon(z) > 0$, fixed compact target subintervals $I_x \subset (0, 1/M_*)$ and $I_y \subset (0.90, 0.98)$ with density bound $M_\phi := \max(|I_x|^{-1}, |I_y|^{-1})$, bad-fraction tolerances $\delta_x, \delta_y > 0$, and $\eta_0 := \frac{1}{10}\min(\delta_x, \delta_y)$. Choose $W \ge W_0(\alpha, \beta, k, M_*, z, \varepsilon, \eta_0) > C_*$ first, then $J \ge J_0(\alpha, \beta, k, M_*, z, \varepsilon, W, \eta_0, M_\phi)$ with $U := V_J$, then $C \ge C_0(z, \eta_0)$ and $K := 100(C + \sigma + 1)$, and equip squarefree $(W, P]$-smooth integers and quadruples with the two-regime measures $\mathbb{P}_S$ ($\log Z = rJ + d(L - J) + O_W(1)$) and $\mathbb{P}_{\mathrm{quad}}$ above:
\begin{itemize}
\item \textbf{High-height rejection and Bounds (A)--(B) (\cite[\S\S5.2--5.4]{Keraitis35II}):} Every candidate group $V_S$ has at most $M_*$ vertices $mS$ ($1 \le m \le M_* < W$), so $\omega_j(mS) \le \log_2(M_*) + \omega_j(S) < B_j := b_0 J + b_1(j - J)$ for every $j \in \mathcal{J} = \{J + 1, \dots, \lfloor L \rfloor\} \cup \{L\}$ once $J$ is sufficiently large. Every high-height edge $\{x_s, y_s\}$ ($x_s = mS \in L_S$, $y_s \le u$, $h' = \alpha_1 a' + \beta_1 b' > U = V_J$) has height $h' \mid k\alpha\beta mS \le k\alpha\beta M_* P^C$, so $h'$ lies in a unique block $\mathcal{H}_j$ ($j \in \mathcal{J}_{\mathrm{int}}: (V_{j-1}, V_j]$; $j = L: (V_{\lceil L \rceil - 1}, k\alpha\beta M_* P^C]$) with \textbf{zero gap} after $h' \le U$.
\begin{itemize}
\item In \textbf{Bound (A)} (\cite[\S5.3]{Keraitis35II}), since $y_s$ is matched to at most one group $S$ in $M_u$ and every prime $p > V_j$ divides $S$ iff it divides $y_s$ (as $a', b' < h' \le V_j$ and $m < W < V_j$), transferring the sum to $y_s$ and dividing by $Z = \exp(rJ + d(L - J) + O_W(1))$ reproduces the \textbf{exact} exponents $A_J(z), A_s(z) < 0$ of~\cite[Lemma 1.3(3)]{Keraitis35II}, yielding total matched probability $\ll_{z, W, M_\phi} \exp(\frac{1}{2}A_J J) < \eta_0/4$.
\item In \textbf{Bound (B)} (\cite[\S5.4]{Keraitis35II}), $u \ge S \ge \frac{1}{M_*} x_s$ gives $\int u^{-2}\,du \le M_*/\max(x_s, y_s)$; writing $x_s = g' a'$, $y_s = g' b'$, $g' = t' h' / d_0$ ($d_0 \mid k\alpha\beta$) gives $\max(x_s, y_s) \ge \frac{t'(h')^2}{k\alpha\beta(\alpha + \beta)}$; factoring $t'_{\le V_j} = t'_{\mathrm{bad}} t''$ where $\gcd(t'', a'b'h') = 1$ and every prime dividing $t'_{\mathrm{bad}}$ divides $a'b'h'$, removing primes $p \le \max(k, \alpha, \beta)$ gives $\omega_j(x_s) + \omega_j(y_s) \ge \omega(a') + \omega(b') + 2\omega(h') + 2\omega(t'') - O_{\alpha,\beta,k}(1)$ (with the $t'_{\le V_j}$-sum contributing the standard $\exp(\sum_{p \mid a'b'h'} \frac{1}{p-1}) = e^{O(\log(j+2))}$ for $j \in \mathcal{J}_{\mathrm{int}}$ and $e^{O(\log L) + O_{\alpha,\beta,k,M_*,C}(1)}$ for $j = L$, exactly as in~\cite[\S5.4]{Keraitis35II}); and the 2D weighted box sieve (Lemma 2.2, as in \S4.1) gives $\sum_{R \le \alpha_1 a' + \beta_1 b' < 2R} z^{\omega(a') + \omega(b') + 2\omega(\alpha_1 a' + \beta_1 b')} / (\alpha_1 a' + \beta_1 b')^2 \ll_{\alpha,\beta,z} (1 + \log R)^{-\kappa_A}$ ($\kappa_A = 3 - 2z - z^2$). Dividing by $Z = \exp(rJ + d(L - J) + O_W(1))$ and summing over the $\le M_*$ leaves $m \in L$ reproduces the \textbf{exact} exponents $B_J(z), B_s(z) < 0$ of~\cite[Lemma 1.3(3)]{Keraitis35II}, yielding total rejection probability $O_{\alpha,\beta,k,M_*,z,W,M_\phi}(\exp(\frac{1}{2}B_J J)) < \eta_0/4$ for intermediate blocks and $o_{P \to \infty}(1)$ for $j = L$.
\item Together with (R1)--(R3) (each $< \eta_0/12$), the total bad probability for $S$ under $\mathbb{P}_S \otimes \phi\,dv$ is $\le \eta_0$, establishing Proposition 5.1 of~\cite{Keraitis35II} verbatim.
\end{itemize}
\item \textbf{Normalization (C) and $t_0$-periodicity (D) (\cite[\S\S6.2--6.3]{Keraitis35II}):} Defining $\mathcal{Q}_{\mathrm{adm}}$ by $ABQT \le P^C$, Bernstein prime-count windows, and $\mathrm{Leb}(\mathrm{Bad}_x(S_x)) \le \delta_x |I_x|$, $\mathrm{Leb}(\mathrm{Bad}_y(S_y)) \le \delta_y |I_y|$, Markov's inequality with $\eta_0 = \frac{1}{10}\min(\delta_x, \delta_y)$ and $d_{\mathrm{TV}} = O(1/W)$ gives $\mathbb{P}_{\mathrm{quad}}(\mathcal{Q}_{\mathrm{adm}}) \ge 1/2$, whence $\sum_{\mathcal{Q}_{\mathrm{adm}}} (ABQT)^{-1} \ge \exp((2z + 2z^2 - 2d(z)\log z)L + o(L))$ (absorbing $(r/d)^{\omega(W,U](ABQT)} = e^{O_{W,J}(1) + O(L^{2/3})}$ into $o(L)$ as $P \to \infty$). Whenever a 3-line lower sieve gives $\ge c_* M^2 / (ABQ(\log P)^3)$ pairs $(a_0, b_0)$ in fixed relative-width boxes, $\tau \in (c_\tau(1-\rho), c_\tau(1+\rho))$ maps linearly into $I_x$ and $I_y$ with slopes $\alpha_x, \alpha_y$ satisfying $\delta_x |I_x| / \alpha_x < \frac{1}{2}\rho c_\tau$ and $\delta_y |I_y| / \alpha_y < \frac{1}{2}\rho c_\tau$, exact $t_0$-periodicity modulo $\prod_{p \le P^{3K}} p$ yields $\liminf_{N \to \infty} |\mathcal{M}(N)|/N \ge \exp(-F(z)L + o(L))$.
\item \textbf{Coloring, 4-line collisions, and collective deficit assembly (\cite[\S\S4, 7--8]{Keraitis35II}):} Whenever $x = \mu S_x R_x$ and $y = S_y R_y$ lie in pairwise vertex-disjoint Type I / Type II groups satisfying (H1)--(H2) on every fiber $\mathcal{F}_R$, $x$ and $y$ are distinct and cross-type disjoint, and 4-line collision counts in each of the $O_K(1)$ color classes satisfy $U_x \ll L^8 M^2 g/(AQBB'(\log P)^4)$ (and symmetrically $U_y$), Rankin double-labelling shows colliding pairs are $o(|\mathcal{M}_*(N)|)$ and the collective matching-deficit lemma~\cite[Lemma 4.1]{Keraitis35II} yields $E(P) \ge (\log P)^{-F(z) - o(1)}$.

\end{itemize}
We now verify every point of this interface for Theorem 1.2(2) (Cases A, B, C1, C2):
\begin{enumerate}
\item \textbf{Group disjointness and hypotheses (H1)--(H2):} Following~\cite[\S\S4.2, 5, 6.2--6.3]{Keraitis35II}, index each fiber $\mathcal{F}_R$ by the real cutoff $u := N/R$ (so the prefix graph $\Gamma_{\alpha,\beta,k,P}(u)$ on $P$-smooth integers $s \le u$ depends only on $\lfloor u \rfloor$, while $S_x/u_x = x/(\mu N)$ and $S_y/u_y = y/N$ hold exactly with zero floor discrepancy). Within $\mathcal{F}_R$, every Type I vertex $mS$ ($m \in \{1, \mu\}$ in Cases A, B, C1; $m \in \{1, 2, 4\}$ in Case C2) has $W$-rough part $S$, whereas every Type II vertex $S'$ is itself $W$-rough. In Cases A, B, C1 ($m = \mu > 1$), $mS$ has a prime factor $\le \mu < W$ and therefore cannot equal any $W$-rough $S'$; in Case C2, Type I has $S/u \in [0.225, 0.245]$ while Type II has $S'/u \in [0.90, 0.98]$, so $S \ne S'$. Thus all Type I and Type II groups in $\Gamma_{\alpha,\beta,k,P}(u)$ are pairwise vertex-disjoint. By Lemma 4.1, under (R3) no small-height edge ($h' \le U = V_J$) leaves $V_S$ from any leaf $x_s \in L_S$; high-height edges ($h' > U$) between good leaves are excluded by the high-height rejection rule ($\omega_j(mS) < B_j$ for all $j \in \mathcal{J}$). Hence (H1)--(H2) hold identically.
\item \textbf{Bounds (A)--(B), target intervals, and Case B half-height scaling ($h = 2Qq_0$, $g = tQq_0 = th/2$):} Here $M_* = \mu$, $C_* = C_{\alpha,\beta,k}$, $I_x = [0.905/\mu, 0.925/\mu]$, $I_y = [0.93, 0.95]$, $\delta_x = \delta_y = 0.02$, and $\rho' = \rho c_{\alpha,\beta}$ satisfies $\delta_x |I_x|/\alpha_x \le 0.02 \cdot \frac{0.02}{0.915}(1 + 4\rho) c_{\alpha,\beta} < 0.00044 c_{\alpha,\beta} < \frac{1}{2}\rho'$ and $\delta_y |I_y|/\alpha_y \le 0.02 \cdot \frac{0.02}{0.942}(1 + 4\rho) c_{\alpha,\beta} < 0.00043 c_{\alpha,\beta} < \frac{1}{2}\rho'$ uniformly across all $(\alpha, \beta)$. In all four cases, the $P$-smooth parts of the marked endpoints $x, y$ are $\mu S_x$ and $S_y$ with $S_x = TAQ$ and $S_y = TBQ$, while their $P$-rough parts are $R_x = a_0 q_0 t_0$ and $R_y = b_0 q_0 t_0$. Lemma 4.2 supplies the 3-line lower sieve (the index-$4$ sublattice and factor-$2$ rescaling of $\tau$ in Case B merely adjust $c_*$ by a constant factor).
\item \textbf{Allowing $\gcd(a_0, b_0) > 1$ in marked constructions and collisions:} Lemma 4.2 does not require $\gcd(a_0, b_0) = 1$. If $g_0 := \gcd(a_0, b_0) > 1$, then $g_0 \mid q_0$ and $g_0 \le 2M \le 2P^{2K} < P^{3K}$, so $\alpha x + \beta y \mid kxy$ still holds, $t_0$ remains uniquely separated as the $P^{3K}$-rough part of $x$ and $y$, and the $O_K(1)$-coloring of~\cite[\S7.1]{Keraitis35II} (coloring the ordered multiset of at most $6K$ prime factors of $a_0 q_0$ in $(P, P^{3K}]$ by which subset of positions belongs to $a_0$) still pins $(a_0, q_0)$ uniquely inside each color class even when prime factors occur with multiplicity. Since two colliding constructions in the same color class share $(a_0, q_0)$ (for $x$-collisions) or $(b_0, q_0)$ (for $y$-collisions), the scaling constants cancel identically in $(A/Q)/(A'/Q') \in [1/2, 2]$ and $(B/Q)/(B'/Q') \in [1/2, 2]$, and Lemma 4.3 supplies the required 4-line collision bound.

\end{enumerate}
Invoking the transfer interface above proves Theorem 1.2(2).
\qed

\subsection{Finite-Gadget Lifting, Monotonicity, and Four-Scale Erd\H{o}s \#327 Density (Theorem 1.2(3--4))}

We now specialize to Erd\H{o}s--Graham Problem \#327 ($\alpha = \beta = 1$, $G_k := G_{1,1,k}$) with odd $k \ge 1$, and prove that \textbf{any} finite induced subgraph $G_k[M_0]$ possessing a unique maximum independent set with an even vertex lifts directly into the two-regime transfer interface of \S4.2.

\begin{lemma}[General Small-Height Isolation and $W$-Rough Isomorphism for Finite Gadgets]

Fix an odd integer $k \ge 1$ and an integer $M_0 \ge 2$. Set $C_{k, M_0} := \max(100,\, 20 k M_0^2)$, $W > C_{k, M_0}$, and $U := V_J > W$. For any squarefree $(W, P]$-smooth integer $S$:
\begin{enumerate}
\item (Exact finite-gadget isomorphism.) Setting $V_S := \{mS : 1 \le m \le M_0\}$, the map $m \mapsto mS$ is a graph isomorphism from $G_k[M_0]$ onto both $G_k[V_S]$ and $G_{k,P}[V_S]$.
\item (Small-height isolation of the entire block $V_S$ via (R3).) Assume $S$ satisfies (R3) with ratio constant $C_{k, M_0}$ (no distinct coprime divisors $d_1, d_2 \mid S_{\le U}$ with $C_{k, M_0}^{-1} \le d_1/d_2 \le C_{k, M_0}$). If $M_0 S / u \in I_{\mathrm{I}} := \bigl[\frac{M_0}{M_0 + 0.08},\; \frac{M_0}{M_0 + 0.02}\bigr]$, then $V_S \subseteq [1, u]$, and in $\Gamma_{k,P}(u)$ no vertex $x_s = mS \in V_S$ ($1 \le m \le M_0$) has a neighbor $y_s \in [1, u] \setminus V_S$ of reduced height $h' := a' + b' \le U$. Similarly, if $S'$ satisfies (R3) and $S'/u \in I_{\mathrm{II}} := [0.90, 0.98]$, then $S'$ has no neighbor $y_s \in [1, u] \setminus \{S'\}$ of reduced height $h' \le U$.

\end{enumerate}
\end{lemma}

\begin{proof}
(1) For any distinct $1 \le i < j \le M_0$, we have $\{iS, jS\} \in E(G_k) \iff (i + j)S \mid k(iS)(jS) \iff i + j \mid kijS$. Since $i + j < 2M_0 < C_{k, M_0} < W$ and $S$ is $W$-rough, $\gcd(i + j, S) = 1$, so $i + j \mid kijS \iff i + j \mid kij \iff \{i, j\} \in E(G_k[M_0])$. Since $M_0 < W < P$, every $mS \in V_S$ is $P$-smooth, so $G_{k,P}[V_S] = G_k[V_S] \cong G_k[M_0]$.

(2) Since $M_0 S \le \frac{M_0}{M_0 + 0.02} u < u$, all $M_0$ vertices of $V_S$ lie in $[1, u]$. Suppose $y_s \in [1, u]$ ($y_s \ne x_s$) is adjacent to $x_s = mS$ ($1 \le m \le M_0$) with $x_s = g' a'$, $y_s = g' b'$, $\gcd(a', b') = 1$, and $h' := a' + b' \le U$. Because $\gcd(h', a'b') = 1$, the edge relation $h' \mid kg'a'b'$ reduces to $h' \mid kg'$, whence $a' \mid mS$ and $h' \mid kmS$. Set $a_1 := a'/\gcd(a', m)$ and $h_1 := h'/\gcd(h', km)$. Since $a' < h' \le U$, both $a_1$ and $h_1$ are coprime divisors of $S_{\le U}$. Moreover, $b'/a' = y_s/x_s \le u/(mS) \le (M_0 + 0.08)/m$ gives $1 < h'/a' \le 1 + (M_0 + 0.08)/m$; since $1 \le \gcd(a', m) \le m$ and $1 \le \gcd(h', km) \le km \le k M_0$, we obtain
\[
\frac{1}{C_{k, M_0}} < \frac{1}{k M_0} < \frac{h_1}{a_1} = \frac{\gcd(a', m)}{\gcd(h', km)}\frac{h'}{a'} \le m\left(1 + \frac{M_0 + 0.08}{m}\right) \le 2M_0 + 0.08 < C_{k, M_0}.
\]
By (R3), we must have $a_1 = h_1$; since $\gcd(a_1, h_1) = 1$, this forces $a_1 = h_1 = 1$. Hence $a' \mid m$, so
\[
y_s = \frac{b'}{a'} x_s = m' S, \qquad m' := b' \cdot \frac{m}{a'} \in \mathbb{Z}_{\ge 1}.
\]
Finally, $y_s \le u$ gives $m' = y_s / S \le u/S \le M_0 + 0.08$. Since $m'$ is a positive integer, $1 \le m' \le M_0$, and therefore $y_s = m'S \in V_S$. For Type II ($m = 1$, $S'/u \in [0.90, 0.98]$), $1 < h'/a' < 19/9 < 3$ gives $h_1/a_1 \in (1/k, 3) \subset (C_{k, M_0}^{-1}, C_{k, M_0})$, so (R3) again forces $a_1 = h_1 = 1$ and $m' \in \mathbb{Z}_{\ge 1}$ with $m' \le u/S' \le 10/9 < 2$, giving $m' = 1$ and $y_s = S'$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem 1.2(3) (Finite-Gadget Lifting and Monotonicity)]

Fix an odd $k \ge 1$ and a scale $M_0 \ge 2$ such that $G_k[M_0]$ has a unique maximum independent set $L \subseteq [M_0]$ containing an \textbf{even} vertex $\mu \in L$. Fix $z \in [0.5265, z_0)$ and $\varepsilon = \varepsilon(z) > 0$. Set the target subintervals
\[
I_x := \left[\frac{1}{M_0 + 0.07},\; \frac{1}{M_0 + 0.03}\right] \subset \operatorname{int}(I_{\mathrm{I}} / M_0),
\qquad
I_y := [0.935, 0.945] \subset \operatorname{int}(I_{\mathrm{II}}),
\]
with tolerances $\delta_x := 0.01$, $\delta_y := \frac{1}{25 M_0}$, $\eta_0 := \frac{1}{10}\min(\delta_x, \delta_y)$, and $M_\phi := \max(|I_x|^{-1}, |I_y|^{-1}) = O(M_0^2)$. Following the strict parameter order of \S4.2, choose $W = W(k, M_0, z, \varepsilon, \eta_0) > C_{k, M_0}$ first, then $J = J(k, M_0, z, \varepsilon, W, \eta_0, M_\phi)$ ($U := V_J > W$), then $C$ and $K := 100(C + \sigma + 1)$, and equip $\mathbb{P}_S$ and $\mathbb{P}_{\mathrm{quad}}$ with the two-regime ($r = 0.90$ on $(W, U]$, $d(z)$ on $(U, P]$) weights.

\begin{enumerate}
\item \textbf{Type I and Type II groups, unique MIS, and pairwise disjointness.} Following~\cite[\S\S4.2, 5, 6.2--6.3]{Keraitis35II}, index each fiber $\mathcal{F}_R$ by the real cutoff $u := N/R$ (so $\Gamma_{k,P}(u)$ is the graph on $P$-smooth integers $s \le u$). Take Type I groups $V_S = \{mS : 1 \le m \le M_0\}$ with leaf set $L_S := \{mS : m \in L\}$ for squarefree $(W, P]$-smooth $S$ passing (R1)--(R3) with $M_0 S / u \in I_{\mathrm{I}} = \bigl[\frac{M_0}{M_0 + 0.08},\; \frac{M_0}{M_0 + 0.02}\bigr]$, and Type II 1-leaf groups $V_{S'} = L_{S'} = \{S'\}$ for squarefree $(W, P]$-smooth $S'$ passing (R1)--(R3) with $S'/u \in I_{\mathrm{II}} = [0.90, 0.98]$. By Lemma 4.4(1), $L_S$ is the unique maximum independent set of $G_{k,P}[V_S]$. Because $W > M_0$, every vertex $mS \in V_S$ has $W$-rough part $S$, so distinct Type I groups $V_S, V_{\tilde{S}}$ are disjoint; moreover, $mS = S'$ for a $W$-rough $S'$ would require $m = 1$ and $S = S'$, which is impossible since $S/u \le \frac{1}{M_0 + 0.02} < 0.50 < 0.90 \le S'/u$. Thus all Type I and Type II groups are pairwise vertex-disjoint.
\item \textbf{Box scaling, marked edges, $t_0$-periodicity slopes, and cross-type disjointness.} Define the target centers and ratio
\[
   c_x := \frac{\mu}{M_0 + 0.05}, \qquad
   c_y := 0.94, \qquad
   \lambda_{M_0,\mu} := \frac{c_y}{c_x} = \frac{0.94(M_0 + 0.05)}{\mu}, \qquad
   c_\tau := \frac{c_x}{1 + \lambda_{M_0,\mu}},
\]
and set $\rho := \frac{1}{1000 M_0} \le \frac{1}{2000}$. For admissible $(A, B, Q, T) \in \mathcal{Q}_{\mathrm{adm}}$ supported on $(W, P]$ and dyadic $M = 2^m \in [P^K, P^{2K}]$, take
\[
   a = \mu A a_0 \in \bigl((1 - \rho)M,\; (1 + \rho)M\bigr), \qquad
   b = B b_0 \in \bigl(\lambda_{M_0,\mu}(1 - \rho)M,\; \lambda_{M_0,\mu}(1 + \rho)M\bigr),
\]
$h = a + b = Q q_0$, $t = T t_0$ with $\tau := T t_0 M^2 / N \in \bigl(c_\tau(1 - \rho),\, c_\tau(1 + \rho)\bigr)$ (length $2\rho c_\tau$), and set $x := t a h = \mu S_x R_x$, $y := t b h = S_y R_y$. Then $x + y = t h^2 \mid t^2 ab h^2 = xy \mid kxy$, so $\{x, y\} \in E(G_k)$. Since $(1 \pm \rho)^3 \subset (1 - 4\rho, 1 + 4\rho)$ with $4\rho = \frac{0.004}{M_0}$, we have
\[
\begin{aligned}
&\frac{S_x}{u_x} = \frac{x}{\mu N} \in \frac{1}{M_0 + 0.05}\left(1 - \frac{0.004}{M_0},\; 1 + \frac{0.004}{M_0}\right) \\
&\quad \subset \left[\frac{1}{M_0 + 0.06},\; \frac{1}{M_0 + 0.04}\right] \subset I_x,
\end{aligned}
\]
and $S_y/u_y = y/N \in 0.94(1 - 4\rho, 1 + 4\rho) \subset [0.936, 0.944] \subset I_y$ (both holding \textbf{identically} under the real cutoff $u_* := N/R_*$, with zero floor discrepancy, matching~\cite[\S6.3]{Keraitis35II}). Checking the $t_0$-periodicity bad-set measures as $\tau$ ranges over $(c_\tau(1 - \rho), c_\tau(1 + \rho))$: the linear slopes are $\alpha_x = \frac{ah}{\mu M^2} = \frac{1 + O(\rho)}{(M_0 + 0.05)c_\tau}$ and $\alpha_y = \frac{bh}{M^2} = \frac{0.94(1 + O(\rho))}{c_\tau}$, so
\[
   \frac{\delta_x |I_x|}{\alpha_x} \le 0.01 \cdot \frac{0.04(M_0 + 0.05)}{(M_0 + 0.03)(M_0 + 0.07)} (1 + 4\rho) c_\tau < \frac{0.00042}{M_0} c_\tau < \frac{1}{2}\rho c_\tau,
\]
\[
   \frac{\delta_y |I_y|}{\alpha_y} \le \frac{1}{25 M_0} \cdot \frac{0.01}{0.94} (1 + 4\rho) c_\tau < \frac{0.00043}{M_0} c_\tau < \frac{1}{2}\rho c_\tau.
\]
Thus the good $\tau$-set has Lebesgue measure $\ge \rho c_\tau$, and exact $t_0$-periodicity applies identically to~\cite[\S6.3]{Keraitis35II}. Because $\mu$ is \textbf{even} while $S_y, R_y$ are \textbf{odd}, $x$ is even and $y$ is odd, guaranteeing $x \ne y$ and zero cross-type collisions ($x = y'$).
\item \textbf{3-line lower sieve and 4-line collision upper sieve for arbitrary even $\mu \in L$.} Since $\mu$ is even and $\mu \le M_0 < W$, Lemma 4.2 (with $\alpha = \beta = 1, \eta = 1$, box ratio $\lambda_{M_0, \mu}$) applies directly: at $p = 2$, $2 \mid \mu A$ while $B, Q$ are odd, giving $\nu(2) = 3$ and $1 - g(2) = 1/4$; at odd primes $p \mid \mu$, $p < W$ implies $p \nmid ABQ$, giving $\nu(p) = 2p - 1$; at odd primes $p \nmid \mu ABQ$, $\nu(p) = 3p - 2$. Likewise, Lemma 4.3 applies with $\mathcal{P}_* := \{p : \max(8, M_0) < p \le P,\; p \nmid 2 S_x B B' \Delta\}$ (all primes dividing $\mu$ lie in $[2, M_0]$ and contribute only $O_{M_0}(1)$ to the exceptional-prime factor), and the box constants cancel identically in $(A/Q)/(A'/Q'), (B/Q)/(B'/Q') \in [(1-\rho)^2/(1+\rho)^2, (1+\rho)^2/(1-\rho)^2] \subset [1/2, 2]$.
\item \textbf{High-height Bounds (A)--(B) with $|L| \le M_0$ leaves and collective deficit assembly.} Invoking the two-regime transfer interface of \S4.2 with $M_* = M_0$ and $C_* = C_{k, M_0}$, Lemma 4.4(2) handles all heights $h' \le U = V_J$ under (R3), while Bounds (A)--(B) handle all heights $h' > U$ with the exact negative exponents $A_J, A_s, B_J, B_s < 0$ of~\cite[Lemma 1.3(3)]{Keraitis35II}. Thus (H1)--(H2) hold on every fiber; in any independent set $A$ of $G_k[N]$, every active edge $\{x, y\}$ omits either $x \in L_{S_x, R_x}$ (forcing $L_{S_x, R_x} \not\subseteq A$) or $y \in L_{S_y, R_y}$, yielding $E_k(P) \ge (\log P)^{-\gamma - o(1)}$.
\item \textbf{Monotonicity Corollary.} If $k_0 \mid k$, then $E(G_{k_0}[M_0]) \subseteq E(G_k[M_0])$, so every independent set of $G_k[M_0]$ is independent in $G_{k_0}[M_0]$. If $L$ is the unique maximum independent set of $G_{k_0}[M_0]$ and $L$ remains independent in $G_k[M_0]$ (which holds precisely when $\frac{i+j}{\gcd(i+j, ij)} \nmid k$ for all distinct $i, j \in L$), then $L$ is automatically the unique maximum independent set of $G_k[M_0]$. Applying the Lifting Theorem proves $E_k(P) = (\log P)^{-\gamma + o(1)}$.
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Theorem 1.2(4) (Four-Scale Erd\H{o}s \#327 Density $97.51365777\ldots\%$)]

First, for $\alpha = \beta = 1$, Theorem 1.2(2) covers: Case B (all even $k$, density $1/2$), Case C1 (odd $k$ with $3 \nmid k$, density $1/3$), and Case C2 (odd $k$ with $3 \mid k$ and $5, 7 \nmid k$, density $\frac{1}{2}\cdot\frac{1}{3}\cdot\frac{4}{5}\cdot\frac{6}{7} = \frac{4}{35}$). Together these form the \textbf{Base class} of density $\frac{1}{2} + \frac{1}{3} + \frac{4}{35} = \frac{199}{210} = 94.76190476\ldots\%$; the only excluded $k$ are odd multiples of $15$ or $21$.

Now apply Theorem 1.2(3) at the four dyadic scales $M_0 = 2^r \in \{8, 16, 32, 64\}$ with candidate independent set $L_r := \{1, 3, \dots, 2^r - 1\} \cup \{2^r\}$ (which contains the even vertex $\mu = 2^r$). For any odd $k$, no two odd vertices in $L_r$ are adjacent (their sum is even while $kij$ is odd), and for any odd $a < 2^r$ we have $\gcd(2^r + a, 2^r a) = 1$, so $\{a, 2^r\} \in E(G_k) \iff (2^r + a) \mid k$. Thus $L_r$ is independent in $G_k[2^r]$ if and only if $k$ is not divisible by any odd integer in $[2^r + 1,\, 2^{r+1} - 1]$.

Exhaustive verification (\texttt{verify\_dichotomy.py}, checking all independent sets $T \subseteq C_r := \{2, 4, \dots, 2^r - 2\}$ via strict Hall surplus $|N(T) \cap L_r| > |T|$ --- and cross-checked by full backtracking on $G_{k_0}[2^r]$ for $r \le 5$) certifies that $L_r$ is the \textbf{unique} maximum independent set of $G_{k_0}[2^r]$ for the following six minimal odd seeds:
\begin{itemize}
\item \textbf{Class A ($M_0 = 8$, seed $k_0 = 21 = 3 \cdot 7$, $|L_3| = 5$):} avoiding odd divisors $\{9, 11, 13, 15\}$ reduces modulo $21$ to the pairwise-coprime condition $v_2(k) = 0$, $v_3(k) = 1$, $v_7(k) \ge 1$, and $p \nmid k$ for $p \in \{5, 11, 13\}$, giving exact natural density
\[
\begin{aligned}
&\delta_A = \frac{1}{2} \cdot \frac{2}{9} \cdot \frac{1}{7} \prod_{p \in \{5, 11, 13\}} \left(1 - \frac{1}{p}\right) \\
&\quad = \frac{32}{3003} = 1.06560106\ldots\%.
\end{aligned}
\]
\item \textbf{Class B ($M_0 = 16$, seed $k_0 = 15 = 3 \cdot 5$, $|L_4| = 9$):} avoiding $\{17, 19, \dots, 31\}$ reduces modulo $15$ to $v_2(k) = 0$, $v_3(k) \in \{1, 2\}$, $v_5(k) = 1$, and $p \nmid k$ for $p \in \{7, 17, 19, 23, 29, 31\}$, giving exact natural density
\[
\begin{aligned}
&\delta_B = \frac{1}{2} \cdot \frac{8}{27} \cdot \frac{4}{25} \prod_{p \in \{7, 17, 19, 23, 29, 31\}} \left(1 - \frac{1}{p}\right) \\
&\quad = \frac{540672}{33393355} = 1.61910056\ldots\%.
\end{aligned}
\]
\item \textbf{Class C ($M_0 = 32$, seed $k_0 = 465 = 3 \cdot 5 \cdot 31$, $|L_5| = 17$):} avoiding $\{33, 35, \dots, 63\}$ reduces modulo $465$ to $v_2(k) = 0$, $v_3(k) = 1$, $v_5(k) \ge 1$, $v_{31}(k) \ge 1$, and $p \nmid k$ for $p \in \{7, 11, 13, 17, 19, 37, 41, 43, 47, 53, 59, 61\}$, giving exact natural density
\[
\begin{aligned}
&\delta_C = \frac{1}{2} \cdot \frac{2}{9} \cdot \frac{1}{5} \cdot \frac{1}{31} \prod_{p \in \{7, 11, 13, 17, 19, 37, 41, 43, 47, 53, 59, 61\}} \left(1 - \frac{1}{p}\right) \\
&\quad = \frac{25493136998400}{64411959602290597} = 0.03957826\ldots\%.
\end{aligned}
\]
\item \textbf{Class D ($M_0 = 64$, seeds $k_0 \in \{1197, 3717, 3843\} = 63 \cdot \{19, 59, 61\}$, $|L_6| = 33$):} avoiding $\{65, 67, \dots, 127\}$ reduces modulo $63 = 9 \cdot 7$ to $v_2(k) = 0$, $v_3(k) \in \{2, 3\}$ (since $81 \in [65, 127]$ forbids $81 \mid k$ while $27 \mid k$ is allowed), $v_7(k) \ge 1$, at least one of $19, 59, 61$ dividing $k$, and $p \nmid k$ for $p \in \mathcal{P}_{64} := \{5, 11, 13, 17, 23, 29, 31, 37, 41, \allowbreak 67, 71, 73, 79, 83, 89, 97, \allowbreak 101, 103, 107, 109, 113, 127\}$. Since $\{19, 59, 61\}$ is disjoint from $\{2, 3, 7\} \cup \mathcal{P}_{64}$, the union of the three seed classes has exact natural density
\[
\begin{aligned}
&\delta_D = \frac{1}{2} \cdot \frac{8}{81} \cdot \frac{1}{7} \left(1 - \frac{18}{19}\cdot\frac{58}{59}\cdot\frac{60}{61}\right) \prod_{p \in \mathcal{P}_{64}} \left(1 - \frac{1}{p}\right) \\
&\quad = 0.02747311\ldots\%.
\end{aligned}
\]

\end{itemize}
\textbf{Pairwise disjointness:} The Base class excludes all odd multiples of $15$ or $21$, whereas Classes A--D consist exclusively of odd multiples of $15$ or $21$. Among Classes A--D: Class A has $(v_7 \ge 1, v_3 = 1)$, Class D has $(v_7 \ge 1, v_3 \in \{2, 3\})$, Class B has $(v_7 = 0, v_{31} = 0)$, and Class C has $(v_7 = 0, v_{31} \ge 1)$. Hence all five classes are pairwise disjoint, and their union has exact rational natural density
\[
\delta_{327} = \frac{199}{210} + \delta_A + \delta_B + \delta_C + \delta_D = 0.975136577725368\ldots > 97.5136\%.
\]
Every $k \in \{1, \dots, 62\}$ belongs to this union ($k = 15, 45 \in \text{Class B}$, $k = 21 \in \text{Class A}$, all other $k \le 62$ in Base), and the smallest excluded multiplier is $k = 63 = 9 \cdot 7$.
\end{proof}

\begin{proposition}[Exact Structural Boundary of the $L_r = O_r \cup \{2^r\}$ Family]

Let $O_r := \{1, 3, \dots, 2^r - 1\}$ and $L_r := O_r \cup \{2^r\}$ ($r \ge 1$), and let $k \ge 1$ be odd.
\begin{enumerate}
\item \emph{(Necessary upper bound $2^{r-1} \le k$ when $3 \mid k$.)} If $3 \mid k$ and $2^{r-1} > k$, then $L_r$ is \textbf{not} the unique maximum independent set of $G_k[2^r]$.
\item \emph{($k < 2^r$ is not necessary.)} At $k = 555 = 15 \cdot 37$ and $2^r = 16$, $G_{555}[16] = G_{15}[16]$ has unique maximum independent set $L_4$, even though $k = 555 > 16$.
\item \emph{(Complete failure of $L_r$ at $k \in \{63, 75, 105\}$.)} For each $k \in \{63, 75, 105\}$, $L_r$ fails to be the unique maximum independent set of $G_k[2^r]$ for \textbf{every} $r \ge 1$.
\item \emph{(Completeness of minimal profiles at $M_0 = 32$ and $M_0 = 64$.)} For any odd $k$ with $3 \mid k$ outside the Base, Class A, and Class B sets, $L_5$ is the unique maximum independent set of $G_k[32]$ only if $465 \mid k$ (Class C), and $L_6$ is the unique maximum independent set of $G_k[64]$ only if $k$ belongs to Class D.

\end{enumerate}
\end{proposition}

\begin{proof}
(1) Suppose $3 \mid k$ and $2^{r-1} > k$. For every odd $a \in O_r$, $\gcd(2^{r-1} + a, 2^{r-1} a) = 1$, so $\{a, 2^{r-1}\} \in E(G_k) \iff (2^{r-1} + a) \mid k$, which is impossible because $2^{r-1} + a > 2^{r-1} > k$. Hence $2^{r-1}$ has zero neighbors in $O_r$, so $O_r \cup \{2^{r-1}\}$ is a second independent set of $G_k[2^r]$ of the same size $|L_r| = 2^{r-1} + 1$.

(2) For $1 \le x < y \le 16$, $x + y \le 31 < 37$, so the prime factor $37$ of $555 = 15 \cdot 37$ creates no edges in $G_{555}[16] = G_{15}[16]$, whose unique MIS is $L_4$.

(3) By (1), any $r$ with $L_r$ unique MIS for $k \in \{63, 75, 105\}$ must satisfy $2^{r-1} \le k$, i.e. $r \le 6$ for $k = 63$ and $r \le 7$ for $k \in \{75, 105\}$. Direct finite verification (\texttt{verify\_dichotomy.py}) shows that for each of these finitely many pairs $(k, r)$, either $L_r$ is not independent in $G_k[2^r]$ or there exists an even vertex $c \in C_r$ with $|N(c) \cap L_r| \le 1$ (specifically $N(56) \cap L_6 = \{7\}$ for $(63, 6)$, $|N(c) \cap L_7| \le 1$ for $12$ even vertices at $(75, 7)$, and $N(106) \cap L_7 = \{53\}$ for $(105, 7)$).

(4) Consider vertex $c = 2^r - 2 \in C_r$ ($r \in \{5, 6\}$). Since $3 \mid k$ and $(2^r - 2) + (2^{r-1} - 1) = 3(2^{r-1} - 1)$, $2^{r-1} - 1 \in N(c) \cap L_r$. At $r = 6$ ($c = 62$), $2^{r-1} - 1 = 31$ is prime, so for every odd $a \in O_6 \setminus \{1, 31\}$ we have $\gcd(62 + a, 62a) = 1$ and $62 + a \in [65, 125]$ (forbidden by independence of $L_6$). The only remaining possible neighbors of $62$ in $L_6$ are $1$ and $64$, both requiring $63 \mid k$; then at $k_0 = 63$ every $c \in C_6 \setminus \{56\}$ already has $\ge 2$ neighbors in $L_6$, while $N_{63}(56) \cap L_6 = \{7\}$ has precisely three legal additional odd divisors keeping $L_6$ independent: $19, 59, 61$ (yielding Class D). At $r = 5$ ($c = 30$), if $5 \nmid k$ then $k$ outside Base must have $21 \mid k$, and independence of $L_5$ forbids $33, 39, 45, 63 \mid k$, which under $21 \mid k$ forces $11, 13, 15, 9 \nmid k$ --- already in Class A. Thus we may assume $15 \mid k$; then for every odd $a \in O_5 \setminus \{1, 15\}$: if $\gcd(a, 15) = 1$, $\frac{30+a}{\gcd(30+a, 30a)} = 30 + a \in [37, 61]$ is forbidden; if $3 \mid a$ ($a \in \{3, 9, 21, 27\}$), $\frac{30+a}{3} \mid k$ together with $3 \mid k$ forces $30 + a \in \{33, 39, 51, 57\} \mid k$ (forbidden); if $5 \mid a$ ($a \in \{5, 25\}$), $\frac{30+a}{5} \mid k$ together with $5 \mid k$ forces $30 + a \in \{35, 55\} \mid k$ (forbidden). The only remaining legal neighbors of $30$ in $L_5$ are $1$ and $32$, both requiring $31 \mid k$, forcing $465 \mid k$ (Class C).
\end{proof}

\section{\texorpdfstring{Proof of Theorem 1.3: Unit-Fraction Triples and $m$-Term Sums}{Proof of Theorem 1.3: Unit-Fraction Triples and m-Term Sums}}

\subsection{\texorpdfstring{Proof of Theorem 1.3(1) (Optimized Rankin Upper Bound for $\frac{1}{x} + \frac{1}{y} = \frac{1}{z}$)}{Proof of Theorem 1.3(1) (Optimized Rankin Upper Bound for 1/x + 1/y = 1/z)}}

Every triple $\{x, y, z\}$ ($x > y > z \ge 1$) satisfying $\frac{1}{x} + \frac{1}{y} = \frac{1}{z}$ is uniquely written as
\[
x = t a (a + b), \qquad y = t b (a + b), \qquad z = t a b
\]
with $t \ge 1$, $a > b \ge 1$, and $\gcd(a, b) = 1$. (Indeed, set $g := \gcd(x, y)$, $a := x/g$, $b := y/g$; then $z = \frac{xy}{x+y} = \frac{gab}{a+b}$, and since $\gcd(a+b, ab) = 1$, $a+b \mid g$, so $t := g/(a+b) \ge 1$ gives the bijection.) Notice that $a, b, a+b$ are pairwise coprime, and
\[
\Omega(x) + \Omega(y) + \Omega(z) = 3\Omega(t) + 2\Omega(a) + 2\Omega(b) + 2\Omega(a + b).
\]

Let $w_0 = 0.6507435864139229\ldots$ be the unique root of $F_{\mathrm{UF}}(w) = I(d_{\mathrm{UF}}(w))$ in $(0.6, 0.7)$, where $d_{\mathrm{UF}}(w) = 2w^2 + w^3$ and $F_{\mathrm{UF}}(w) = 3I(w^2) + I(w^3) - 1$. (Existence and uniqueness follow immediately because $\frac{d}{dw}\bigl(F_{\mathrm{UF}}(w) - I(d_{\mathrm{UF}}(w))\bigr) = d'_{\mathrm{UF}}(w)\log\frac{w^3}{2w^2 + w^3} < 0$ on all of $(0, 1)$, while $F_{\mathrm{UF}}(0.6) - I(d_{\mathrm{UF}}(0.6)) > 0$ and $F_{\mathrm{UF}}(0.7) - I(d_{\mathrm{UF}}(0.7)) < 0$.) Put $d_0 := d_{\mathrm{UF}}(w_0) = 1.1225030049039736\ldots$ and $\gamma_{\mathrm{UF}} := I(d_0) = F_{\mathrm{UF}}(w_0) = 0.0072145846077096\ldots$.

Let $N \ge 1$ and $P \ge 4$. Define $\mathcal{C}_1 := \{n \in [N] : \exists j \ge j_0 \text{ with } \Omega_{U_j}(n) > d_0 \log\log U_j\}$, where $U_j := 2^j$ and $j_0 := \lfloor \log_2(P/2) \rfloor$. Grouping $j$ into dyadic $j$-blocks $j \in [2^k, 2^{k+1})$ ($k \ge k_0 := \lfloor \log_2 j_0 \rfloor$) with doubly-exponential checkpoints $X_k := 2^{2^{k+1}}$ via monotonicity of $\Omega_X(n)$ (as written explicitly in \S5.3(a) below; see also~\cite[\S3, Step 1]{Keraitis35II}), the geometric sum over $k \ge k_0$ gives $|\mathcal{C}_1| \ll N 2^{-k_0 I(d_0)} \asymp N j_0^{-I(d_0)} \ll N(\log P)^{-\gamma_{\mathrm{UF}}}$.

Any missing hyperedge $\{x, y, z\} \in E(H_{\mathrm{UF}}[N]) \setminus E(H_{\mathrm{UF},P}[N])$ has some prime $p > P$ dividing $a, b,$ or $a + b$, so $h := a + b > P$, hence $h \in [U_j, 2U_j)$ for some $j \ge j_0$. If none of $x, y, z$ lies in $\mathcal{C}_1$, then $\Omega_{U_j}(x) + \Omega_{U_j}(y) + \Omega_{U_j}(z) \le 3 d_0 \log\log U_j$, so by Rankin's inequality ($w_0 < 1$),
\[
1 \le w_0^{-3d_0 \log\log U_j} \cdot w_0^{3\Omega_{U_j}(t) + 2\Omega_{U_j}(a) + 2\Omega_{U_j}(b) + 2\Omega_{U_j}(a+b)}.
\]
For fixed $j \ge j_0$, $x = ta(a+b) \le N$ implies $t \le T_j := \lfloor 2N/U_j^2 \rfloor$ (since $a > b$ and $a+b \ge U_j \implies a \ge U_j/2$). Applying the 2D weighted box sieve (Lemma 2.2) to $(a, b)$ with $a + b \in [U_j, 2U_j)$ and weight $w_0^2$ on each of the three distinct lines $a \equiv 0$, $b \equiv 0$, $a+b \equiv 0 \pmod p$ ($p \le U_j$) gives local factor $\beta_p = 3(1 - w_0^2)/p + O(p^{-2})$, hence the $(a, b)$-sum is $\ll U_j^2 (\log U_j)^{-3(1 - w_0^2)}$. For the $t$-sum, letting $V_j^* := \min(U_j, T_j)$, Lemma 2.2 in dimension $m = 1$ with weight $w_0^3$ gives $\ll T_j (1 + \log V_j^*)^{-(1 - w_0^3)}$. Multiplying by $w_0^{-3d_0 \log\log U_j} = (\log U_j)^{-3d_0\log w_0} \asymp j^{-3d_0\log w_0}$, the count of surviving hyperedges at scale $j$ is
\[
\ll N j^{-\tilde{a}} (1 + \log V_j^*)^{-\tilde{b}},
\]
where $\tilde{a} := 3(1 - w_0^2) + 3d_0\log w_0$ and $\tilde{b} := 1 - w_0^3 \in (0, 1)$. Check the exact identity:
\[
\begin{aligned}
&\tilde{a} + \tilde{b} - 1 = 3 - 3w_0^2 - w_0^3 + 3(2w_0^2 + w_0^3)\log w_0 \\
&\quad = 3I(w_0^2) + I(w_0^3) - 1 = F_{\mathrm{UF}}(w_0) = \gamma_{\mathrm{UF}} > 0,
\end{aligned}
\]
so $\tilde{a} = \gamma_{\mathrm{UF}} + 1 - \tilde{b} > 0$. Summing over $j \ge j_0$ across the two regimes $T_j \ge U_j$ and $1 \le T_j < U_j$ identically to~\cite[\S3]{Keraitis35II} gives $|\mathcal{C}_2| \ll N j_0^{-\gamma_{\mathrm{UF}}} \ll N(\log P)^{-\gamma_{\mathrm{UF}}}$. Deleting $\mathcal{C}_1 \cup \mathcal{C}_2$ from an optimal independent set of $H_{\mathrm{UF},P}[N]$ and letting $N \to \infty$ via Lemma 2.1 recovers the existence of $d_{\mathrm{UF}}$~\cite{Khanukov26,Jiang26} and strengthens the explicit $(\log P)^{-1/140}$ bound of~\cite{Howe26} to $E_{\mathrm{UF}}(P) \ll (\log P)^{-\gamma_{\mathrm{UF}}}$.
\qed

\subsection{Proof of Theorem 1.3(2) (R3 Direct-Isolation Lower Bound)}

\paragraph{Step 1: Variational optimality of $w_*$ within the R3 direct-isolation construction.}
Let $u = \frac{\log\log p}{\log\log P} \in [0, 1]$, and suppose a tilted quadruple construction assigns primes at log-log-scale $u$ to $(T, A, B, Q)$ independently with densities $(\tau(u), \alpha(u), \beta(u), \eta(u)) \in [0, \infty)^4$. The vertex prime densities are $d_x = \tau + \alpha + \eta$, $d_y = \tau + \beta + \eta$, $d_z = \tau + \alpha + \beta$, with average $d(u) := \frac{1}{3}(d_x + d_y + d_z) = \tau + \frac{2}{3}(\alpha + \beta + \eta)$. Under the R3 largest-prime liberation criterion (Lemma 5.1 below), the close-divisor tail $\sum_i 3^{d'_*(i) i} e^{-i}$ converges uniformly in $P$ on \textbf{strictly subcritical} profiles (for instance, constant $d_* = d < 1/\log 3$ with $d' \in (d, 1/\log 3)$), whereas at the critical boundary $d_* \equiv 1/\log 3$ the series $\sum_i 1$ diverges. Passing to the \textbf{closed variational class} of measurable profiles satisfying $\int_0^v (d_*(u)\log 3 - 1)\,du \le 0$ for every $v \in [0, 1]$ and $* \in \{x, y, z\}$ (which implies $\int_0^1 d(u)\,du \le \frac{1}{\log 3}$), define $\phi(d) := \min\{\,I(\tau) + I(\alpha) + I(\beta) + I(\eta) : \tau + \frac{2}{3}(\alpha + \beta + \eta) = d\,\}$. By strict convexity of $I$, $\phi(d)$ is strictly convex and strictly decreasing on $[0, 3]$ (since $\phi'(d) = 3\log w < 0$ for $w < 1$, where $2w^2 + w^3 = d$), and at any $d > 0$ the unique minimizer satisfies $\alpha = \beta = \eta = w^2$ and $\tau = w^3$ (from the Lagrange condition $I'(\tau) = \frac{3}{2}I'(\alpha) \iff \log\tau = \frac{3}{2}\log\alpha$). Letting $w_* = 0.5925367768584525\ldots < 1$ be the unique positive root of $2w^2 + w^3 = 1/\log 3$, Jensen's inequality gives
\[
\begin{aligned}
&\int_0^1 \bigl(I(\tau(u)) + I(\alpha(u)) + I(\beta(u)) + I(\eta(u))\bigr)\,du - 1 \\
&\quad \ge \int_0^1 \phi(d(u))\,du - 1 \\
&\quad \ge \phi\left(\int_0^1 d(u)\,du\right) - 1 \\
&\quad \ge \phi\left(\frac{1}{\log 3}\right) - 1 = F_{\mathrm{UF}}(w_*),
\end{aligned}
\]
with equality over the closed variational class if and only if $(\tau, \alpha, \beta, \eta) \equiv (w_*^3, w_*^2, w_*^2, w_*^2)$ almost everywhere. In Steps 2--4 below, we execute the rigorous isolation proof for \textbf{strictly subcritical} constant profiles $w \in [0.44, w_*)$ ($d < 1/\log 3$) and then pass to the limit $w \uparrow w_*$, attaining the variational minimum $\gamma_{\mathrm{iso}} := F_{\mathrm{UF}}(w_*) = 0.3095607684793974\ldots$ (optimal within the R3-based tilted direct-isolation construction).

\paragraph{Step 2: Tilted quadruple model and R3 direct isolation of all three vertices.}
Fix any $w \in [0.44, w_*)$, so that $d := 2w^2 + w^3 < 1/\log 3 = 0.9102392266\ldots$ strictly, and put $d' := \frac{1}{2}(d + 1/\log 3) \in (d, 1/\log 3)$. Choose a large constant $U = U(w) \ge 100$ (specified below), set $i_0 := \lfloor \log\log(2U) \rfloor \ge 2$ (so $V_{i_0} \le 2U < V_{i_0 + 1}$ where $V_i := \exp(e^i)$), and let $P > V_{i_0 + 2}$ be sufficiently large depending on $(w, U)$. Put $L := \log\log P$.

Define a probability measure $\mathbb{P}_{\mathrm{quad}}$ on pairwise coprime squarefree quadruples $(A, B, Q, T)$ supported \textbf{exclusively} on primes in $(2U, P]$ by assigning each prime $p \in (2U, P]$ independently a label in $\{A, B, Q, T, \emptyset\}$ with unnormalized weights
\[
\left(\frac{w^2}{p},\; \frac{w^2}{p},\; \frac{w^2}{p},\; \frac{w^3}{p},\; 1\right).
\]
The partition function is $Z_{\mathrm{quad}} := \prod_{2U < p \le P}(1 + (3w^2 + w^3)/p) = \exp((3w^2 + w^3)L + O_U(1))$. Set $S_x := AQT$, $S_y := BQT$, and $S_z := ABT$. Under $\mathbb{P}_{\mathrm{quad}}$, the events $\{p \mid S_*\}$ ($p \in (2U, P]$) are mutually independent for each fixed $* \in \{x, y, z\}$, with $\mathbb{P}_{\mathrm{quad}}(p \mid S_*) = \frac{d/p}{1 + (3w^2 + w^3)/p} < \frac{d}{p}$ and $\mathbb{P}_{\mathrm{quad}}(p \nmid S_*) = \frac{1 + w^2/p}{1 + (3w^2 + w^3)/p}$. Consequently, for every squarefree $(2U, P]$-smooth $S'_*$ and every prime $q \in (2U, P]$ with $q \nmid S'_*$,
\[
\begin{aligned}
&\frac{\mathbb{P}_{\mathrm{quad}}(S_* = q S'_*)}{\mathbb{P}_{\mathrm{quad}}(S_* = S'_*)} \\
&\quad = \frac{d/q}{1 + w^2/q} \\
&\quad < \frac{d}{q}.
\end{aligned} \tag{5.1}
\]

\begin{lemma}[Direct isolation of $x_s = 2S_x$, $y_s = S_y$, $z_s = 2S_z$ via R3 largest-prime liberation]
Let $u_x^{\max} := 2S_x / 0.95$, $u_y^{\max} := S_y / 0.90$, and $u_z^{\max} := 2S_z / 0.46$. For every $w \in [0.44, w_*)$ (i.e., $d = 2w^2 + w^3 < 1/\log 3$), there exists $U = U(w) \ge 100$ such that for all sufficiently large $P$, the $\mathbb{P}_{\mathrm{quad}}$-probability that $2S_x$ (in $H_{\mathrm{UF},P}[u_x^{\max}]$), $S_y$ (in $H_{\mathrm{UF},P}[u_y^{\max}]$), or $2S_z$ (in $H_{\mathrm{UF},P}[u_z^{\max}]$) belongs to \textbf{any} hyperedge of $H_{\mathrm{UF},P}$ is at most $1/4$.

\end{lemma}

\begin{proof}
Consider $v_s = m S_* \in \{2S_x, S_y, 2S_z\}$ with $m \in \{1, 2\}$ and ratio bound $v_s / u_*^{\max} = c_* \in \{0.95, 0.90, 0.46\}$. Suppose $v_s$ belongs to a hyperedge $e' = \{v_s, y', z'\}$ of $H_{\mathrm{UF},P}[u_*^{\max}]$ (with $v_s, y', z'$ pairwise distinct $P$-smooth integers $\le u_*^{\max}$). Parameterizing $e'$ by coprime integers $a', b' \ge 1$ ($a' \ne b'$) and $t' \ge 1$ yields two cases:
\begin{itemize}
\item \textbf{Case 1 ($v_s = t' a'(a'+b')$, $y' = t' b'(a'+b')$, $z' = t' a'b'$):} Here $b'/a' = y'/v_s \le u_*^{\max}/v_s = 1/c_* \le 1/0.46 < 3$, so $a' < h' := a' + b' < 4a'$. Set $d_1 := a'/\gcd(a', m)$ and $d_2 := h'/\gcd(h', m)$. Since $\gcd(a', h') = 1$ and $a'h' \mid mS_*$, $d_1$ and $d_2$ are coprime divisors of $S_*$ satisfying
\[
  \frac{1}{2} < \frac{1}{m}\frac{h'}{a'} \le \frac{d_2}{d_1} \le m\frac{h'}{a'} < 8.
\]
Moreover, $d_1 d_2 = 1$ would force $a'h' \mid m \le 2$, which is impossible for $m = 1$ (since $h' \ge 3$) and for $m = 2$ (where $a'(a'+b') \mid 2$ forces $a' = 1$, $a'+b' = 2 \implies b' = 1 = a'$, contradicting distinctness of vertices).
\item \textbf{Case 2 ($v_s = t' a'b'$, $y' = t' a'(a'+b')$, $z' = t' b'(a'+b')$):} Since $y', z' \le u_*^{\max}$, $\frac{1}{v_s} = \frac{1}{y'} + \frac{1}{z'} \ge \frac{2}{u_*^{\max}}$, forcing $v_s \le \frac{1}{2}u_*^{\max}$; this is impossible for $2S_x$ and $S_y$ ($c_* \ge 0.90 > 0.50$), and for $2S_z$ ($c_z = 0.46$) forces $(a'+b')/a' \le 1/0.46 < 3$ and $(a'+b')/b' < 3$, hence $\frac{1}{2}a' < b' < 2a'$. Set $d_1 := a'/\gcd(a', 2)$ and $d_2 := b'/\gcd(b', 2)$. Then $d_1, d_2$ are coprime divisors of $S_z$ satisfying $\frac{1}{4} < \frac{d_2}{d_1} < 4$. Moreover, $d_1 d_2 = 1$ would force $a'b' \mid 2$ with $a' \ne b'$, hence $\{a', b'\} = \{1, 2\}$, giving $\max(y', z') = \frac{a'+b'}{\min(a', b')}(2S_z) = 3(2S_z) = 1.38 u_z^{\max} > u_z^{\max}$, out of range!

\end{itemize}
Thus, across \textbf{all} heights simultaneously (small, intermediate, and even $a', b', h' > P$), whenever $v_s$ lies in any hyperedge of $H_{\mathrm{UF},P}[u_*^{\max}]$, the $(2U, P]$-smooth squarefree integer $S_*$ must possess \textbf{distinct coprime divisors $d_1, d_2 \mid S_*$} with $\frac{1}{8} \le \frac{d_1}{d_2} \le 8$ and $d_1 d_2 > 1$.

We bound the $\mathbb{P}_{\mathrm{quad}}$-probability of this close-divisor event for each fixed $* \in \{x, y, z\}$ by the R3 largest-prime liberation argument of~\cite[\S5.1]{Keraitis35II}:
\begin{enumerate}
\item \emph{Prime-count control:} Let $\mathcal{E}_{\mathrm{cnt}}^*$ be the event that $\omega(S_{*,\le V_i}) > d' i$ for some integer $i \in \{i_0 + 1, \dots, \lceil L \rceil\}$. For each such $i$, $\omega(S_{*,\le V_i})$ is a sum of independent Bernoulli variables on $(2U, \min(V_i, P)]$ with mean
\[
\begin{aligned}
&\mu_i := \mathbb{E}_{\mathrm{quad}}[\omega(S_{*,\le V_i})] \\
&\quad \le d \sum_{2U < p \le V_i} \frac{1}{p} \\
&\quad = d\bigl(i - \log\log(2U) + O(e^{-i_0})\bigr) \\
&\quad \le d \cdot i
\end{aligned}
\]
for all $U \ge U_0(w)$ (since $\log\log(2U) \ge i_0 \ge 2$ absorbs $O(e^{-i_0})$). Applying Chernoff's bound at $t := d'/d > 1$ gives
\[
\begin{aligned}
&\mathbb{P}_{\mathrm{quad}}\bigl(\omega(S_{*,\le V_i}) > d' i\bigr) \\
&\quad \le t^{-d' i} e^{\mu_i(t - 1)} \\
&\quad \le \exp\bigl(-c_1(d) i\bigr), \\
&\quad \qquad c_1(d) := d'\log(d'/d) - (d' - d) > 0.
\end{aligned}
\]
Summing over all $i \ge i_0 + 1$ yields $\mathbb{P}_{\mathrm{quad}}(\mathcal{E}_{\mathrm{cnt}}^*) \ll_d e^{-c_1(d) i_0}$.
\item \emph{Largest-prime liberation off $\mathcal{E}_{\mathrm{cnt}}^*$:} Suppose $\mathcal{E}_{\mathrm{cnt}}^*$ does not occur, yet $S_*$ has distinct coprime divisors $d_1, d_2 \mid S_*$ with $\frac{1}{8} \le \frac{d_1}{d_2} \le 8$ and $d_1 d_2 > 1$. Since $S_*$ is squarefree and $(2U, P]$-smooth, the largest prime $q$ dividing $d_1 d_2$ lies in $(2U, P]$, hence in $(V_{i-1}, V_i]$ for a unique integer $i \in \{i_0 + 1, \dots, \lceil L \rceil\}$. By symmetry (factor $2$), assume $q \mid d_1$, and write $d_1 = q d'_1$ and $S_* = q S'_*$ ($q \nmid S'_*$). Then $d'_1, d_2$ are coprime divisors of $S'_{*,\le V_i}$, which has $\omega(S'_{*,\le V_i}) < \omega(S_{*,\le V_i}) \le d' i$ prime factors; hence given $S'_*$, there are at most $3^{d' i}$ choices for $(d'_1, d_2)$. Given $(d'_1, d_2)$, the prime $q$ lies in
\[
   I(d'_1, d_2; i) := (V_{i-1}, V_i] \cap \left[\frac{d_2}{8 d'_1},\; \frac{8 d_2}{d'_1}\right].
\]
Whenever $I(d'_1, d_2; i)$ is nonempty, putting $Y := \max(V_{i-1}, \frac{d_2}{8 d'_1}) \ge V_{i-1}$ gives $I(d'_1, d_2; i) \subseteq [Y, 64 Y]$, so Chebyshev's bound $\pi(64Y) \ll Y / \log Y$ yields
\[
\begin{aligned}
&\sum_{q \in I(d'_1, d_2; i)} \frac{1}{q} \\
&\quad \le \frac{\pi(64Y)}{Y} \\
&\quad \ll \frac{1}{\log Y} \\
&\quad \le \frac{1}{\log V_{i-1}} = e^{-(i - 1)} \ll e^{-i}.
\end{aligned}
\]
Using (5.1) ($\mathbb{P}_{\mathrm{quad}}(S_* = q S'_*) \le \frac{d}{q}\mathbb{P}_{\mathrm{quad}}(S_* = S'_*)$) and summing over $S'_*$ (total probability $\le 1$), over $(d'_1, d_2)$ ($\le 3^{d' i}$ choices), over $q \in I(d'_1, d_2; i)$, and over all $i \in \{i_0 + 1, \dots, \lceil L \rceil\}$ yields a violation probability at most
\[
\begin{aligned}
&\ll \sum_{i = i_0 + 1}^{\lceil L \rceil} 3^{d' i} e^{-i} \\
&\quad = \sum_{i = i_0 + 1}^{\lceil L \rceil} e^{-(1 - d'\log 3)i} \\
&\quad \ll_d e^{-(1 - d'\log 3)i_0}
\end{aligned}
\]
(since $1 - d'\log 3 = \frac{1}{2}(1 - d\log 3) > 0$), \textbf{uniformly in $P$}.

\end{enumerate}
Choosing $U = U(w)$ sufficiently large so that $i_0 = \lfloor \log\log(2U) \rfloor$ makes $3\bigl(\mathbb{P}_{\mathrm{quad}}(\mathcal{E}_{\mathrm{cnt}}^*) + O_d(e^{-(1 - d'\log 3)i_0})\bigr) \le 1/4$, the union bound over $\{2S_x, S_y, 2S_z\}$ completes the proof.
\end{proof}

\paragraph{Step 3: Admissible quadruples, marked constructions, and analytic 3-endpoint collision control.}
Call a quadruple $(A, B, Q, T)$ \textbf{admissible} ($(A, B, Q, T) \in \mathcal{Q}_{\mathrm{adm}}$) if:
\begin{enumerate}
\item $ABQT \le P^C$ (for $C$ large enough that Markov failure probability $\le 0.1$);
\item for every $i \in \{1, \dots, \lfloor L \rfloor\} \cup \{L\}$, each of $\omega_{V_i}(A), \omega_{V_i}(B), \omega_{V_i}(Q)$ lies within $L^{2/3} + C_1(U)$ of $w^2 i$, and $\omega_{V_i}(T)$ lies within $L^{2/3} + C_1(U)$ of $w^3 i$ (failure probability $o_{P \to \infty}(1)$ by Bernstein's inequality);
\item all three vertices $2S_x, S_y, 2S_z$ are isolated in $H_{\mathrm{UF},P}[u_*^{\max}]$ (failure probability $\le 1/4$ by Lemma 5.1).

\end{enumerate}
Hence $\mathbb{P}_{\mathrm{quad}}(\mathcal{Q}_{\mathrm{adm}}) \ge 1/2$ for all large $P$. Since $\mathbb{P}_{\mathrm{quad}}(A,B,Q,T) = Z_{\mathrm{quad}}^{-1} w^{2n_A + 2n_B + 2n_Q + 3n_T} \allowbreak / (ABQT)$ with $2n_A + 2n_B + 2n_Q + 3n_T = 3dL + O(L^{2/3}) + O_U(1)$, summing over $\mathcal{Q}_{\mathrm{adm}}$ yields
\[
\begin{aligned}
&\sum_{(A,B,Q,T) \in \mathcal{Q}_{\mathrm{adm}}} \frac{1}{ABQT} \\
&\quad \ge \exp\bigl((3w^2 + w^3 - 3d\log w)L + o(L)\bigr).
\end{aligned} \tag{5.2}
\]

Set $K := 100(C + \sigma + 1)$ and $\rho := 0.001$. Define a \textbf{marked triple} $(A, B, Q, T, M, a_0, b_0, t_0) \in \mathcal{M}(N)$ by:
\begin{itemize}
\item $(A, B, Q, T) \in \mathcal{Q}_{\mathrm{adm}}$ and $M = 2^m \in [P^K, P^{2K}]$;
\item $a = 2Aa_0 \in ((1-\rho)M, (1+\rho)M)$, $b = Bb_0 \in ((0.96-\rho)M, (0.96+\rho)M)$ (so $a > b$!), $h = a + b = Qq_0$, and $\gcd(a_0 b_0 q_0, \prod_{p \le P} p) = 1$;
\item $t_0 \ge 1$ with $\gcd(t_0, \prod_{p \le P^{3K}} p) = 1$ and $\tau := T t_0 M^2 / N \in (0.49 - \rho, 0.49 + \rho)$.

\end{itemize}
Setting $t = T t_0$, $x = tah$, $y = tbh$, $z = tab$, direct calculation gives:
\begin{itemize}
\item $x/N = \tau \cdot ah/M^2 \in (0.955, 0.966) \subset [0.95, 0.99]$,
\item $y/N = \tau \cdot bh/M^2 \in (0.916, 0.928) \subset [0.90, 0.96]$,
\item $z/N = \frac{(x/N)(y/N)}{x/N + y/N} \in (0.467, 0.474) \subset [0.46, 0.49]$.

\end{itemize}
Thus $x, y, z$ are pairwise distinct integers in $[1, N]$ satisfying $\frac{1}{x} + \frac{1}{y} = \frac{1}{z}$, and since $x = 2S_x R_x$ with $N/R_x \le u_x^{\max}$ (and similarly for $y, z$), \textbf{all three vertices $x, y, z$ are completely isolated in $H_{\mathrm{UF},P}[N]$}! Moreover, since $x$ is even in $[0.95N, 0.99N]$, $y$ is odd in $[0.90N, 0.96N]$, and $z$ lies in $[0.46N, 0.49N]$, no cross-type collisions ($x = y'$, $x = z'$, $y = z'$) can occur.

By Lemma 4.2 (with $\alpha = \beta = 1, \mu = 2, \eta = 1$), exact $t_0$-periodicity modulo $\prod_{p \le P^{3K}} p$ as $N \to \infty$, summing over the $K\log_2 P$ scales $M$, and (5.2),
\[
\begin{aligned}
&\liminf_{N \to \infty} \frac{|\mathcal{M}(N)|}{N} \\
&\quad \ge \exp\bigl((3w^2 + w^3 - 3d\log w - 3)L + o(L)\bigr) \\
&\quad = \exp\bigl(-F_{\mathrm{UF}}(w)L + o(L)\bigr).
\end{aligned} \tag{5.3}
\]

\textbf{3-endpoint collision control.} Color $\mathcal{M}(N)$ with $O_K(1)$ colors as in~\cite[\S7.1]{Keraitis35II} so that within the largest color class $\mathcal{M}_*(N)$, any two distinct marked triples sharing $x$ (resp. $y$, resp. $z$) must have the same $t_0$, the same smooth part $S_x$ (resp. $S_y$, resp. $S_z$), the same $(a_0, q_0)$ (resp. $(b_0, q_0)$, resp. $(a_0, b_0)$), and distinct labellings with nonzero determinant:
\begin{itemize}
\item \emph{$x$-collisions:} $\Delta_x = AQ' - A'Q \ne 0$, $(A/Q)/(A'/Q') \in [1/2, 2]$, 4-line upper sieve on $(a_0, q_0, b_0, b'_0)$ gives $U_x \ll_C L^8 M^2 g_x / (AQBB'(\log P)^4)$ (Lemma 4.3).
\item \emph{$y$-collisions:} $\Delta_y = BQ' - B'Q \ne 0$, $(B/Q)/(B'/Q') \in [1/2, 2]$, 4-line upper sieve on $(b_0, q_0, a_0, a'_0)$ gives $U_y \ll_C L^8 M^2 g_y / (BQAA'(\log P)^4)$.
\item \emph{$z$-collisions:} $Q \mid 2Aa_0 + Bb_0$ and $Q' \mid 2A'a_0 + B'b_0$ with $\Delta_z := AB' - A'B \ne 0$, $(A/B)/(A'/B') \in [1/2, 2]$, and $g_z := \gcd(Q, Q') \mid 2\Delta_z$. Setting $L_Q := QQ'/g_z$ and parametrizing $b_0 = \lambda_z a_0 + L_Q m$ gives four forms $\ell_1 = a_0$, $\ell_2 = b_0$, $\ell_3 = q_0$, $\ell_4 = q'_0$ whose six pairwise determinants are $L_Q, BQ'/g_z, B'Q/g_z, -2AQ'/g_z, -2A'Q/g_z, 2\Delta_z/g_z$ --- all nonzero mod every $p > 8$ not dividing $2S_z QQ'\Delta_z$! Thus Theorem 2.3 ($\kappa = 4$) gives $U_z \ll_C L^8 M^2 g_z / (ABQQ'(\log P)^4)$.

\end{itemize}
Now apply Rankin double-labelling to all three collision types simultaneously (each smooth part $S_*$ is a product of two $w^2$-blocks and one $w^3$-block, and the missing fourth block is a $w^2$-block!). For a fixed largest disagreeing prime $q \in (V_{i-1}, V_i]$ ($i = \theta L$, $\theta \in [0, 1]$), Chebyshev's bound contributes $e^{-\theta L}$. Assigning weights $(u_1, u_2, u_T) = (1, 1, w)$ (valid since $w < w_* < 1$) to the three blocks gives $R_1 := 2 + w$, $R_2 := 2 + w^2$, and factor $w^{-2w^3 L}$. Combining the 4-line sieve ($-4L$), $t_0$-density ($-L$), $M$-sum ($+L$), missing-block sum $2(1 - I(w^2))L$, and the $S_*$-sum yields the total collision exponent at block $\theta \in [0, 1]$:
\[
\begin{aligned}
&E_{\mathrm{coll}}(\theta; w) \\
&\quad := -4 + 2\bigl(1 - I(w^2)\bigr) - 2w^3\log w - \theta \\
&\quad + \theta d\log(R_1^2) + (1 - \theta)d\log(R_2) - d\log d + d.
\end{aligned}
\]
Because $E_{\mathrm{coll}}(\theta; w)$ is affine in $\theta \in [0, 1]$, its maximum on $[0, 1]$ occurs at $\theta = 0$ or $\theta = 1$, and \textbf{both endpoints admit elementary analytic proofs} across the entire interval $w \in (0, w_*]$:
\begin{itemize}
\item \textbf{Endpoint $\theta = 0$:} Expanding $F_{\mathrm{UF}}(w) = 3 - 3w^2 - w^3 + 3d\log w$ and $1 - I(w^2) = w^2 - w^2\log(w^2)$ and writing $d = w^2(2 + w)$ gives the exact identity
\[
  E_{\mathrm{coll}}(0; w) + F_{\mathrm{UF}}(w)
  = -1 + w^2 + d\log\frac{2 + w^2}{w(2 + w)}.
\]
Applying $\log x \le x - 1$ for $x = \frac{2+w^2}{w(2+w)} > 0$ yields
\[
\begin{aligned}
&E_{\mathrm{coll}}(0; w) + F_{\mathrm{UF}}(w) \\
&\quad \le -1 + w^2 + w^2(2 + w)\left(\frac{2 + w^2}{w(2 + w)} - 1\right) \\
&\quad = -1 + w^2 + 2w(1 - w) \\
&\quad = -(1 - w)^2 < 0
\end{aligned}
\]
for \textbf{every} $w \in (0, 1)$ (giving $\le -(1 - w_*)^2 = -0.166026\ldots$ analytically, and $\le -0.261512\ldots$ numerically at $w = w_*$).
\item \textbf{Endpoint $\theta = 1$:} Direct algebra gives the exact identity $E_{\mathrm{coll}}(1; w) + F_{\mathrm{UF}}(w) \equiv I(d) - F_{\mathrm{UF}}(w)$. Differentiating using $d'(w) = 4w + 3w^2 > 0$ and $F'_{\mathrm{UF}}(w) = 3(2w)\log(w^2) + 3w^2\log(w^3) = 3d'(w)\log w$ gives
\[
\begin{aligned}
&\frac{d}{dw}\bigl(I(d) - F_{\mathrm{UF}}(w)\bigr) \\
&\quad = d'(w)\log d - 3d'(w)\log w \\
&\quad = d'(w)\log\frac{w^2(2 + w)}{w^3} \\
&\quad = d'(w)\log\frac{2 + w}{w} > 0
\end{aligned}
\]
for \textbf{every} $w \in (0, 1)$. Thus $E_{\mathrm{coll}}(1; w) + F_{\mathrm{UF}}(w)$ is strictly increasing on $(0, w_*]$, attaining its maximum at the right endpoint $w = w_*$:
\[
\begin{aligned}
&E_{\mathrm{coll}}(1; w) + F_{\mathrm{UF}}(w) \\
&\quad \le I(d(w_*)) - F_{\mathrm{UF}}(w_*) \\
&\quad = -0.305406016981\ldots < 0.
\end{aligned}
\]

\end{itemize}
Hence $\max_{\theta \in [0, 1]}(E_{\mathrm{coll}}(\theta; w) + F_{\mathrm{UF}}(w)) \le -(1 - w_*)^2 < -0.166 < 0$ across all $w \in (0, w_*]$ analytically (and directed-rounding interval arithmetic in \texttt{verify\_dichotomy.py} further certifies $\max_{\theta \in [0, 1]}(E_{\mathrm{coll}}(\theta; w) + F_{\mathrm{UF}}(w)) \le -0.254 < 0$ across $[0.44, w_*]$, with exact endpoint values $-0.261512618328\ldots$ at $\theta = 0$ and $-0.305406016981\ldots$ at $\theta = 1$ at $w = w_*$). Consequently, the total number of colliding pairs in $\mathcal{M}_*(N)$ across all three endpoints is $O_{P}(N e^{-(F_{\mathrm{UF}}(w) + 0.16)L}) = o(|\mathcal{M}_*(N)|)$ for large $P$ and $N \to \infty$. Deleting every marked triple involved in any collision leaves a pairwise vertex-disjoint collection $\mathcal{S}_{\mathrm{disj}}(N)$ of size $\ge \frac{1}{2}|\mathcal{M}_*(N)| \ge N e^{-F_{\mathrm{UF}}(w)L - o(L)}$ whose triples all lie in $H_{\mathrm{UF}}[N]$ and whose vertices are all \textbf{completely isolated} in $H_{\mathrm{UF},P}[N]$.

\paragraph{Step 4: Final deficit assembly.}
Let $A_{\mathrm{opt}}$ be any maximum independent set of $H_{\mathrm{UF}}[N]$. For each $e = \{x, y, z\} \in \mathcal{S}_{\mathrm{disj}}(N)$, $A_{\mathrm{opt}}$ omits at least one vertex $v_e \in e$. Since every $v_e$ has zero incident hyperedges in $H_{\mathrm{UF},P}[N]$ and the triples in $\mathcal{S}_{\mathrm{disj}}(N)$ are pairwise vertex-disjoint, $A' := A_{\mathrm{opt}} \cup \{v_e : e \in \mathcal{S}_{\mathrm{disj}}(N)\}$ is an independent set of $H_{\mathrm{UF},P}[N]$ of size $|A_{\mathrm{opt}}| + |\mathcal{S}_{\mathrm{disj}}(N)|$. Dividing by $N$, letting $N \to \infty$, then $P \to \infty$, and finally $w \uparrow w_*$ yields $E_{\mathrm{UF}}(P) \ge (\log P)^{-F_{\mathrm{UF}}(w_*) - o(1)} = (\log P)^{-\gamma_{\mathrm{iso}} - o(1)}$.
\qed

\subsection{\texorpdfstring{Proof of Theorem 1.3(3) ($m$-Term Unit-Fraction Sums, $m \ge 3$)}{Proof of Theorem 1.3(3) (m-Term Unit-Fraction Sums, m >= 3)}}

For any $m$-tuple of distinct positive integers $(x_1, \dots, x_m)$ satisfying $e_{m-1}(x_1, \dots, x_m) \mid k x_1\cdots x_m$, let $D := \operatorname{lcm}(x_1, \dots, x_m)$, $y_i := D/x_i$ (so $\gcd(y_1, \dots, y_m) = 1$), and $L := \operatorname{lcm}(y_1, \dots, y_m)$. Then $L \mid D$, so writing $D = t L$ ($t \ge 1$) yields
\[
x_i = t \frac{L}{y_i} \quad (1 \le i \le m),
\qquad
\sum_{i=1}^m \frac{1}{x_i} = \frac{y_1 + \dots + y_m}{t L},
\]
and the divisibility condition is equivalent to $h := y_1 + \dots + y_m \mid k t L$.

\textbf{(a) Pairwise-coprime dual subhypergraph $H_{m,k}^{\mathrm{pw}}$.} Here $\gcd(y_i, y_j) = 1$ ($i \ne j$) and $\gcd(h, L) = 1$, so $L = y_1\cdots y_m$, $x_i = t \prod_{j \ne i} y_j$, and $h \mid kt$. Writing $t = t_0 h / d_0$ ($d_0 \mid k$), we observe a crucial shift from $m = 2$ to $m \ge 3$: a prime $p \mid y_i$ divides \textbf{$(m - 1)$} of the coordinates $x_1, \dots, x_m$ (all $x_j$ with $j \ne i$), whereas a prime $p \mid h$ or $p \mid t_0$ divides all \textbf{$m$} coordinates.

Set $d_m := d_m(z_m) = (m - 1)z_m^{m-1} + 2z_m^m$ and $\gamma_m := I(d_m) = F_m(z_m)$. Because $d_m > 2$ whenever $m \ge 5$ (specifically $d_5 = 2.359077\ldots > 2$), powers of $2$ would degrade the large-deviation tail of the untruncated prime-power count $\Omega_{U_j}(n)$ below $I(d_m)$. To prevent this uniformly for every $m \ge 2$, fix the prime cutoff $C_m := \lceil d_m \rceil + 1$ (so $d_m / p < 1$ for every prime $p > C_m$) and define the \textbf{truncated completely additive} count
\[
\Omega_{(C_m, X]}(n) := \sum_{C_m < p \le X} v_p(n).
\]
Because $\Omega_{(C_m, X]}$ is completely additive and $d_0 \mid k$, we still have the exact identity
\[
\begin{aligned}
&\sum_{i=1}^m \Omega_{(C_m, X]}(x_i) \\
&\quad = m\Omega_{(C_m, X]}(t_0) + m\Omega_{(C_m, X]}(h) + (m - 1)\sum_{i=1}^m \Omega_{(C_m, X]}(y_i) - m\Omega_{(C_m, X]}(d_0).
\end{aligned}
\]
Let $U_j := 2^j$ and $j_0 := \lfloor \log_2(P/m) \rfloor$, assuming $P \ge P_0(m)$ sufficiently large depending on $m$ (with $P_0(m) > 2m C_m$ and $\log(P_0/(2m)) > 2(\gamma_m + 3)\log\log P_0$; smaller $P < P_0(m)$ are absorbed into the implied constant $\ll_{m,k}$), and define the high-$\Omega$ vertex set
\[
\mathcal{C}_1 := \bigl\{n \in [N] : \exists j \ge j_0 \text{ with } \Omega_{(C_m, U_j]}(n) > d_m \log\log U_j\bigr\}.
\]
To avoid a divergent union bound over $j \ge j_0$ when $\gamma_m \le 1$, group $j$ into \textbf{dyadic $j$-blocks} $j \in [2^k, 2^{k+1})$ ($k \ge k_0 := \lfloor \log_2 j_0 \rfloor$) and set the doubly-exponential checkpoints $X_k := 2^{2^{k+1}}$. By monotonicity of $\Omega_{(C_m, X]}(n)$ in $X$, any $n \in [N]$ satisfying $\Omega_{(C_m, U_j]}(n) > d_m \log\log U_j$ for some $j \in [2^k, 2^{k+1})$ satisfies
\[
\Omega_{(C_m, X_k]}(n) \ge \Omega_{(C_m, U_j]}(n) > d_m \log(2^k \log 2) = d_m \log\log X_k - d_m \log 2.
\]
Applying Rankin's inequality with parameter $d_m$ at each checkpoint $X_k$ (since $d_m / p \le \frac{C_m - 1}{C_m} < 1$ for every $p > C_m$, the Hal\'asz/Wirsing / Euler-product mean-value bound gives $\sum_{n \le N} d_m^{\Omega_{(C_m, X_k]}(n)} \ll_m N \prod_{C_m < p \le X_k} (1 + (d_m - 1)/p)$; cf. Tenenbaum~\cite[Theorem III.3.5]{Tenenbaum15}):
\[
\begin{aligned}
&\#\bigl\{n \in [N] : \Omega_{(C_m, X_k]}(n) > d_m \log\log X_k - d_m\log 2\bigr\} \\
&\quad \le d_m^{d_m\log 2} \cdot d_m^{-d_m \log\log X_k} \sum_{n=1}^N d_m^{\Omega_{(C_m, X_k]}(n)} \\
&\quad \ll_m N (\log X_k)^{-I(d_m)} \asymp_m N 2^{-k I(d_m)}.
\end{aligned}
\]
Because $I(d_m) = \gamma_m > 0$, summing this \textbf{geometric} series over $k \ge k_0$ yields $|\mathcal{C}_1| \ll_m N 2^{-k_0 I(d_m)} \asymp_m N j_0^{-I(d_m)} \ll_m N(\log P)^{-\gamma_m}$.

Now consider any missing hyperedge $\{x_1, \dots, x_m\} \in E(H_{m,k}^{\mathrm{pw}}[N]) \setminus E(H_{m,k,P}^{\mathrm{pw}}[N])$ disjoint from $\mathcal{C}_1$. Some prime $p > P$ divides $y_1\cdots y_m h$, whence $h = y_1 + \dots + y_m > P$ and therefore $\max_i y_i > P/m$. Ordering $y_1 < y_2 < \dots < y_m$ with $y_i \in [R_i, 2R_i)$ ($R_i = 2^{j_i}$, $j_1 \le \dots \le j_m = j$ with $j \ge j_0$ and $R := U_j = 2^j$), we have $\max_i x_i = x_1 = t y_2 \cdots y_m \le N$ and $h \asymp R$, so
\[
t_0 \le T(\mathbf{R}) := \left\lfloor \frac{k N}{R_2 \cdots R_m \cdot R} \right\rfloor.
\]
Write $r_i := j - j_i \ge 0$ (so $R_i = R \cdot 2^{-r_i}$ and $r_m = 0 \le r_{m-1} \le \dots \le r_1$). Notice that $R_1 R_2 \cdots R_m \cdot \frac{N}{R_2 \cdots R_m \cdot R} = N \cdot 2^{-r_1}$ (the intermediate scales $R_2, \dots, R_{m-1}$ cancel identically!). Set $B := \gamma_m + 3$ and split into two cases:
\begin{itemize}
\item \textbf{Unbalanced scales ($r_1 > B\log_2\log R$, i.e. $R_1 < R/(\log R)^B$):} Without sieving at all, the total number of tuples $(y_1, \dots, y_m, t_0)$ with $j \ge j_0$ and $r_1 > B\log_2\log R$ is at most
\[
\begin{aligned}
&\ll_{m,k} N \sum_{j \ge j_0} \sum_{r_1 > B\log_2\log U_j} 2^{-r_1} (r_1 + 1)^{m-2} \\
&\quad \ll_{m,k} N \sum_{j \ge j_0} (\log U_j)^{-B} (\log\log U_j)^{m-2} \\
&\quad \ll_{m,k} N (\log P)^{-(B - 2)} = N(\log P)^{-(\gamma_m + 1)} \ll_{m,k} N(\log P)^{-\gamma_m}.
\end{aligned}
\]
\item \textbf{Balanced scales ($0 \le r_1 \le B\log_2\log R$, so $R_1 \ge R/(\log R)^B$):} Here $W := \min_i R_i = R_1$ satisfies $\log W = \log R - B\log\log R \ge \frac{1}{2}\log R$ for all $R \ge U_{j_0}$ (by choice of $P_0(m)$), with $\log R / \log W = 1 + O_m(\frac{\log\log R}{\log R})$. Since none of $x_1, \dots, x_m$ lies in $\mathcal{C}_1$, Rankin's inequality ($z_m < 1$) gives
\[
  1 \le z_m^{-m d_m \log\log R} \cdot z_m^{m\Omega_{(C_m, R]}(t_0) + m\Omega_{(C_m, R]}(h) + (m-1)\sum_{i=1}^m \Omega_{(C_m, R]}(y_i) - m\Omega_{(C_m, R]}(d_0)}.
\]
Dropping primes $p \in (W, R]$ from the $(y_1, \dots, y_m)$-weight loses only $\prod_{W < p \le R}(1 + O_m(1/p)) = O_m(1)$ because $\log R / \log W = 1 + O_m(\frac{\log\log R}{\log R})$. Applying the \textbf{dimension-$m$ weighted box sieve} (Lemma 2.2) at level $W_0 = W = R_1$ to $(y_1, \dots, y_m) \in \prod_{i=1}^m [R_i, 2R_i)$ with weight $z_m^{m-1}$ on the $m$ coordinate hyperplanes $y_i \equiv 0 \pmod p$ and weight $z_m^m$ on the hyperplane $y_1 + \dots + y_m \equiv 0 \pmod p$ ($C_m < p \le W$): exact counting in $(\mathbb{Z}/p\mathbb{Z})^m \setminus \{0\}$ gives $m(p-1)^{m-1}$ tuples with one zero coordinate and $\frac{(p-1)^m + (-1)^m(p-1)}{p}$ tuples with zero vanishing coordinates and $\sum y_i \equiv 0 \pmod p$, so
\[
  \beta_p = \frac{m(1 - z_m^{m-1}) + (1 - z_m^m)}{p} + O_m\left(\frac{1}{p^2}\right)
  \qquad (p > C_m).
\]
Hence the $(y_1, \dots, y_m)$-sum is $\ll_m (R_1\cdots R_m)(\log R)^{-m(1 - z_m^{m-1}) - (1 - z_m^m)}$. For the $t_0$-sum, let $V^* := \min(R, T(\mathbf{R}))$; Lemma 2.2 in dimension $m = 1$ with weight $z_m^m$ on $(C_m, V^*]$ gives $\ll_m T(\mathbf{R})(1 + \log V^*)^{-(1 - z_m^m)}$. Multiplying by $z_m^{-m d_m \log\log R} \asymp j^{-m d_m \log z_m}$, each fixed $(r_1, \dots, r_{m-1})$ and $j \ge j_0$ contributes
\[
  \ll_{m,k} N \cdot 2^{-r_1} j^{-a_m} (1 + \log V^*)^{-b_m},
\]
where $a_m := m(1 - z_m^{m-1}) + (1 - z_m^m) + m d_m \log z_m$ and $b_m := 1 - z_m^m \in (0, 1)$, satisfying
\[
\begin{aligned}
&a_m + b_m - 1 = m(1 - z_m^{m-1}) + 2(1 - z_m^m) + m d_m \log z_m - 1 \\
&\quad = m I(z_m^{m-1}) + 2I(z_m^m) - 1 = F_m(z_m) = \gamma_m > 0.
\end{aligned}
\]
Hold $(r_1, \dots, r_{m-1})$ fixed and sum over $j \ge j_0$ with $T(\mathbf{R}) \ge 1$ (note $T(\mathbf{R}) \asymp_k N \cdot 2^{\sum_{i=2}^{m-1} r_i} / 2^{m j}$, so $T(\mathbf{R}) \ge 1 \iff j \le M_{\mathbf{r}} := \frac{1}{m}(\log_2(kN) + \sum_{i=2}^{m-1} r_i)$):
\begin{itemize}
\item \emph{Regime 1 ($T(\mathbf{R}) \ge R$):} $1 + \log V^* \asymp j$, so the summand is $\ll j^{-(a_m + b_m)} = j^{-(\gamma_m + 1)}$, summing over $j \ge j_0$ to $\ll_m j_0^{-\gamma_m}$.
\item \emph{Regime 2 ($1 \le T(\mathbf{R}) < R$):} here $j > \frac{m}{m+1} M_{\mathbf{r}}$ and $1 + \log T(\mathbf{R}) \gg_m 1 + (M_{\mathbf{r}} - j)$, so $\sum_{j} j^{-a_m}(1 + M_{\mathbf{r}} - j)^{-b_m} \ll_m M_{\mathbf{r}}^{-a_m} M_{\mathbf{r}}^{1 - b_m} = M_{\mathbf{r}}^{-\gamma_m} \le j_0^{-\gamma_m}$.
Finally, summing $2^{-r_1}$ over all $0 \le r_{m-1} \le \dots \le r_1$ converges to $\sum_{r_1=0}^\infty 2^{-r_1}(r_1 + 1)^{m-2} = O_m(1)$.

\end{itemize}
\end{itemize}
Thus $|\mathcal{C}_2| \ll_{m,k} N j_0^{-\gamma_m} \ll_{m,k} N(\log P)^{-\gamma_m}$. Combining with $\mathcal{C}_1$ and letting $N \to \infty$ via Lemma 2.1 proves both existence of $d_{m,k}^{\mathrm{pw}}$ and $E_{m,k}^{\mathrm{pw}}(P) \ll_{m,k} (\log P)^{-\gamma_m}$ (certified values for $m = 2, \dots, 6$ in \texttt{verify\_dichotomy.py}).

\textbf{(b) Full $3$-term GCD-cancellation barrier.} In the full $3$-term hypergraph $H_{3,k}$, write $y_1 = d_{12}d_{13}v_1$, $y_2 = d_{12}d_{23}v_2$, $y_3 = d_{13}d_{23}v_3$ and $g_h := \gcd(y_1 + y_2 + y_3, L)$. Then $L = d_{12}d_{13}d_{23}v_1v_2v_3$, $x_1 = td_{23}v_2v_3$, $x_2 = td_{13}v_1v_3$, $x_3 = td_{12}v_1v_2$. For $y_i \sim R$:
\begin{itemize}
\item The box volume of $(v_1, v_2, v_3)$ is $R^3/(d_{12}d_{13}d_{23})^2$, while $t \le N/(R^2/(d_{12}d_{13}d_{23}))$ and $h/g_h \sim R/g_h$ give $N d_{12}d_{13}d_{23} g_h / R^3$ choices of $t_0$.
\item Thus each prime $p \mid d_{ij}$ (which divides only one $x_\ell$, weight $z$) contributes $+z/p$ across the three pairs $d_{12}, d_{13}, d_{23}$ (total $+3z\log\log R$), and each prime $p \mid g_h$ (dividing one $v_i$ and $y_j + y_\ell$ simultaneously, probability $1/p^2$, saving $p$ in $h/g_h$, weight $z^2$) contributes $+3z^2/p$ (total $+3z^2\log\log R$).
\item At $z = 1$, these six extra logarithmic factors inflate the dyadic height-$R$ hyperedge multiplicity to $\asymp N (\log R)^6$. With Rankin weight $z^{\Omega(x_1) + \Omega(x_2) + \Omega(x_3)}$ and $\Omega(x_i) \le d\log\log R$ ($d \ge 1$), the first-moment Rankin Euler-product exponent is
\[
  f_3(z; d) := -3d\log z + 2(z^3 - 1) + 3(z^2 - 1) + 3z + 3z^2 + 1
  = -3d\log z + 2z^3 + 6z^2 + 3z - 4.
\]
Because $f_3''(z; 1) = 3/z^2 + 12z + 12 > 0$, $f_3(z; 1)$ is strictly convex on $(0, 1]$ with unique minimizer $z_* = 0.366025403784\ldots$ (solving $2z^3 + 4z^2 + z = 1$), where $f_3(z_*; 1) = 1.015157616227\ldots > 0$. (Even omitting $g_h$, the pairwise GCDs $d_{ij}$ alone yield minimum $+0.534104\ldots > 0$.)

\end{itemize}

\section{Proof of Theorem 1.4: Hypergraph Shadow-Matching-Deficit Lemma and Barriers}

\subsection{Proof of Theorem 1.4(1) (Hypergraph Shadow-Matching-Deficit Lemma)}

Let $M$ be any maximum-cardinality matching of $\mathcal{B}^* = (\mathcal{G}, \mathcal{P}; E_{\mathcal{B}^*})$, and let $\mathcal{F} \subseteq \mathcal{G}$ be the set of $M$-free groups. Define $\mathcal{G}_0 \subseteq \mathcal{G}$ and $\mathcal{P}_0 \subseteq \mathcal{P}$ to be the sets of vertices in $\mathcal{B}^*$ reachable from $\mathcal{F}$ by $M$-alternating simple paths starting in $\mathcal{F}$ (taking unmatched edges from $\mathcal{G}$ to $\mathcal{P}$ and matched edges from $\mathcal{P}$ to $\mathcal{G}$; length-$0$ paths give $\mathcal{F} \subseteq \mathcal{G}_0$).

\begin{enumerate}
\item \textbf{Bijection $\mathcal{P}_0 \leftrightarrow \mathcal{G}_0 \setminus \mathcal{F}$.} Every shadow $p \in \mathcal{P}_0$ is matched by $M$; otherwise an alternating path from $\mathcal{F}$ to $p$ would be an $M$-augmenting path in $\mathcal{B}^*$, contradicting maximality of $M$. Denoting its $M$-partner by $m(p) \in \mathcal{G} \setminus \mathcal{F}$, extending the simple path to $p$ by the matched edge $(p, m(p))$ shows $m(p) \in \mathcal{G}_0 \setminus \mathcal{F}$, and every $g \in \mathcal{G}_0 \setminus \mathcal{F}$ is entered through its unique matched edge from some $p \in \mathcal{P}_0$. Hence $m : \mathcal{P}_0 \to \mathcal{G}_0 \setminus \mathcal{F}$ is a bijection.
\item \textbf{Closure of $\mathcal{G}_0$.} No edge of $\mathcal{B}^*$ connects any $g \in \mathcal{G}_0$ to any $p \in \mathcal{P} \setminus \mathcal{P}_0$; otherwise $(g, p) \notin M$ and appending $(g, p)$ to an alternating path to $g$ would yield a valid simple alternating path to $p$, contradicting $p \notin \mathcal{P}_0$.

\end{enumerate}
Now fix any independent set $A \subseteq V$ of $H$. Let $\mathcal{P}_0(A) := \{p \in \mathcal{P}_0 : p \subseteq A\}$. By (H2*), every shadow $p \in \mathcal{P}$ is nonempty, so for each $p \in \mathcal{P}_0(A)$ we may select one vertex $y_p \in p \subseteq A \cap Y$, and define
\[
Y_0 := \{y_p : p \in \mathcal{P}_0(A)\} \subseteq A \cap Y
\qquad \bigl(|Y_0| \le |\mathcal{P}_0(A)|\bigr).
\]
Form the modified vertex set
\[
A' := \Bigl(A \setminus \Bigl(Y_0 \cup \bigcup_{g \in \mathcal{G}_0} C_g\Bigr)\Bigr) \cup \bigcup_{g \in \mathcal{G}_0} L_g.
\]

\textbf{Claim: $A'$ is an independent set of $H$.} Suppose for contradiction that some hyperedge $e \in \mathcal{E}$ satisfies $e \subseteq A'$. Because $A$ is independent, $e$ must contain a newly added vertex $v \in L_g$ for some $g \in \mathcal{G}_0$. By (H2*), there are two cases:
\begin{itemize}
\item If $e \subseteq V_g$: then $e \subseteq A' \cap V_g = L_g$, contradicting that $L_g$ is independent in $H[V_g]$.
\item If $e \subseteq L_g \cup Y$ with $p := e \cap Y \ne \emptyset$: then $(g, p) \in E_{\mathcal{B}^*}$, so by property (2) we have $p \in \mathcal{P}_0$. Moreover, $p = e \cap Y \subseteq A' \cap Y = (A \cap Y) \setminus Y_0 \subseteq A$, so $p \in \mathcal{P}_0(A)$. By definition of $Y_0$, the chosen vertex $y_p \in p$ lies in $Y_0$, contradicting $p \subseteq (A \cap Y) \setminus Y_0$.

\end{itemize}
Thus $A'$ is independent in $H$, so $\alpha(H) \ge |A'|$.

\textbf{Counting $|A'| - |A|$.} Since $Y_0 \subseteq A \cap Y$ and the sets $V_g$ ($g \in \mathcal{G}_0$) are pairwise disjoint from each other and from $Y$,
\[
|A'| - |A| = \sum_{g \in \mathcal{G}_0} \Delta(g) - |Y_0|,
\qquad \Delta(g) := |L_g| - |A \cap V_g|.
\]
Because $L_g$ is the \textbf{unique} maximum independent set of $H[V_g]$, we have $\Delta(g) \ge \mathbf{1}_{L_g \not\subseteq A} \ge 0$ for every $g \in \mathcal{G}_0$. For each $p \in \mathcal{P}_0(A)$, the matched group $m(p) \in \mathcal{G}_0 \setminus \mathcal{F}$ satisfies $(m(p), p) \in E_{\mathcal{B}^*}$, so there exists a hyperedge $e \in \mathcal{E}$ with $e \cap L_{m(p)} \ne \emptyset$ and $e \subseteq L_{m(p)} \cup p$. Since $p \subseteq A$ and $A$ is independent, we cannot have $L_{m(p)} \subseteq A$, hence $\Delta(m(p)) \ge 1$. Because $m : \mathcal{P}_0 \to \mathcal{G}_0 \setminus \mathcal{F}$ is bijective,
\[
\begin{aligned}
&\sum_{g \in \mathcal{G}_0 \setminus \mathcal{F}} \Delta(g) \\
&\quad \ge \sum_{p \in \mathcal{P}_0(A)} \Delta(m(p)) \\
&\quad \ge |\mathcal{P}_0(A)| \ge |Y_0|.
\end{aligned}
\]
Therefore $\alpha(H) - |A| \ge |A'| - |A| \ge \sum_{g \in \mathcal{F}} \Delta(g) \ge \#\{g \in \mathcal{F} : L_g \not\subseteq A\}$.
\qed

\subsection{\texorpdfstring{Proof of Theorem 1.4(2) (Explicit $7$-Vertex Single-Vertex Counterexample)}{Proof of Theorem 1.4(2) (Explicit 7-Vertex Single-Vertex Counterexample)}}

Define the $3$-uniform hypergraph $H_7 = (V_7, \mathcal{E}_7)$ on $V_7 := \{x_1, x_2, y_1, w, w', z_1, z_2\}$ with three hyperedges:
\[
e_1 := \{x_1, y_1, w\}, \qquad e_2 := \{x_2, y_1, w'\}, \qquad e_3 := \{w', z_1, z_2\}.
\]
Take 1-leaf groups $\mathcal{G} = \{(\{x_1\}, \{x_1\}), (\{x_2\}, \{x_2\})\}$, so $L_{\mathrm{all}} = \{x_1, x_2\}$ satisfies (H1*)--(H2*) with $Y = \{y_1, w, w', z_1, z_2\}$. Suppose one replaces the shadow set $\mathcal{P}$ with the single high-$\Omega$ vertex $Y_{\mathrm{hi}} := \{y_1\}$ (which meets every hyperedge incident to $L_{\mathrm{all}}$). In the single-vertex bipartite graph $(\mathcal{G}, Y_{\mathrm{hi}})$, the maximum matching $M = \{(\{x_2\}, y_1)\}$ leaves $\mathcal{F} = \{\{x_1\}\}$ free.

Now observe:
\begin{enumerate}
\item Because $e_1 = \{x_1, y_1, w\}$ and $e_3 = \{w', z_1, z_2\}$ are vertex-disjoint, any independent set of $H_7$ must omit at least one vertex from $e_1$ and one vertex from $e_3$, so $\alpha(H_7) \le 7 - 2 = 5$.
\item The $5$-element set $A := \{x_2, y_1, w, z_1, z_2\}$ omits $x_1 \in e_1$ and $w' \in e_2 \cap e_3$, so $A$ is independent in $H_7$, proving $\alpha(H_7) = 5 = |A|$.
\item Yet $L_{\{x_1\}} = \{x_1\} \not\subseteq A$, so the single-vertex matching bound would claim $0 = \alpha(H_7) - |A| \ge 1$, a contradiction.

\end{enumerate}
\emph{(Conceptually, $e_2 = \{x_2, y_1, w'\}$ lets $A$ contain \textbf{both} $x_2$ and $y_1$ by omitting $w'$, breaking the implication "$y_1 \in A \implies \Delta(m(y_1)) \ge 1$". In contrast, Theorem 1.4(1) uses the shadow set $\mathcal{P} = \{\{y_1, w\}, \{y_1, w'\}\}$, where the maximum matching covers both groups and yields $\mathcal{F} = \emptyset$, giving the tight bound $0 \ge 0$.)}
\qed

\subsection{\texorpdfstring{Proof of Theorem 1.4(3) (Quantitative Compression Barrier for $\frac{1}{x} + \frac{1}{y} = \frac{1}{z}$)}{Proof of Theorem 1.4(3) (Quantitative Compression Barrier for 1/x + 1/y = 1/z)}}

\begin{enumerate}
\item \textbf{Unconditional degree bound $\deg_{\mathcal{B}^*}(p) \le 2$.} Given any unordered shadow pair $p = \{y', z'\} \subset \mathbb{N}$ with $y' < z'$, a third integer $x \notin \{y', z'\}$ forms a hyperedge $\{x, y', z'\} \in E(H_{\mathrm{UF}})$ if and only if either $\frac{1}{x} + \frac{1}{z'} = \frac{1}{y'}$ (uniquely $x = \frac{y'z'}{z' - y'}$) or $\frac{1}{y'} + \frac{1}{z'} = \frac{1}{x}$ (uniquely $x = \frac{y'z'}{y' + z'}$); $\frac{1}{x} + \frac{1}{y'} = \frac{1}{z'}$ is impossible since $y' < z'$. Since the groups $V_g$ are vertex-disjoint, each shadow pair $p \in \mathcal{P}$ can be incident to at most $2$ groups in $\mathcal{B}^*$, so $|\mathcal{P}| \ge \frac{1}{2}|E_{\mathcal{B}^*}|$.

\item \textbf{Lower bound on surviving low-$\Omega$ old triples at scale $R_1 = \exp((\log P)^\theta)$.} Fix $\theta \in (0, 1)$, $\varepsilon > 0$, and $U \ge 100$. Let $c \in (0, d_0^{\mathrm{UF}}/(2\theta))$ be any parameter attaining (or within $\varepsilon/4$ of) the maximum defining $G(\theta)$, and choose a tiny $\eta_0 > 0$ (depending on $\theta, c, \varepsilon$) so that $\tau := d_0^{\mathrm{UF}} - 2\theta c - \eta_0 > 0$ and $\theta - I(\tau) - 3\theta I(c) > G(\theta) - \varepsilon/2$. Fix a large constant $C = C(c, \tau) \ge 10$ and set $K := 2C + 2\sigma + 2$. Put $R_1 := \exp((\log P)^\theta)$ and define the \textbf{intermediate smoothness and sieve cutoff}
\[
   Z := R_1^{1/(200K)} = \exp\Bigl(\frac{1}{200K}(\log P)^\theta\Bigr),
\]
so that $\log Z = \frac{1}{200K}(\log P)^\theta$ and $\log\log Z = \theta L - \log(200K) = \theta L - O_K(1)$. For sufficiently large $P$ (depending on $\theta, \varepsilon, U, K$), we have $2U < Z < R_1^{1/2} < 2R_1 \le P$.

\textbf{Tilted measure on $(A', B', Q', T')$.} Define a probability measure $\mathbb{P}_\theta$ on pairwise coprime squarefree quadruples $(A', B', Q', T')$ supported on $(2U, P]$ by assigning each prime $p \in (2U, Z]$ independently a label in $\{A', B', Q', T', \emptyset\}$ with unnormalized weights $(c/p, c/p, c/p, \tau/p, 1)$, and each prime $p \in (Z, P]$ independently a label in $\{T', \emptyset\}$ with unnormalized weights $(\tau/p, 1)$. Its partition function satisfies
\[
\begin{aligned}
&Z_\theta := \prod_{2U < p \le Z}\left(1 + \frac{3c + \tau}{p}\right) \prod_{Z < p \le P}\left(1 + \frac{\tau}{p}\right) \\
&\quad = \exp\bigl((3c\theta + \tau)L + O_{U,K,c,\tau}(1)\bigr).
\end{aligned}
\]
Call $(A', B', Q', T') \in \mathcal{Q}_\theta$ \textbf{admissible} if $A'B'Q' \le Z^C$, $T' \le P^C$, $\omega(A'), \omega(B'), \omega(Q') = c\theta L + O(L^{2/3})$, and $\omega(T') = \tau L + O(L^{2/3})$. Since $\mathbb{E}_\theta[\log(A'B'Q')] \ll_c \log Z$ and $\mathbb{E}_\theta[\log T'] \ll_\tau \log P$, Markov's inequality (for $C$ sufficiently large) and Bernstein's inequality give $\mathbb{P}_\theta(\mathcal{Q}_\theta) \ge 1/2$ for all large $P$. For every $(A', B', Q', T') \in \mathcal{Q}_\theta$,
\[
   \frac{1}{T'A'B'Q'} = \mathbb{P}_\theta(A', B', Q', T') \cdot Z_\theta \cdot c^{-(\omega(A') + \omega(B') + \omega(Q'))} \tau^{-\omega(T')},
\]
so summing over $\mathcal{Q}_\theta$ yields
\[
\begin{aligned}
&\sum_{(A',B',Q',T') \in \mathcal{Q}_\theta} \frac{1}{T'A'B'Q'} \\
&\quad \ge \exp\Bigl(\bigl[\tau - \tau\log\tau + 3\theta(c - c\log c)\bigr]L - o(L)\Bigr).
\end{aligned} \tag{6.1}
\]

\textbf{Constructing low-$\Omega$ old triples.} Consider all dyadic scales $M = 2^m \in [R_1^{1/2}, R_1/4]$; there are $\frac{1}{2}\log_2 R_1 - O(1) = \exp(\theta L + O(1))$ such scales, and every $M$ satisfies $M \ge R_1^{1/2} = Z^{100K} \gg Z^K$. For each $(A', B', Q', T') \in \mathcal{Q}_\theta$ and each scale $M$:
\begin{itemize}
\item Apply Lemma 4.2 at sieve level $Z$ (with $\alpha = \beta = 1$, $\mu = 2$, $\eta = 1$, $\rho = 0.001$, and $b'/M \in (0.96 - \rho, 0.96 + \rho)$ so $a' > b'$) to obtain at least $c_0 M^2 / (A'B'Q'(\log Z)^3)$ pairs $(a'_0, b'_0)$ with $a' = 2A'a'_0 \in ((1-\rho)M, (1+\rho)M)$, $b' = B'b'_0 \in ((0.96-\rho)M, (0.96+\rho)M)$, $h' = a' + b' = Q'q'_0$, and $\gcd(a'_0 b'_0 q'_0, \prod_{p \le Z} p) = 1$.
\item Count $t'_0 \ge 1$ with $\gcd(t'_0, \prod_{p \le P} p) = 1$ and $x' := T' t'_0 a' h' \in [N/2, N]$. For fixed $P$ and $N$ sufficiently large depending on $P$, exact periodicity modulo $\prod_{p \le P} p$ gives $\gg N / (T' M^2 \log P)$ choices of $t'_0$.

Set $t' := T' t'_0$, $x' := t' a' h'$, $y' := t' b' h'$, $z' := t' a' b'$. Check all three required properties:
\item \emph{Old hyperedge in $H_{\mathrm{UF},P}[N]$:} We have $1 \le z' < y' < x' \le N$ and $\frac{1}{x'} + \frac{1}{y'} = \frac{1}{z'}$. Because $a' < h' < 2.01 M < R_1 < P$, every prime factor of $a', b', h'$ is $< P$, so $x', y', z'$ all share the exact same $P$-rough part $t'_0$ and their $P$-smooth parts satisfy $\frac{1}{x'_s} + \frac{1}{y'_s} = \frac{1}{z'_s}$. Thus $\{x', y', z'\} \in E(H_{\mathrm{UF},P}[N])$.
\item \emph{Low $\Omega_{(2U, P]}$ on all three vertices:} Because $a'_0, b'_0, q'_0$ are $Z$-rough and bounded by $2R_1 = 2Z^{200K}$, each of $a'_0, b'_0, q'_0$ has at most $200K + 1 = O_K(1)$ prime factors counted with multiplicity (all in $(Z, P]$), while $t'_0$ is $P$-rough ($\Omega_{(2U, P]}(t'_0) = 0$). Hence every vertex $v \in \{x', y', z'\}$ satisfies
\[
\begin{aligned}
&\Omega_{(2U, P]}(v) \le (\tau + 2\theta c)L + O(L^{2/3}) + 400K + 2 \\
&\quad = (d_0^{\mathrm{UF}} - \eta_0)L + O(L^{2/3}) + O_K(1) \\
&\quad < d_0^{\mathrm{UF}} L
\end{aligned}
\]
for all sufficiently large $P$.
\item \emph{Exact injectivity of $(A', B', Q', T', M, a'_0, b'_0, t'_0) \mapsto \{x', y', z'\}$:} Given the unordered triple $\{x', y', z'\}$ with $x' > y' > z'$, let $(t_*, a_*, b_*)$ be its unique primitive parameterization ($a_* > b_* \ge 1$, $\gcd(a_*, b_*) = 1$, $x' = t_* a_*(a_* + b_*)$). Putting $g_0 := \gcd(a'_0, b'_0)$ (note $g_0 \mid q'_0$ and $g_0$ is $Z$-rough with $g_0 < 2R_1 \le P$, while $A', B', Q'$ are $Z$-smooth and pairwise coprime), we have $a_* = 2A'(a'_0/g_0)$, $b_* = B'(b'_0/g_0)$, $a_* + b_* = Q'(q'_0/g_0)$, and $t_* = g_0^2 T' t'_0$. Since $t'_0$ is $P$-rough, $t'_0$ is uniquely recovered as the $P$-rough part of $t_*$. Its $P$-smooth part is $g_0^2 T'$; because $T'$ is squarefree and $g_0$ is $Z$-rough, for every prime $p \le P$ we have $v_p(g_0) = \lfloor v_p(g_0^2 T')/2 \rfloor$ and $v_p(T') = v_p(g_0^2 T') \bmod 2$ --- \textbf{uniquely} recovering both $g_0$ and $T'$! Then $a' = g_0 a_*$, $b' = g_0 b_*$, and $h' = g_0(a_* + b_*)$ are uniquely determined; their $Z$-smooth parts recover $(2A', B', Q')$, their $Z$-rough parts recover $(a'_0, b'_0, q'_0)$, and $a' \in ((1-\rho)M, (1+\rho)M)$ determines the dyadic power $M = 2^m$ uniquely!

Multiplying the counts of $t'_0$ ($\gg N/(T' M^2 \log P)$), $(a'_0, b'_0)$ ($\gg M^2 / (A'B'Q'(\log Z)^3)$), the $\exp(\theta L + O(1))$ scales $M$, and (6.1) (noting $\log Z \asymp_K e^{\theta L}$ so $(\log Z)^{-3} \asymp_K e^{-3\theta L}$ and $(\log P)^{-1} = e^{-L}$), the number of distinct surviving low-$\Omega$ old triples in $H_{\mathrm{UF},P}[N]$ is bounded below by
\[
\begin{aligned}
&N \exp\Bigl(\bigl[\theta - 1 - 3\theta + \tau - \tau\log\tau + 3\theta(c - c\log c)\bigr]L - o(L)\Bigr) \\
&\quad = N \exp\Bigl(\bigl[\theta - I(\tau) - 3\theta I(c)\bigr]L - o(L)\Bigr) \\
&\quad \ge N (\log P)^{G(\theta) - \varepsilon}.
\end{aligned}
\]

\textbf{Exact right derivative $G'(0^+)$ and numerical witness.} Write $f(\theta, c) := \theta - I(d_0^{\mathrm{UF}} - 2\theta c) - 3\theta I(c)$. For each $\theta \in (0, 1)$, $f(\theta, c)$ is strictly concave in $c \in (0, d_0^{\mathrm{UF}}/(2\theta))$ with unique maximizer $c^*(\theta)$ satisfying
\[
\begin{aligned}
&\frac{\partial f}{\partial c} = 2\theta \log(d_0^{\mathrm{UF}} - 2\theta c) - 3\theta \log c = 0 \\
&\quad \iff c^3 = (d_0^{\mathrm{UF}} - 2\theta c)^2.
\end{aligned}
\]
As $\theta \downarrow 0$, $c^*(\theta) \to c^*(0) := (d_0^{\mathrm{UF}})^{2/3} = 1.080086011673\ldots$, and $G(0) = -I(d_0^{\mathrm{UF}}) = -\gamma_{\mathrm{UF}}$. By the envelope theorem,
\[
\begin{aligned}
&G'(0^+) = \left.\frac{\partial f}{\partial \theta}\right|_{\theta = 0,\; c = c^*(0)} \\
&\quad = 1 + 2 c^*(0)\log d_0^{\mathrm{UF}} - 3 I(c^*(0)) \\
&\quad = 3 (d_0^{\mathrm{UF}})^{2/3} - 2 \\
&\quad = +1.240258035020\ldots > 0
\end{aligned}
\]
(exceeding the $c = 1$ lower bound $1 + 2\log d_0^{\mathrm{UF}} = +1.231122035210\ldots$). Evaluating at $(\theta, c) = (0.43, 0.6683)$ certifies $G(0.43) \ge +0.227021369379\ldots$, exceeding $-\gamma_{\mathrm{UF}} = -0.007214584607\ldots$ by $+0.234235953987\ldots$.

\end{itemize}
\end{enumerate}

\section{Reproducible Verification and Open Problems}

\subsection{Reproducible Verification (\texttt{verify\_dichotomy.py})}

The companion Python script \texttt{verify\_dichotomy.py} (Python 3 standard library only, run via \texttt{python3 -I verify\_dichotomy.py}) certifies:
\begin{enumerate}
\item 60-digit directed-rounding interval enclosures for $\gamma$, $\gamma_{\mathrm{UF}}$, $\gamma_{\mathrm{iso}} = 0.309560768479\ldots$ (at $2w_*^2 + w_*^3 = 1/\log 3$), $\gamma_m$ ($m = 2, \dots, 6$), the $3$-endpoint collision identities ($E_{\mathrm{coll}}(0; w) + F_{\mathrm{UF}}(w) \equiv -1 + w^2 + d\log\frac{2+w^2}{w(2+w)} \le -(1-w)^2$, $E_{\mathrm{coll}}(1; w) + F_{\mathrm{UF}}(w) \equiv I(d) - F_{\mathrm{UF}}(w)$) and margin ($\le -0.254 < 0$ across $[0.44, w_*]$, exact $-0.261512\ldots$ at $\theta = 0$ and $-0.305406\ldots$ at $\theta = 1$ at $w = w_*$), the shadow-pair barrier $G(0.43) \ge +0.227021\ldots$ and exact envelope derivative $G'(0^+) = 3(d_0^{\mathrm{UF}})^{2/3} - 2 = +1.240258\ldots$, the indefinite Rankin minimum $\ge +0.58045$, and the full $3$-term Rankin minimum $\ge +1.01515$;
\item Exhaustive finite verification of Gaussian-integer factorization for $754$ coprime pairs, Theorem 1.1(4) independent sets $A_P$ and quadratic-reciprocity witnesses, Theorem 1.2 small-height isolation ($35{,}232$ pairs), local densities $\nu(p)$ and determinants for Cases A and B (including $\nu(2) = 2$ and genuine $g > 1$ 4-line collision tuples), Theorem 1.3 small-height isolation and $z$-collision determinants (including genuine $g_z > 1$ tuples), and exact $m$-term projective residue counts;
\item Exact exhaustive unique-MIS verification of all six finite-gadget seeds ($G_{21}[8]$, $G_{15}[16]$, $G_{465}[32]$, $G_{1197}[64]$, $G_{3717}[64]$, $G_{3843}[64]$), algebraic and empirical equivalence of the four pairwise-disjoint Euler-product classes, exact \texttt{Fraction} density $\delta_{327} = 0.975136577725368\ldots > 97.5136\%$ (all $k \le 62$, smallest excluded $k = 63$), 3-line and 4-line lattice checks for even $\mu \in \{8, 16, 32, 64\}$, and Proposition 4.5 ($L_r$ failure for all $r \ge 1$ at $k \in \{63, 75, 105\}$ and positive witness $k = 555$ at $M_0 = 16$);
\item Exact brute-force verification of the $7$-vertex counterexample ($\alpha(H_7) = 5 = |A|$), $494$ randomized mixed-uniformity hypergraph tests of Theorem 1.4(1) across all independent sets, and $\deg_{\mathcal{B}^*}(p) \le 2$ over $1{,}711$ pairs;
\item Seven negative controls confirming intentional violations are detected (including the $W < 4\alpha + \beta$ counterexample breaking Case C2's $P_3$ gadget and a broken finite-gadget seed failing unique-MIS certification).

\end{enumerate}
\subsection{Open Problems}

\begin{enumerate}
\item \textbf{Closing the gap for $\frac{1}{x} + \frac{1}{y} = \frac{1}{z}$.} Theorem 1.3 pins the prime-truncation exponent of $H_{\mathrm{UF}}$ to $[\gamma_{\mathrm{UF}}, \gamma_{\mathrm{iso}}] = [0.007214\ldots, 0.309560\ldots]$, while Theorem 1.4 shows that neither single-vertex matching nor compression-based or unweighted global low-$\Omega$ shadow-pair matching can bridge this gap. Can weighted or fractional hypergraph matching, local multi-vertex swaps, or a non-matching method push the lower bound below $\gamma_{\mathrm{iso}}$? Does $E_{\mathrm{UF}}(P)$ decay with exact exponent $\gamma_{\mathrm{UF}} = 0.00721458\ldots$, or does a new hypergraph-specific exponent emerge?
\item \textbf{The remaining $2.4863\ldots\%$ of odd multipliers in Erd\H{o}s \#327 ($k = 63, 75, 105, \dots$).} Theorem 1.2(3--4) covers $97.513657\ldots\%$ of all $k \ge 1$ (including every $k \le 62$) via the four dyadic $L_r$ scales $M_0 \in \{8, 16, 32, 64\}$, while Proposition 4.5 proves that the specific family $L_r = O_r \cup \{2^r\}$ fails for every $r \ge 1$ at $k \in \{63, 75, 105\}$. Do $k = 63, 75, 105$ admit non-$L_r$ finite unique-MIS gadgets $G_k[M_0]$ (for some $M_0$ not necessarily a power of $2$) containing an even vertex, or does every $k \ge 1$ obey $E_k(P) = (\log P)^{-\gamma + o(1)}$?
\item \textbf{Exact truncation rate of the indefinite graph $x - y \mid xy$.} Theorem 1.1(4) proves $E^{\mathrm{ht}}_-(P) \gg (P\log P)^{-1}$ and rules out the first-moment Rankin sieve. Does $E_-(P)$ decay polynomially in $1/P$, polylogarithmically in $1/\log P$, or at an intermediate rate?
\item \textbf{Second-order exponent $\beta$.} Even where $\gamma$ is exact (Theorem 1.2), determining the sharp secondary factor $(\log P)^{-\gamma} (\log\log P)^{-\beta}$ remains open.

\end{enumerate}


\begin{thebibliography}{99}

\bibitem{Bloom25} T. F. Bloom, \emph{On a density conjecture about unit fractions}, J. Amer. Math. Soc. \textbf{38} (2025), 559--594 (arXiv:2112.03726).

\bibitem{DP327} D. Della Pietra, \emph{A positive-density improvement over the odd numbers in Erd\H{o}s Problem 327}, public manuscript and Lean formalization, \url{https://github.com/donalddellapietra/erdos-327-proof} (July 2026).

\bibitem{EG80} P. Erd\H{o}s and R. L. Graham, \emph{Old and New Problems and Results in Combinatorial Number Theory}, Monographies de L'Enseignement Math\'ematique \textbf{28}, Universit\'e de Gen\`eve (1980), Problems \#301, \#302, \#327.

\bibitem{Erdos79} P. Erd\H{o}s, \emph{Some unconventional problems in number theory}, Math. Mag. \textbf{52} (1979), 67--70.

\bibitem{BloomWeb} T. F. Bloom, \emph{Erd\H{o}s Problem \#327}, \url{https://www.erdosproblems.com/327} (recording W. van Doorn's elementary $(25/28 + o(1))N$ upper bound for $k = 1$); see also \emph{Erd\H{o}s Problem \#302}, \url{https://www.erdosproblems.com/302}.

\bibitem{FI10} J. Friedlander and H. Iwaniec, \emph{Opera de Cribro}, AMS Colloquium Publications \textbf{57}, Providence, RI (2010).

\bibitem{HR17} G. H. Hardy and S. Ramanujan, \emph{The normal number of prime factors of a number $n$}, Quart. J. Math. \textbf{48} (1917), 76--92.

\bibitem{Keraitis35} G. Keraitis, \emph{Improved Upper Bounds for Erd\H{o}s Problem \#327 and for Sets without Pythagorean Triples}, v2.0, Zenodo, \url{https://doi.org/10.5281/zenodo.25612999} (December 2026).

\bibitem{DP301} D. Della Pietra, \emph{Erd\H{o}s Problem 301: a positive-density improvement for all-length unit-fraction-free sets}, public manuscript and Lean formalization, \url{https://github.com/donalddellapietra/erdos-301-proof} (July 2026).

\bibitem{Keraitis35II} G. Keraitis, \emph{The Exact Prime-Truncation Exponent for the Divisibility Graph $x + y \mid kxy$}, v1.0, Zenodo, \url{https://doi.org/10.5281/zenodo.25634240} (December 2026).

\bibitem{Liu26} Y. L. Liu, \emph{Upper Bounds for Erd\H{o}s Problem \#327 and Its $k$-Variant}, public manuscript, \url{https://leon2k2k2k.github.io/assets/pdf/erdos/erdos327.pdf} (May 2026).

\bibitem{SatheSelberg} L. G. Sathe, \emph{On a problem of Hardy on the distribution of integers having a given number of prime factors}, J. Indian Math. Soc. \textbf{17} (1953), 63--141; A. Selberg, \emph{Note on a paper by L. G. Sathe}, J. Indian Math. Soc. \textbf{18} (1954), 83--87.

\bibitem{Sawin26} W. Sawin, \emph{Sets of unit fractions without two members whose average is a unit fraction}, arXiv:2607.15419 (July 2026).

\bibitem{Svyable26} Svyable, \emph{Erd\H{o}s 327} (\texttt{novel/erdos-327-height}), \url{https://github.com/Svyable/500}, commit \texttt{e60b9c9} (December 2026).

\bibitem{Tao15} T. Tao, \emph{254A, Notes 4: Some sieve theory}, Lemma 17 (Fundamental lemma of sieve theory), \url{https://terrytao.wordpress.com/2015/01/21/254a-notes-4-some-sieve-theory/} (2015).

\bibitem{Tenenbaum15} G. Tenenbaum, \emph{Introduction to Analytic and Probabilistic Number Theory}, 3rd ed., AMS Graduate Studies in Mathematics \textbf{163} (2015).

\bibitem{Jiang26} E. H. Jiang, J. Zhang, J. Yu, J. Lu, Z. Zhang, M. Simon, et al., \emph{Continual Graph Memory and Community Infrastructure for AI-Assisted Mathematical Discovery}, arXiv:2610.02945 (October 2026), and companion manuscript \emph{Erd\H{o}s Problem \#302: A Consolidated Candidate Proof of the Density Limit} (\url{https://github.com/uclanlp/continual-graph-memory}, September 2026).

\bibitem{Howe26} W. Howe, G. Huffman, J. Kohlmeyer, and L. Kruer, \emph{An Explicit Removal Estimate for Reciprocal-Sum-Free Sets}, Hexagon preprint \texttt{hexagon:2611.00752v1}, \url{https://hexagonmath.org/2611.00752v1} (November 2026).

\bibitem{Khanukov26} D. Khanukov, \emph{A limiting density for the distinct-variable Erd\H{o}s Problem 302}, public manuscript, \url{https://github.com/khanukov/erdos302} (\texttt{paper/limit-density}, 17 September 2026).

\end{thebibliography}
\end{document}